\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Most monic hyperelliptic curves are absolutely pointless},
pdfauthor={Ashvin A. Swaminathan},
pdfkeywords={Hyperelliptic curves, low-degree points, symmetric powers, Selmer group Chabauty, 2-adic logarithm, arithmetic statistics, Diophantine stability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\UU}{\mathcal U}
\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\pin}{P_\infty}
\newcommand{\pinf}{P_\infty'}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\AJ}{AJ}
\DeclareMathOperator{\htC}{ht}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\loc}{loc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\im}{im}
\title{Most monic hyperelliptic curves are absolutely pointless}
\author{Ashvin A. Swaminathan\\[2pt]
{\small Axiom Math, 124 University Avenue, Palo Alto, CA 94301}\\
{\small\texttt{ashvin@axiommath.ai}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that, as $g\to\infty$, a proportion tending to $1$ of hyperelliptic curves $y^2=f(x)$ of
genus $g$ over $\mathbb Q$ with $f$ monic, ordered by height, have no algebraic points of degree at
most $g-O(\log g)$ other than the points at infinity and those lying over points of $\mathbb P^1$ of
half their degree. The proof
is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical
research and discovery under development by Axiom Math.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11G30, 14G05;
Secondary 11G10, 11R45, 14H25, 14H40.}

\noindent{\small\textit{Keywords.} Hyperelliptic curves, low-degree points, symmetric powers,
Selmer group Chabauty, $2$-adic logarithm, arithmetic statistics, Diophantine stability.}

\section{Introduction}\label{s:1}

Let $C$ be a hyperelliptic curve of genus $g\ge2$ over $\Q$, given by an equation $y^2=f(x)$. By
Faltings' theorem \cite[Satz~7]{Fal}, $C(\Q)$ is finite, and for monic $f$ it is typically as
small as it can be. Poonen and Stoll \cite[Theorems~10.3 and~10.6]{PS} proved that most monic
odd-degree hyperelliptic curves over $\Q$ have only one rational point, the point at infinity, and
Shankar and Wang \cite[Theorem~1]{SW} proved that most monic even-degree curves have only their two
rational points at infinity. In both results the curves of each genus are ordered by
height and the genus tends to infinity.

Over number fields of higher degree, $C$ always has infinitely many points: a point of $\PP^1$ of
degree $m$ pulls back to points of $C$ of degree at most $2m$, and in general of degree exactly $2m$.
Laga and Swaminathan \cite[Theorem~1]{LS} showed that, for each $g\ge4$, a positive proportion of
monic odd-degree curves of genus $g$ have no points of degree at most $2$ other than these and the
point at infinity. Their argument works only for curves with good reduction at $2$, and they noted
that new ideas would be needed to show that this proportion tends to $1$ \cite[\S1.2]{LS}. We prove
that it does, in both odd and even degree, and that the same holds for points of every degree up to
$g-O(\log g)$.

\subsection{Main results}\label{intro:results}

Let $g\ge2$, and let $n$ be either $2g+1$ or $2g+2$. We write $\mathcal F_g$ for the family
\[
 \mathcal F_g\coloneqq\{C:y^2=f(x)=x^n+a_1x^{n-1}+\cdots+a_n
                  \mid a_i\in\Z,\ \disc(f)\ne0\},
\]
ordered by the height $\htC(C)\coloneqq\max_{1\le i\le n}|a_i|^{1/i}$. Here $C$ is the smooth
projective curve with this affine equation, and $\pi:C\to\PP^1$ is the hyperelliptic map. We
count equations rather than isomorphism classes, and treat the odd family ($n=2g+1$) and the even
family ($n=2g+2$) separately.

For $P\in C(\overline{\Q})$ we write $\deg P\coloneqq[\Q(P):\Q]$. We say that $P$ is \emph{expected}
if it lies at infinity or if $[\Q(P):\Q(\pi(P))]=2$, and \emph{unexpected} otherwise. As the points
at infinity are rational, an expected point of degree $m>1$ is one of the two conjugate points over
a point of $\PP^1$ of degree $m/2$, and every point of odd degree not at infinity is unexpected. We
call $C$ \emph{absolutely pointless up to degree $d$} if all its points of degree at most $d$ are
expected. Let $\mathcal F_{g,X}\coloneqq\{C\in\mathcal F_g\mid\htC(C)<X\}$, and define
\[
 \delta_{g,d}\coloneqq\liminf_{X\to\infty}
 \frac{\#\{C\in\mathcal F_{g,X}\mid
           C\text{ is absolutely pointless up to degree }d\}}
      {\#\mathcal F_{g,X}}.
\]

\begin{theorem}\label{thm:main}
In either family, for each fixed positive integer $d$, we have
\[
                         1-\delta_{g,d}=O_d(2^{-g}).
\]
More generally, there is an absolute constant $A$ such that if $d=d(g)$ satisfies
\[
                         g-d-A\log_2g\longrightarrow\infty,
\]
then a proportion tending to $1$ of curves in $\mathcal F_g$ have no unexpected points of \emph{any}
degree at most $d$. In odd degree one may take $A=1$, and we also have
$\liminf_{g\to\infty}\delta_{g,g-3}>0$.
\end{theorem}

Theorem~\ref{thm:main} describes the points of $C$ over all number fields of degree at most $d$
at once. If $C$ is absolutely pointless up to degree $d$ and $[L:\Q]\le d$, then $x\in L$ is the
$x$-coordinate of an affine point of $C(L)$ precisely when $f(x)$ is a nonsquare in $\Q(x)$ and a
square in $L$. Consequently, if $P$ is an affine point with $\Q(P)=L$, then $\Q(\pi(P))$ has index
$2$ in $L$. In particular, if $[L:\Q]$ is odd, then $C(L)$ consists of the points at infinity. For
instance, outside a set of curves of upper density $O(2^{-g})$, every quartic field $L$ without a
quadratic subfield has only the points at infinity in $C(L)$, and for every other quartic field $L$
the affine points of $C(L)$ are the points $(x,\pm\sqrt{f(x)})$ with $x$ in a quadratic subfield of
$L$ and $f(x)$ a square in $L$. Section~\ref{intro:cons} states these and further consequences in
general.

\subsection{Quantitative bounds}\label{intro:quant}\label{intro:near}

Our proof gives the following bound for the exceptional proportion.

\begin{theorem}\label{thm:quant}
There exists an absolute constant $A\ge1$ such that, for $1\le d\le g$,
\begin{equation}\label{eq:global}
 1-\delta_{g,d}\ll
 2^{d-g}\min\left\{2^{\lfloor d/2\rfloor},\
    (d+1)^a+(g+1)^A2^{-d/A}\right\},
 \qquad
 a=\begin{cases}1&\text{if }n=2g+1,\\ A&\text{if }n=2g+2.\end{cases}
\end{equation}
\end{theorem}

\begin{proof}[Deduction of the density-one assertions of Theorem~\ref{thm:main}]
For fixed $d$ we use the first term in the minimum. The second term gives
\[
 1-\delta_{g,d}\ll (d+1)^a2^{d-g}
     \qquad\text{if }d\ge C_1\log_2(g+1)
\]
for an absolute constant $C_1$, and for smaller $d$ the first term gives
$1-\delta_{g,d}\ll2^{-g+O(\log g)}$. Thus $\delta_{g,d}\to1$ whenever $g-d-a\log_2g\to\infty$.
\end{proof}

In particular, for any fixed $0<c<1$ the exceptional proportion for $d=\lfloor cg\rfloor$ is at most
$2^{-(1-c)g+O(\log g)}$. Already for $d=1$, the bound \eqref{eq:global} saves a factor of $g$ over the
bounds $(12g+20)2^{-g}$ of Poonen and Stoll \cite[Theorem~10.6]{PS} and $(24g+60)2^{-g}$ of Shankar
and Wang \cite[Theorem~1]{SW}, who order centered minimal equations by height.

In odd degree, removing the factor $d+1$ from the second term of the minimum in \eqref{eq:global}
on a subfamily of positive density sharpens the last assertion of Theorem~\ref{thm:main} as follows.

\begin{theorem}\label{thm:near}
Suppose that $n=2g+1$. There are absolute constants $c_1>0.5245$, $c_2>0.8096$ and $C_3>0$ such that
for each fixed integer $h\ge3$,
\[
 \liminf_{g\to\infty}\delta_{g,g-h}
       \ge\max\{c_1(1-2^{2-h}),\,c_2-C_3\,2^{-h}\}.
\]
In particular, $\liminf_{g\to\infty}\delta_{g,g-3}>0.26225$. If $g-d\to\infty$, then
$\liminf_{g\to\infty}\delta_{g,d}\ge c_2$.
\end{theorem}

The constants $c_1$ and $c_2$ are Euler products, given in Section~\ref{s:15}. The proof
uses that $0$ is the only expected divisor class in odd degree, and it would be interesting
to know whether the conclusion also holds in even degree.

\subsection{Consequences}\label{intro:cons}

For $d\ge1$ let $\mathcal E_{g,d}\subseteq\mathcal F_g$ be the set of curves that are absolutely
pointless up to degree $d$. These sets decrease as $d$ grows, and $\delta_{g,d}$ is the lower
density of $\mathcal E_{g,d}$. By Theorem~\ref{thm:main}, this density is $1-O_d(2^{-g})$ for
fixed $d$, and it tends to $1$ as $g\to\infty$ whenever $g-d-A\log_2g\to\infty$. The
following corollaries are proved in Section~\ref{sec:cor}.

The first describes the points of $C$ over individual number fields. For a number field $L$, let
\[
 C(L)_{\mathrm{new}}\coloneqq\{P\in C(L)\mid\Q(P)=L\}
\]
be the set of points defined over $L$ and over no proper subfield of $L$.

\begin{corollary}\label{cor:fields}
Let $C\in\mathcal E_{g,d}$, and let $L$ be a number field with $2\le[L:\Q]\le d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $[L:\Q]$ is odd, then $C(L)=C(\Q)$, and $C(\Q)$ consists of the points at infinity.
\item If $L$ has no subfield of index $2$, then $C(L)_{\mathrm{new}}=\emptyset$. This holds in
 particular if $[L:\Q]\ge3$ and the Galois group of the Galois closure of $L$ acts primitively
 on the embeddings of $L$, for example if this group is the full symmetric group.
\item The set $C(L)_{\mathrm{new}}$ is nonempty if and only if $L=L'(\sqrt{f(x)})$ for some
 subfield $L'\subset L$ of index $2$ and some $x\in L'$ with $\Q(x)=L'$.
\end{enumerate}
\end{corollary}

Khawaja and Siksek conjecture that, for a smooth projective absolutely irreducible curve $C$ of
genus at least $2$ over $\Q$ and a family of number fields of fixed degree specified by finitely
many Galois groups of the Galois closure and by local conditions, $C(L)_{\mathrm{new}}=\emptyset$
for $100\%$ of the fields $L$ in the family, ordered by discriminant \cite[Conjecture~3]{KS1}
(they state it over any number field). They prove this for certain curves and the
families of quadratic and of cubic fields \cite[Theorems~4, 6 and~8]{KS1}, and, assuming the $abc$
conjecture and Malle's conjecture, for families with primitive Galois group and curves of large
genus satisfying further conditions \cite[Theorem~1]{KS2}. If $C\in\mathcal E_{g,d}$, then
Corollary~\ref{cor:fields} gives $C(L)_{\mathrm{new}}=\emptyset$ for every field $L$ of degree
between $2$ and $d$ without a subfield of index $2$, and so for every member of every family of
fields of odd degree at most $d$, or of degree between $3$ and $d$ with primitive Galois group. By
Theorem~\ref{thm:main}, a proportion tending to $1$ of the curves in $\mathcal F_g$ have this
property for all these fields at once, whenever $g-d-A\log_2g\to\infty$. The conjecture concerns
a fixed curve, and Corollary~\ref{cor:fields} applies to a given curve once it is known to lie in
$\mathcal E_{g,d}$. For every curve in $\mathcal F_g$ and every number field $L'$, the set
$C(L)_{\mathrm{new}}$ is nonempty for infinitely many quadratic extensions $L$ of $L'$, by the
construction in part~(c), so in the family of all fields of degree $2[L':\Q]$ the proportion
$100\%$ cannot be replaced by all fields. Khawaja and Siksek find the same phenomenon for sextic
fields with Galois group $C_2\wr S_3$, which have a cubic subfield, on the Fermat curve of degree
$7$ \cite[Corollary~4]{KS2}.

The second corollary expresses absolute pointlessness through the values of $f$.

\begin{corollary}\label{cor:squares}
A curve $C\in\mathcal F_g$ lies in $\mathcal E_{g,d}$ if and only if $f(\alpha)\notin\Q(\alpha)^2$
for every $\alpha\in\overline\Q$ with $[\Q(\alpha):\Q]\le d$. In particular, if
$C\in\mathcal E_{g,d}$, then $f$ has no irreducible factor of degree at most $d$.
\end{corollary}

Here $\Q(\alpha)^2$ is the set of squares in $\Q(\alpha)$, including $0$, so the condition
includes $f(\alpha)\ne0$. A root $\alpha$ of $f$ gives the Weierstrass point
$(\alpha,0)$, which is unexpected because $\Q(\alpha,0)=\Q(\alpha)$. By Theorem~\ref{thm:main},
if $g-d-A\log_2g\to\infty$, then for a proportion tending to $1$ of the curves $y^2=f(x)$ in
$\mathcal F_g$, ordered by height, $f(\alpha)$ is a nonzero nonsquare in $\Q(\alpha)$ for every
algebraic number $\alpha$ of degree at most $d$.

The third corollary shows that in even degree the range of degrees in Theorem~\ref{thm:main} is
optimal up to a term of order $\log g$.

\begin{corollary}\label{cor:sharp}
In even degree, $\mathcal E_{g,g}$ has density zero, and hence if $g-d-A\log_2g\to\infty$, then a proportion tending to $1$ of the curves in $\mathcal F_g$ have no unexpected point of degree at
most $d$ and an unexpected point of degree at most $g$. In odd degree, $C\in\mathcal E_{g,g}$ if
and only if the Jacobian $J$ of $C$ satisfies $J(\Q)=0$, so every curve with $J(\Q)\ne0$ has an
unexpected point of degree at most $g$.
\end{corollary}

The last corollary concerns isolated points. Let $z$ be a closed point of $C$ of degree $m$.
Following Bourdon, Ejder, Liu, Odumodu and Viray \cite[Definition~4.1]{BELOV}, we say that $z$ is
\emph{$\PP^1$-isolated} if no rational effective divisor other than $z$ is linearly equivalent
to $z$, that $z$ is \emph{AV-isolated} if there is no abelian subvariety $J'\subseteq J$ over $\Q$
with $J'(\Q)$ of positive rank such that the image of $\Sym^mC$ in $\Pic^mC$ contains $[z]+J'$,
and that $z$ is \emph{isolated} if it is both. A curve over a number field has only finitely many
isolated points, and it has infinitely many points of degree $m$ if and only if it has a point of degree $m$
that is not isolated \cite[Theorem~4.2]{BELOV}. We refer to Viray and Vogt \cite{VV} for an
introduction to these notions.

\begin{corollary}\label{cor:isolated}
If $C\in\mathcal E_{g,d}$, then the isolated points of $C$ of degree at most $d$ are the points at
infinity, and every other closed point of $C$ of degree $m\le d$ is the fiber over a rational
point of a morphism $C\to\PP^1$ of degree $m$.
\end{corollary}

\subsection{Background}\label{intro:background}

Finiteness of the unexpected points of bounded degree was known before. Song and Tucker
\cite[Proposition~2.3]{ST} showed that if $g\ge 2m$, a hyperelliptic curve of genus $g$ has only
finitely many unexpected points of degree $m$.

\subsection{Method of proof}\label{intro:methods}

We use Selmer group Chabauty, introduced by Poonen and Stoll \cite{PS} and applied to symmetric
squares by Laga and Swaminathan \cite{LS}. Suppose first that $n=2g+1$, write $J$ for the Jacobian of
$C$ and $\pin$ for the point at infinity, and let $X_d\subset J$ be the image of the map
\[
 \AJ_d:\Sym^d C\longrightarrow J,\qquad Z\longmapsto[Z-d\pin].
\]
The sum of the conjugates of an unexpected point of degree $m\le d$, together with $d-m$ copies of
$\pin$, gives a nonzero point of $X_d(\Q)$, so a single symmetric power controls all degrees up to
$d$.

Following \cite{LS}, we bound the image of the map given by the $2$-adic logarithm, rescaled and
reduced modulo $2$,
\[
 \rho\log:X_d(\Q_2)\dashrightarrow\PP^{g-1}(\F_2).
\]
Laga and Swaminathan bound this image for $d=2$ on their subfamily with good reduction at $2$. We show that the image has average size $\ll4^d/\sqrt{d+1}$, with the base $4$ best possible uniformly in $g$ and
$d$, so this estimate alone is useful only up to about half the genus. The proof of
Theorem~\ref{thm:quant} rests on three further ideas.

First, we work in $G/2G$, where $G=J(\Q_2)$, rather than with logarithms, which forget torsion. If
$Q\in X_d(\Q)$ has infinite order and $Q=2^jQ_0$ with $Q_0\in J(\Q)\smallsetminus2J(\Q)$, then the
image of $Q_0$ in $G/2G$ lies in the set
\[
 B=\{P\bmod 2G\mid P\in G,\ 2^jP\in X_d(\Q_2)
                                      \text{ for some }j\ge0\}.
\]
Treating torsion separately and using the equidistribution theorem of Bhargava and Gross
\cite[Theorem~12.4]{BG} for the images of $2$-Selmer elements, we bound $1-\delta_{g,d}$ by twice
the average of $\#B/\#(G/2G)$ (Proposition~\ref{prop:transfer}). As $\#(G/2G)=2^g\#G[2]$, it remains to
estimate the average of $\#B/\#G[2]$.

Second, we estimate this average on the integral model of $C$ over $\Z_2$ given by its equation.
Membership in $X_d$ amounts to the existence of a nonzero section of a line bundle of degree $d$. We
extend the bundle to a rank-one reflexive sheaf on the model, and division by $2^j$ becomes the
lifting of a section through the reductions modulo successive powers of $2$, under linear
conditions at each step. The key estimate, Lemma~\ref{lem:two}, treats two successive steps
together. For each nonzero section on the special fiber, the number of admissible classes at the
first step times the number of classes at the second step that affect the count is at most $2^d$. As a single matrix
describes how the lifting conditions vary with $j$, this gives the first term of the minimum in
\eqref{eq:global}. For the second term, we show that an excess of solutions of the linear conditions
forces two polynomials over $\F_2$ to share a factor of large degree, which is rare
(Section~\ref{sec:count}).

Third, passing from line bundles on the model to points of $G$ loses a factor equal to the volume of
$G$ with respect to the usual differentials on $C$. We compute this volume by integrating over
effective divisors and bound its moments uniformly in $g$ (Theorem~\ref{thm:volume}).

When $n=2g+2$, already for $d=1$ we must account for the nonzero rational point
$a_\infty=[\pinf-\pin]$ of $J$, where $\pin$ and $\pinf$ are the two points at infinity. For $d\le g$ the divisors
$(d-i)\pin+i\pinf$ give $d+1$ distinct classes in $\Pic^d C$, one of which we use to identify
$\Pic^d C$ with $J$. For $d\le g-2$ we show that, outside a set of density zero, these classes make
up the whole intersection of $X_d(\Q_2)$ with the closure of $\Z a_\infty$ in $J(\Q_2)$, even after
odd-order torsion is adjoined to this subgroup. The lifting count must then be carried out for
\emph{all} translates by this subgroup at once, which we do in Section~\ref{sec:even} by moving the
point at infinity on a fixed curve, using that some moment of the volume of order strictly larger
than $2$ is bounded. The proof is the product of a human--AI collaboration with AxiomProver, an
internal harness for mathematical research and discovery under development by Axiom Math.

\subsection{Organization of the paper}\label{intro:organization}

Section~\ref{s:2} reduces Theorem~\ref{thm:quant} to Theorem~\ref{thm:local}, the bounds for two
local images at $2$. Section~\ref{sec:picard} studies the integral model of $C$
over $\Z_2$, and Section~\ref{sec:vol} bounds the moments of the volume of $J(\Q_2)$.
Section~\ref{sec:count} counts the local images, which proves Theorem~\ref{thm:quant} in odd degree,
and Section~\ref{sec:even} completes the proof in even degree. Section~\ref{sec:gap} proves
Theorem~\ref{thm:near}, and Section~\ref{s:11} shows that the exponential bases in
Theorem~\ref{thm:local} are optimal. Sections~\ref{sec:5} and~\ref{sec:9} bound the local image of
a single curve in terms of its discriminant (Theorem~\ref{thm:disks}), and apart from
Lemma~\ref{lemma:11} these bounds are not needed for Theorem~\ref{thm:main}. Section~\ref{sec:cor}
proves the corollaries stated in Section~\ref{intro:cons}.

\subsection{Notation and conventions}\label{intro:notation}

We use $\ll$ and $O(\cdot)$ interchangeably, with absolute implied constants unless subscripts
indicate the parameters on which they depend. We write $\#S$ or $|S|$ for the cardinality
of a finite set $S$, and $\log_2$ for the logarithm to base $2$.

\section{Selmer group Chabauty for symmetric powers}\label{s:2}

This section reduces Theorem~\ref{thm:quant} to Theorem~\ref{thm:local} by means of
Proposition~\ref{prop:transfer}, whose proof combines the equidistribution of $2$-Selmer elements
with an analysis of odd-order torsion on theta divisors and of the subgroup generated by the points
at infinity.

\subsection{Expected points and divisor classes}\label{sec:expected}

We first express the absence of unexpected points as an equality of sets of rational points of
$X_d$. Let $C\in\mathcal F_g$ have hyperelliptic involution $\iota$ and Jacobian $J$, let $\pin$ be
the point at infinity in odd degree and the point at infinity where $y/x^{g+1}=1$ in even degree,
and put
\[
 \pinf\coloneqq\iota(\pin),\qquad \mathcal H\coloneqq\pi^*(\infty)=\pin+\pinf,
 \qquad a_\infty\coloneqq[\pinf-\pin]\in J(\Q).
\]
Thus $\pinf=\pin$ and $a_\infty=0$ in odd degree. For $d=2l+\varepsilon_d$, with
$\varepsilon_d\in\{0,1\}$, define
\[
 D_d\coloneqq l\mathcal H+\varepsilon_d\pin,\qquad
 \AJ_d:\Sym^d C\longrightarrow J,\quad Z\longmapsto[Z-D_d],
 \qquad X_d\coloneqq\im(\AJ_d).
\]
As $D_d-D_{d-1}$ is a point at infinity,
$X_{d-1}\subset X_d$. Over any field $L$ of characteristic zero containing the coefficients, every
$L$-point of $X_d$ is the class of an effective divisor of degree $d$ defined over $L$, because the
rational point $\pin$ identifies $L$-rational divisor classes with line bundles on $C_L$ and the
fibers of $\AJ_d$ are complete linear systems.

A rational effective divisor whose closed points are all expected is a sum of points at infinity and
pullbacks of effective divisors on $\PP^1$, so its image under $\AJ_d$ lies in the image of the
divisors supported at infinity,
\[
 S_d\coloneqq\{(i-l)a_\infty\mid 0\le i\le d\}.
\]
For example, $D_2=\mathcal H$ and $S_2=\{-a_\infty,0,a_\infty\}$.

\begin{lemma}\label{lem:classes}
For $1\le d\le g$, the curve $C$ is absolutely pointless up to
degree $d$ if and only if $X_d(\Q)=S_d$. In even degree we have
$\#S_d=d+1$.
\end{lemma}
\begin{proof}
We claim that, for $0\le i\le d$, every effective divisor linearly equivalent to
$(d-i)\pin+i\pinf$ is a sum of fibers of $\pi$ and points at infinity. A function with these
allowed poles is regular on the affine curve, hence of the form $A(x)+yB(x)$ with polynomials
$A,B$. In odd degree the two terms have pole orders of opposite parity, and a nonzero second term
has pole order at least $2g+1$. In even degree, subtracting the image under $\iota$ shows that
$yB(x)$ has pole order at most $d$ at each point at infinity, which is impossible for $B\ne0$
because $y$ has pole order $g+1>d$ there. In both cases the function is pulled back from $\PP^1$,
which proves the claim.

Suppose that $X_d(\Q)=S_d$. Given a point of degree at most $d$, add copies of $\pin$ to the sum of
its conjugates and apply the claim. A finite unexpected point would contribute only one of the two
points of an unramified fiber, or a single copy of a ramification point, and neither is possible.
The converse follows from the description of $S_d$. Finally, a coincidence in $S_d$ in even degree
would make $m(\pin-\pinf)$ principal for some $1\le m\le d$, whereas the same calculation shows that
a function with poles bounded by $m\pin$ is constant.
\end{proof}

By Riemann--Roch $X_g=J$, so for $d=g$ the condition in Lemma~\ref{lem:classes} means $J(\Q)=0$ in
odd degree, and in even degree it forces $J(\Q)=S_g$ to be cyclic of order $g+1$, an event of density
zero by Section~\ref{sec:equi}.

\subsection{A criterion for the absence of unexpected points}\label{sec:criterion}

We now bound the density of curves with unexpected points by the mean of a local quantity at $2$. Put $K=\Q_2$, $R=\Z_2$, $k=\F_2$ and $v=v_2$, normalized by $v(2)=1$, and
\[
 G\coloneqq J(K),\qquad G[2']\coloneqq\{Q\in G\mid Q\text{ has odd order}\},
 \qquad \Gamma_\infty\coloneqq\overline{\Z a_\infty}\subset G.
\]
Let $\Lambda\coloneqq\log G\subset\Lie(J)(K)$. Composing the localization map $\loc$ on the
$2$-Selmer group with the logarithm gives the map
\[
 \sigma:\Sel_2 J\xrightarrow{\ \loc\ }G/2G
                \xrightarrow{\ \log\ }\Lambda/2\Lambda.
\]
Write $\kappa:J(\Q)/2J(\Q)\hookrightarrow\Sel_2 J$ for the Kummer map. The \emph{distinguished}
elements of $\Sel_2 J$ are $0$ and $\kappa(a_\infty)$, which coincide in odd degree.

For a subgroup $U\subseteq G$, define
\begin{align*}
 B_d(U)&\coloneqq\{Q\bmod 2G\mid Q\in G,\ 2^jQ\in X_d(K)+U
                                     \text{ for some }j\ge0\},\\
 T_d(U)&\coloneqq\frac{\#B_d(U)}{\#G[2]}.
\end{align*}
Put
\[
        B\coloneqq B_d(0),\qquad T\coloneqq T_d(0),\qquad T^*\coloneqq T_d(\Gamma_\infty).
\]
Thus $T^*=T$ in odd degree, and $2^{-g}T_d(U)$ is the proportion of $G/2G$ occupied by $B_d(U)$.

All expectations and probabilities below refer to the Haar probability measure on $R^n$, under
which the coefficients $a_i$ are independent and uniform in $R$, and we discard the null set on
which $\disc(f)=0$. For a Borel subset $\UU\subset R^n$ with boundary of measure zero, let
$E_{\UU}(g,d)$ be the upper density, with denominator $\#\FF_{g,X}$, of the curves in $\FF_g$ with
coefficient vector in $\UU$ and an unexpected point of degree at most $d$. Thus
$E_{R^n}(g,d)=1-\delta_{g,d}$. Put $\varepsilon_n\coloneqq n-(2g+1)$.

\begin{proposition}\label{prop:transfer}
If $1\le d<g-\varepsilon_n$, then
\begin{equation}\label{eq:transfer}
 E_{\UU}(g,d)\le
 \mathbb E\!\left[\mathbf1_{\UU}\min\{1,2^{1-g}T^*\}\right].
\end{equation}
More precisely, with an exceptional set of upper density at most
the right-hand side of \eqref{eq:transfer}, the curves in $\UU$
satisfy
\begin{equation}\label{eq:closure}
 X_d(K)\cap\bigl(\overline{J(\Q)}+G[2']\bigr)=S_d,\qquad
 \dim_{\F_2}\Sel_2 J\le g-\lceil d/2\rceil+\varepsilon_n,
\end{equation}
and the map induced by $\sigma$,
\[
 \bar\sigma:\Sel_2 J/\langle\kappa(a_\infty)\rangle
 \longrightarrow
 (\Lambda/2\Lambda)/\langle\log a_\infty\bmod2\Lambda\rangle,
\]
is injective. In odd degree \eqref{eq:transfer} also holds for $d=g$.
\end{proposition}

The first identity in \eqref{eq:closure} implies $X_d(\Q)=S_d$, so by Lemma~\ref{lem:classes} it
implies \eqref{eq:transfer}.

\subsection{Equidistribution and division by powers of two}\label{sec:equi}

We now prove Proposition~\ref{prop:transfer}, except for the computation of
$X_d(K)\cap(\Gamma_\infty+G[2'])$, which is carried out in Sections~\ref{sec:theta}
and~\ref{sec:line}. We first show that $\Gal(f)=S_n$ for $100\%$ of curves in $\mathcal F_g$, and hence that
$J(\Q)[2]=0$ and, in even degree, $a_\infty\notin2J(\Q)$. For each cycle type, counting irreducible polynomials shows that the proportion of squarefree
polynomials modulo $p$ of that type is bounded away from $0$ as $p\to\infty$, so excluding the type
at more and more primes leaves upper density tending to $0$. The Galois group therefore almost
surely meets every conjugacy class, which forces it to be $S_n$, because the action of $S_n$ on the
cosets of any proper subgroup admits a derangement. Now $J[2]$ corresponds
to the even subsets of the branch set modulo complementation, and in even degree the points $Q$ with
$2Q=a_\infty$ correspond to the odd subsets \cite[Proposition~30]{SW}, so neither
$J[2]\smallsetminus\{0\}$ nor the set of these points contains a Galois-invariant element.
In particular, $a_\infty$ has infinite order in even degree, since odd-order torsion is divisible by
two.

We call an equation \emph{minimal} if no prime $p$ satisfies $p^{2i}\mid a_i$ for all $i$, and we
call the density-one locus just described the \emph{generic locus}. Fix a congruence ball in $R^n$ on which $G$ and $G/2G$
are trivialized, and a subset $B'\subseteq G/2G$. By the equidistribution theorem for $2$-Selmer elements, on the
generic minimal locus in this ball the average number of nondistinguished classes in $\loc^{-1}(B')$ has upper limit at most
\[
       2^{1+\varepsilon_n}\frac{\#B'}{\#(G/2G)},\qquad \#(G/2G)=2^g\#G[2],
\]
by \cite[Theorem~12.4]{BG} and \cite[Theorem~8.10 and Remark 8.11]{PS} in odd degree, and by the
local calculation of \cite[Theorem~34]{SW} in even degree.

We need this bound for unrestricted coefficients, because translating a centered box need not give
one of our boxes. We therefore apply the weighted upper bound \cite[Theorem~3.8, (26), and
\S6.1]{BSW}, multiplying the $2$-adic soluble-orbit weight by the indicator function of $B'$. As
$G/2G$ is trivialized on the ball, this is a congruence weight on the regular locus. Every
soluble orbit has stabilizer $J[2]$ and the same orbit measure, so the $2$-adic mass over each
invariant is multiplied by $\#B'/\#(G/2G)$, and all other factors are unchanged. The generic mass is
$2$ in odd degree and $4$ in even degree, and the global stabilizer on the generic locus is trivial.
Over $\Q$, the weights $2i$ on the coefficients $a_i$ give our boxes after the height parameter is
squared.

We apply this bound with $B'=B_d(\Gamma_\infty)$. This set is stable under addition of the image of
$a_\infty$, so addition of $\kappa(a_\infty)$ preserves the set of nondistinguished classes in
$\loc^{-1}(B')$. As $\kappa(a_\infty)\ne0$ in even degree on the generic locus, a curve with such a
class has at least $2^{\varepsilon_n}$ of them. Dividing the mean above by $2^{\varepsilon_n}$
bounds the proportion of curves with such a class by $\min\{1,2^{1-g}T^*\}$ on every ball on which
$B'$ is constant.

To pass from minimal equations to arbitrary ones, write $a_i=u^{2i}b_i$ with $u\ge1$ maximal, so
that $(b_i)$ is minimal. For fixed $u$, pull back the congruence conditions and the local subset by
the scaling isomorphism, subdividing into trivializing balls. As we bound the probability of an
event, the bound on each piece may be capped at $1$, and the discarded equations with $u>U$ have
upper density $O_n(\sum_{u>U}u^{-n(n+1)})$, by counting the smaller boxes of height $X/u^2$
($u\le\sqrt X$ for a nonzero vector). We may therefore sum the capped bounds without any tail
estimate for Selmer sizes.

Next we show that $B'$, which varies with the curve, is locally constant off a null set. Locally
on the separable locus, the compact group $G$ is analytically a product of $R^g$ and a fixed finite
group \cite[Proposition~8.2 and Lemma~8.3]{PS}, by a construction that uses only a smooth proper
family of abelian varieties and works with either marked point. In these coordinates the varying
subgroup $\Gamma_\infty$ is subanalytic. Its pro-$2$ coordinate consists of the points $z a_\infty$
for $z\in R$, and its odd coordinate is the cyclic group generated by the odd-order component of
$a_\infty$, the two being independent by the Chinese remainder theorem.

Membership of a fixed class in $B'$ is a subanalytic condition. To see this, let $2^e$ be the
exponent of the finite $2$-part, and test the levels $j<e$ separately. For $j\ge e$, a candidate in
$X_d(K)+\Gamma_\infty$ must have zero finite $2$-part. A prescribed nonzero free residue occurs
exactly when the free coordinate belongs to $2^eR^g$ and has that primitive direction, which we test
by dividing by a nonzero coordinate and taking the ratios modulo two, and a zero residue requires
membership in $2^{e+1}R^g$. The odd part imposes no restriction, and the divided finite coordinate
is arbitrary. All these conditions are projections of restricted analytic conditions on compact
charts of the relative symmetric power and Jacobian, and subanalytic sets have null boundary
\cite[\S\S2.2--2.7]{D}. Off these boundaries we partition into congruence balls on which $B'$ and
membership in $\UU$ are fixed. A finite collection of such balls of total measure $>1-\varepsilon$
leaves a set of upper density at most $\varepsilon$, since finite congruence conditions occur with
their Haar frequencies. Letting $\varepsilon\to0$, we find that outside a set of curves of upper
density at most the right-hand side of \eqref{eq:transfer}, every element of $\loc^{-1}(B')$ is
distinguished.

Let $C$ be a curve in the generic locus outside this exceptional set. We claim that the intersection
in \eqref{eq:closure} is contained in $\Gamma_\infty+G[2']$. On the pro-$2$ factor, rational
odd-order torsion disappears and the closure of $J(\Q)$ is the image of the completed free
Mordell--Weil group. In even degree $a_\infty$ is primitive modulo two, so it extends to a basis of
this completion. If a class in the intersection had a representation with some nonzero coefficient
outside the summand of $a_\infty$, then dividing those coefficients by their common maximal power
$2^j$ and reducing modulo two would give a nondistinguished rational Kummer class with image in
$B'$, because multiplication by $2^j$ is bijective on $G[2']$. This proves the claim.

Next we show that $B$ contains the inverse image of a subspace of $\Lambda/2\Lambda$ of
dimension $\lceil d/2\rceil$. By the divisor exact sequence, the differential of $\AJ_d$ at $D_d$
has kernel of dimension $h^0(D_d)-1=\lfloor d/2\rfloor$, and the intersection of its image with
$\Lambda$ is a saturated lattice. For each vector $w$ in this lattice, choose an analytic arc in
$\Sym^dC(K)$ through $D_d$ along which $\log\circ\AJ_d$ has derivative $w$. The point of $X_d(K)$
at the parameter $2^j$ of the arc has logarithm $2^jw+O(2^{2j})$, and for large $j$ its finite
coordinate in a fixed splitting of $G$ is zero. Every lift of $w$ in the pro-$2$ factor, corrected
by an element of $2G$ with logarithm $O(2^j)$, then divides this point by $2^j$. In particular
$T\ge2^{\lceil d/2\rceil}$.

Hence $B$ contains $\ker(G/2G\to\Lambda/2\Lambda)$. As $B'$ is stable under addition of
the image of $a_\infty$, a nonzero element of the kernel of $\bar\sigma$ would give a
nondistinguished Selmer element mapping into $B'$, so $\bar\sigma$ is injective. For the same
reason, the inverse image under $\sigma$ of the subspace just constructed has dimension at most
$\varepsilon_n$, which proves the dimension bound in \eqref{eq:closure}.

\subsection{Odd-order torsion on a theta divisor}\label{sec:theta}

It remains to compute $X_d(K)\cap(\Gamma_\infty+G[2'])$ outside a set of curves of density zero.
In odd degree this follows from the next lemma, which Section~\ref{sec:line} also uses.

\begin{lemma}\label{lem:theta}
Outside a set of curves of density zero, for every geometric
Weierstrass point $O$ of $C$, the translate
\[
 W_{g-1}^{O}\coloneqq\{[Z-(g-1)O]\mid Z\ge0,\ \deg Z=g-1\}
\]
contains no nonzero element of $G[2']$.
\end{lemma}
\begin{proof}
Over the algebraic closure any marked Weierstrass point can be sent to infinity, and the exceptional
locus remains closed and proper after the marking is forgotten, since there are finitely many
choices. For each fixed odd order, it therefore suffices to treat the geometric generic curve in odd
degree with a marked Weierstrass point.

Fix an odd integer $a>1$. We claim that over the complex coefficient space of separable monic
polynomials of degree $2g+1$, the cover marking a point of exact order $a$ on the Jacobian is
connected. By A'Campo's monodromy theorem \cite{AC} (see also \cite{El}) for the braid group on
$2g+1$ strands, the symplectic monodromy image contains the full level-two congruence subgroup of
$\operatorname{Sp}_{2g}(\Z)$, so it suffices to show that this subgroup acts transitively on
primitive vectors in $(\Z/a\Z)^{2g}$. Given two such vectors, choose an intermediate vector whose
symplectic pairing with each is a unit modulo $a$, by avoiding two hyperplanes modulo each
prime dividing $a$ and using the Chinese remainder theorem. For a pair $x,y$ whose pairing is a unit
modulo $a$, the transvection $w\mapsto w+t\langle w,y-x\rangle(y-x)$ takes $x$ to $y$ modulo $a$
for a suitable even integer $t$, using any integral lifts. This proves transitivity, and since the
base is smooth, the connected finite étale cover is irreducible.

Next, let $\Theta$ be the theta divisor of a complex principally polarized abelian variety, and let
$\ell$ be a prime. We claim that every coset of the $\ell$-torsion subgroup has at least two points
outside $\Theta$. Let $s\in H^0(\OO(\Theta))$ cut out $\Theta$. By the irreducibility of the theta
group representation on $H^0(\ell\Theta)$, recalled by Auffarth, Pirola and Salvati Manni
\cite[\S~2]{APS}, the translates of $s^\ell$ by the theta group span $H^0(\ell\Theta)$. This linear
system is base point free, so the entire coset cannot lie in $\Theta$. If only one point lay outside
$\Theta$, the $\ell^{2g}$ translates of $s^\ell$ indexed by the $\ell$-torsion would have linearly
independent evaluations on the coset, contradicting $h^0(\ell\Theta)=\ell^g$. Now let $\ell\mid a$
be prime and take a point of order $a$. By primary decomposition, its coset modulo the
$\ell$-torsion consists of points of order $a$ with at most one exception. As at least two points of
the coset lie outside $\Theta$, the theta divisor cannot contain all points of exact order $a$.

Because $W_{g-1}^O$ is a translate of the theta divisor of the Jacobian, the relative locus of
marked torsion points in $W_{g-1}^O$, which is closed by properness, is a proper subset of the
irreducible cover. Its image under the finite projection to coefficient space is therefore a proper
closed subset, so for each fixed $a$ it lies in the zero set of a nonzero polynomial and has density
zero. To pass to all odd $a$, exhaust the separable $2$-adic locus by finite collections of disjoint
trivializing balls. The torsion groups are fixed on each ball, so on each finite collection only
finitely many orders occur in $J(K)$, and the density of the complement tends to zero.
\end{proof}

In odd degree, $\Gamma_\infty=0$ and $X_d(K)\subseteq W_{g-1}^{\pin}$ for $d<g$, so
Lemma~\ref{lem:theta} and Section~\ref{sec:equi} prove Proposition~\ref{prop:transfer} for
$d<g$. For $d=g$ the bound \eqref{eq:transfer} is automatic, because $X_g(K)=G$ gives
$T^*=2^g$.

\subsection{The subgroup generated by the points at infinity}\label{sec:line}

The next lemma completes the proof of Proposition~\ref{prop:transfer} in even degree, where
$\Gamma_\infty$ is one-dimensional.

\begin{lemma}\label{lem:line}
In even degree, outside a set of curves of density zero, for all
$d\le g-2$ we have
\[
                 X_d(K)\cap(\Gamma_\infty+G[2'])=S_d.
\]
\end{lemma}
\begin{proof}
We write $P=\pin$ and $P'=\pinf$, because $P$ will vary on a fixed curve, and put
$\ell(Z)=\log[Z-\iota Z]$. Represent a class in $X_d(K)\cap(\Gamma_\infty+G[2'])$ by an effective divisor, and remove all
points at infinity and full fibers from it. If a nonempty residual divisor $Z$ of degree $m\le d$
remains, then
\[
 [Z-mP]\in \Gamma_\infty+G[2'],\qquad
                   \ell(Z)=t\ell(P)\quad(t\in K),
\]
because $\ell(Z)=2\log[Z-mP]-m\log a_\infty$. By Section~\ref{sec:equi} we may assume that
$a_\infty$ has infinite order. If $\ell(Z)=0$, the coefficient of $a_\infty$ in the pro-$2$ part of
$[Z-mP]$ must then be $m/2$, so $m$ is even and $[Z-(m/2)\mathcal H]$ has odd order. For a
geometric branch point $O$ we have $\mathcal H\sim2O$, and adding $g-1-m$ copies of $O$ shows that
this class belongs to $W_{g-1}^O$. By Lemma~\ref{lem:theta} it is zero, and the proof of
Lemma~\ref{lem:classes} then forces $Z$ to be a sum of fibers.

It remains to exclude nonzero proportional logarithms. This condition on the coefficients, including
disjointness from $P$ and $P'$, is subanalytic by the local charts of Section~\ref{sec:equi}. As
subanalytic sets have null boundary, the congruence exhaustion there gives density zero when the
interior is empty, so it suffices to rule out an open ball of exceptions. In
such a ball, choose coefficients algebraically independent over $\Q$. By \cite{Za}, applied over the
field they generate, the Jacobian of this fixed curve has geometric endomorphism ring $\Z$. We
move $P$ in a small disk on this curve. After the change of coordinates $x\mapsto x/(1+ux)$ and
division of the transformed binary form by $f_\infty(u)=u^{2g+2}f(1/u)$, which is a square near
$u=0$, the resulting equation stays in the ball. Stratifying the subanalytic incidence set into
analytic manifolds and applying the rank theorem on a stratum projecting with rank one \cite{DD}, we
would obtain an analytic arc of solutions with varying $P$. After shrinking to a stratum on which the
multiplicities in $Z$ are constant, we follow the geometric points of the support of $Z$
analytically over a finite extension of $K$, by the implicit function theorem at simple roots.

To exclude such an arc, work over an algebraically closed constant field of characteristic
zero, and let $\mathcal A$ be the Zariski closure in $J^2\times\Lie(J)^2$ of the arc traced by the
two classes $[P-P'],[Z-\iota Z]$ and their logarithms. As the logarithms are proportional,
$\dim\mathcal A\le1+m+g+1\le2g$. The $2g$ invariant differentials on $J^2$, minus the corresponding
coordinate differentials on $\Lie(J)^2$, annihilate the nonzero derivation $\partial$ along the arc,
so they are dependent over the function field of $\mathcal A$. We claim that a minimal dependence
$\sum_i c_i\omega_i=0$, normalized so that $c_1=1$, has constant coefficients. Taking its exterior
derivative and contracting with $\partial$, valued in the Laurent series field, we find
$\sum_{i>1}(\partial c_i)\omega_i=0$, because $d\omega_i=0$ and $\omega_i(\partial)=0$. These forms
are independent even after scalar extension, so every $\partial c_i=0$, and the constants of Laurent
series differentiation are the ground field.

Consequently a nonzero invariant differential pulls back to an exact form on $\mathcal A$. Its
primitive is constant, since the map to the abelian variety extends to a smooth projective
resolution, where a pole would give a pole of the differential. Hence the projection lies in a
translate of a proper abelian subvariety, because the form annihilates every sum of differences of
the image, and the closures of these sums stabilize at the generated abelian subvariety. As
$\End J=\Z$ and $J$ is simple, complete reducibility shows that some nontrivial integral linear
combination of $[P-P']$ and $[Z-\iota Z]$ is constant, with nonzero coefficient on $[Z-\iota Z]$.
On differentiating this combination, the distinct $x$-coordinates of $P$ and of the points of $Z$
give linearly independent vectors $(1,x,\dots,x^{g-1})$ by the Vandermonde determinant, since
$m+1\le g$, while branch points in the support are constant. Hence the coefficient on $[P-P']$ is
zero and all points of $Z$ are constant. The fixed nonzero vector $\ell(Z)$ then cannot be
proportional to $\ell(P)$ on a disk, because the derivative of $\ell(P)$ would have to lie in that
fixed line while the vector $(1,x(P),\dots,x(P)^{g-1})$ varies.
\end{proof}

\subsection{The two local images}\label{sec:local}

We define a second local image, formed by the directions of the logarithms of points of
$X_d(K)$. For
$u\in\Lambda\smallsetminus\{0\}$, let $j$ be maximal with $u\in2^j\Lambda$, the \emph{level} of
$u$, and let $\rho(u)$ be the image of $2^{-j}u$ in $\PP(\Lambda/2\Lambda)$, which we identify with
the corresponding nonzero vector since $k=\F_2$. Set
\[
 I\coloneqq\rho\log\bigl(X_d(K)\bigr)\subset\PP(\Lambda/2\Lambda),
\]
where $\rho$ is applied to the nonzero elements of $\log X_d(K)$. The exponent $j$ in the definition of
$B_d(0)$ is likewise the level of the representation. The two images differ in an essential way.
If $\log Q$ is divisible by $2^j$ in $\Lambda$, then $Q$ is divisible by $2^j$ in $G$ up to torsion,
whereas computing $B$ requires dividing $Q$ itself.

\begin{theorem}\label{thm:local}
Let $1\le d\le g$. In either family, for some absolute $A$ and
$a$ as in Theorem~\ref{thm:quant}, we have
\begin{align}
 \mathbb E\#I&\ll 4^d/\sqrt{d+1},\label{eq:Imean}\\
 \mathbb E T&\ll 2^d\min\{2^{\lfloor d/2\rfloor},
                    d+1+(g+1)^A2^{-d/A}\},\label{eq:Tmean}\\
 \mathbb E T^*&\ll 2^d\min\{2^{\lfloor d/2\rfloor},
                    (d+1)^a+(g+1)^A2^{-d/A}\}.\label{eq:starmean}
\end{align}
Moreover, for each fixed $d$, with absolute implied constants,
\[
 \liminf_{g\to\infty}\mathbb E\#I\gg\frac{4^d}{\sqrt{d+1}},
 \qquad
 \liminf_{g\to\infty}\mathbb E T\gg
                    \frac{2^{d+\lfloor d/2\rfloor}}{\sqrt{d+1}} .
\]
\end{theorem}

As $T^*\ge T$, these bounds show that the best exponential bases for uniform bounds are $4$ for
$\mathbb E\#I$ and $2\sqrt2$ for both $\mathbb E T$ and $\mathbb E T^*$. We prove \eqref{eq:Tmean}
in Section~\ref{s:9}, \eqref{eq:Imean} in Section~\ref{s:10}, the even-degree case of
\eqref{eq:starmean} in Section~\ref{sec:even}, and the lower bounds in Section~\ref{s:11}.

\begin{proof}[Proof of Theorem~\ref{thm:quant} assuming Theorem~\ref{thm:local}]
Take $\UU=R^n$ in Proposition~\ref{prop:transfer}. If
$d<g-\varepsilon_n$ we obtain
\[
             1-\delta_{g,d}\le 2^{1-g}\mathbb E T^* ,
\]
so \eqref{eq:global} follows from \eqref{eq:starmean}. The same bound holds for the failure of the
stronger conclusions of Proposition~\ref{prop:transfer}. In the remaining cases $d\ge g-1$, and
\eqref{eq:global} follows from $1-\delta_{g,d}\le1$.
\end{proof}
\section{The integral model and the logarithm}\label{sec:picard}

This section studies the integral model of $C$, its Picard filtration and the linear forms
annihilating the logarithm modulo two, which Sections~\ref{sec:vol} to~\ref{s:11} use to bound the
local images of Theorem~\ref{thm:local}.

Put $S=R^g$, and identify $\Lie(J)(K)$ with $K^g$ via the basis
\[
             x^i\,\frac{dx}{2y},\qquad 0\le i<g,
\]
of regular differentials on $C$. The wedge product of the corresponding invariant differentials
defines a Haar measure on $G$, normalized so that $S$ has additive volume $1$. Let $V$ be the volume
of $G$, which is locally constant in the coefficients by the determinant of the frame at the
identity. Put
\[
 i_\Lambda\coloneqq[\Lambda:\Lambda\cap S],\qquad
 M\coloneqq\min\{m\ge0\mid\Lambda\subseteq2^{-m}S\},
 \qquad D\coloneqq v(\disc(f)).
\]

\subsection{The special fiber}\label{s:3}
We extend line bundles on $C$ to reflexive sheaves on the integral model and bound the sections of
their reductions. Write $F=\bar f=a^2+xb^2$ over $k$, and
regard $b$ as a binary form of degree $g$ by homogenizing. In odd degree $b$ is monic of degree $g$,
and in even degree $b=0$ with probability $2^{-g-1}$. Throughout Section~\ref{sec:picard} we assume
that $b\ne0$.

Let $\mathcal X$ be the finite flat double cover of $\PP^1_R$ with charts
\[
 y^2=f(x),\qquad z^2=f_\infty(X)=X^{2g+2}f(1/X),\quad
 X=1/x,\quad z=y/x^{g+1}.
\]
The pushforward of its structure sheaf is $\mathcal O\oplus\mathcal O(-g-1)$. Write $\mathcal X_j$
for its reduction modulo $2^j$ and put $Y=\mathcal X_1$. The special fiber $Y$ is geometrically
integral because $F'=b^2\ne0$. The hypersurface $\mathcal X$ is Cohen--Macaulay and regular in
codimension one, hence normal. In even degree the two sections at infinity meet in $Y$, and their
common point is smooth precisely when $a_1$ is odd.

Let $H$ be twice the degree, counted with multiplicity, of the part of the divisor of $b$ supported
at points over which the total space $\mathcal X$ is nonregular, including the contribution at
infinity. Section~\ref{s:5} gives a criterion for nonregularity in terms of $f\bmod4$.

The facts we need about reflexive extensions follow from the rank-one divisor correspondence and the
depth criterion for reflexivity on normal surfaces \cite[Tags 031S, 0AVB, 0EBK, 0EBM]{Stacks}. Every
line bundle on $C$ has a rank-one reflexive extension $\mathcal{F}$, the divisorial sheaf of the
closure in $\mathcal X$ of a divisor on $C$. It is unique up to isomorphism, because the special
fiber, the only vertical prime divisor, is principal, and it is compatible with invertible twists.
Having depth two at closed points, $\mathcal F$ is flat over $R$, and its reduction
$\mathcal G\coloneqq\mathcal F|_Y$ is torsion-free of rank one, with Euler characteristic $d+1-g$
in degree $d$. A section is \emph{primitive} if its reduction is nonzero, and every nonzero generic
section can be scaled to a primitive one by taking a primitive element in the finite free module of global
sections.

The pushforward $E$ of $\mathcal F$ to $\PP^1_R$ is locally free of rank two, because it has depth
two over the regular local rings of $\PP^1_R$ (alternatively, lift a basis of its torsion-free
reduction over each residue DVR), and $\deg E=d-g-1$ if $\deg\mathcal F=d$. Twist $E$ by
a large power of $\OO(1)$ and restrict it to the divisor of a section of that power. By Serre
vanishing and base change, the kernel and cokernel of the resulting map of finite free $R$-modules
compute $H^0$ and $H^1$ of $\mathcal F$ on $\mathcal X$ and on every
$\mathcal X_j$. By Smith normal form, if $\mathcal F$ has a primitive section on every
$\mathcal X_j$, then it has a nonzero section on $C$.

On the normalization $\PP^1_t$ of $Y$ we have $x=t^2$ and $y=a(t^2)+t b(t^2)$. In degree $2g+2$ the
homogeneous decomposition is $F_h=a_h^2+XZb_h^2$, where the odd polynomial is homogenized with a
factor $Z$, so the same description applies at infinity with the reciprocal variables. Let $P$ be a
closed point in the zero locus of $b_h$, of multiplicity $m$ and degree $q_P$, and let $u$ be a
parameter on the normalization over its residue field. Since $b(t^{2})$ is $u^{2m}$ times an even
unit, the completed local ring is $B_m$, where
\[
 B_j=k_P[[u^2]]+u^{2j+1}k_P[[u^2]],\qquad B_0=k_P[[u]].
\]

Inside the pushforward of the torsion-free pullback of $\mathcal G$ to $\PP^1_t$, the completed
stalk of $\mathcal G$ at $P$ generates $B_{0}$. After scaling by a unit it contains $B_{m}$, so it is
some $B_c$ with $0\le c\le m$, because $B_{0}/B_{m}$ is cyclic over $k_P[[u^2]]$. Put
\[
 l_P=m_P-c_P,\qquad m_P=m,\quad c_P=c,\qquad \alpha(\mathcal G)=\sum_P q_P l_P,\qquad L=d-\alpha(\mathcal G).
\]
Comparing Euler characteristics shows that the torsion-free pullback has degree $L$, and
$2\alpha\le H$ because $\mathcal G$ is locally free at the points where $\mathcal X$ is regular.
Sections of $\mathcal G$ are therefore homogeneous polynomials of degree $L$ subject to the local
gluing conditions.

We claim that, for $d\le g$, the product of any two sections is a square, so that all nonzero
sections have the same squarefree part. At each point $P$ the product is even in $u$ through order $2c_P-1$,
because the gluing unit is squared. Its differential, taken in local square frames, is therefore a
section of $\mathcal O(2L-2)$ vanishing to order at least $2c_P$ at each $P$. As
$\sum q_Pc_P=g-\alpha$, this section is zero for $d\le g$, and the product is a square. In
particular
\[
                  h^0(Y,\mathcal G)\le 1+\lfloor L/2\rfloor\quad(L\ge0),
\]
and there are no nonzero sections when $L<0$.

\subsection{The Picard filtration}\label{sec:fil}
We filter the classes that extend to the model and compute the logarithm on the filtration, which
identifies $V$ with $[J(K):\mathcal P]$. Let $\mathcal P\subseteq G$ consist of the degree-zero
classes that extend to invertible sheaves on $\mathcal X$, and $\mathcal U_j$ of those whose
extension is trivial on $\mathcal X_j$. Gluing along the normalization $\PP^1_t\to Y$ gives
$\Pic^0(Y)(k)=\prod_P B_0^\times/B_{m_P}^\times$, a group of order $2^g$ and exponent dividing two.
Since $H^2(Y,\mathcal O)=0$, all line bundles lift through the thickenings, and they algebraize by
formal existence \cite[III, \S5]{EGA}. In particular, an invertible sheaf of degree one on
$\mathcal X$ exists even when both sections at infinity pass through a singularity. The classes in
$\Pic^0(Y)(k)$ can also be represented by differences of divisors supported on any prescribed
nonempty open subset of the smooth locus of $Y$, by taking a large twist and prescribing nonzero
values at the finitely many omitted points, and such divisors lift over unramified extensions.

\begin{lemma}\label{lem:filtration}
We have
\[
 \mathcal P/\mathcal U_1=\Pic^0(Y)(k),\qquad
 \log:\mathcal U_j\xrightarrow{\sim}2^j S\quad(j\ge1),\qquad
 [J(K):\mathcal P]=V .
\]
\end{lemma}
\begin{proof}
A line bundle trivial modulo $2^j$ has, after we lift its trivializations on the
two affine charts, a formal transition function $1+2^jh$. Its logarithm in
$H^1(\mathcal X,\mathcal O)$ is represented by $\log(1+2^jh)$, which converges in the completed
rings and is independent of the choices modulo coboundaries. For $j\ge2$ the exponential is an
inverse. For $j=1$ the first digit is $h-h^2$, which represents the same class as $h$ because
squares on $Y$ come from the base. As global units lift, the units sequence gives
$\mathcal U_j/\mathcal U_{j+1}=H^1(Y,\mathcal O)$, which proves the claim also for $j=1$.

The Čech quotient has basis $y/x,\ldots,y/x^g$, from the second summand of the pushforward. Its
dual basis under the residue pairing is $x^i\,dx/(2y)$, up to a common sign, because the trace
after multiplication by $y$ gives $x^i dx$. The formal logarithm just constructed has identity
differential, so it agrees with the abelian logarithm \cite{Z} near zero, and hence on all of
$\mathcal U_1$ by multiplication. More explicitly, the transition functions obtained by
exponentiating small linear combinations of the basis give local Picard coordinates by the inverse
function theorem, since their tangent classes form that basis. The formal description is compatible
with these coordinates by algebraization, or by the formal completion of the relative Picard functor
\cite[Ch.~8]{BLR}. Consequently $\mathcal U_1$ is open of volume $2^{-g}$, and $\mathcal P$ has
volume one.

The computation for $\mathcal U_j$, $j\ge2$, works on any flat double cover with the same
pushforward and injective restriction on $\mathcal U_1$, in the differential frame dual to its own
cohomology. At level one the isomorphism with $2S$ also uses the vanishing of Frobenius on $H^1$.
\end{proof}

Write $\Lambda_0=\log\mathcal P$ and $T_0=\ker(\log)\cap\mathcal P$, and put $r = \#T_0$. As
$2\mathcal P$ lies in $\mathcal U_{1}$, on which $\log$ is injective, $T_{0}$ consists of
$2$-torsion. Counting the kernel and image of $\mathcal P/\mathcal U_{1}$ under $\log$ modulo $2S$
gives
\[
 2S\subseteq\Lambda_0\subseteq S,\qquad [S:\Lambda_0]=r,\qquad
 [\Lambda:\Lambda_0]\le V .
\]
In particular $i_\Lambda\le V$, and $2^M\le i_\Lambda$ because $2^M$ is the exponent of
$\Lambda/(\Lambda\cap S)$. Identifying linear forms on $S/2S$ with polynomials $A$ of degree less
than $g$ via the differential basis, put $L_0\coloneqq\Lambda_0/2S$ and $W\coloneqq L_0^\perp$.

\subsection{Linear forms annihilating the logarithm modulo two}\label{s:4}
We determine $W$, up to at most one dimension, in terms of the factorizations of $F$, and construct
small representatives of the classes in $T_0$. Let $\nu(F)$ be the number of distinct monic irreducible factors of $F$ in $k[x]$,
and put
\[
 W^0=\{\sqrt{U'\check U'}:F=U\check U,\ U\text{ monic squarefree},
               \ \deg U\text{ even if }n=2g+2\}.
\]

\begin{lemma}\label{lem:forms}
The set $W^0$ is a subspace of $W$ of index at most two. In odd degree
$W=W^0$ and $r=2^{\nu(F)-1}$. In both cases $r\le2^{\nu(F)}$.
\end{lemma}
\begin{proof}
For a closed point $P=(\alpha,\beta)$ of the finite smooth locus of $Y$ and a polynomial $A$ of
degree $<g$, put
\[
 u_P(A)=\Tr_{k_P/k}
       \frac{\beta A(\alpha)}{F'(\alpha)}.
\]
For a degree-zero sum of such points, the sum of these functionals is the pairing of $A$ with
$\log$ modulo two. To see this, lift the points, integrate from each lift to its image
under $\iota$ in the parameter $y$, and divide by $-2$. This suffices because the differences between
the lifts and their images under $\iota$ sum to twice the original class up to sign. The coefficient
of the linear term in the differential is even because $dx/dy=2y/f'$, and the higher terms in the
primitive disappear because $j-v(j)\ge2$ for $j\ge3$. This integral computes the logarithm, because
at a smooth point the formal parameter $y-y_0$ identifies the residue disk with the open unit disk,
and by the N\'eron mapping property \cite[Ch.~1]{BLR} the map of this disk to the Jacobian with the
center subtracted lands in the formal group, where integrating the invariant forms computes the
logarithm by Lemma~\ref{lemma:11}.

Since these divisors generate and their degrees generate $\Z$, we have $A\in W$ if and only if
$u_P(A)=c\deg P$ at every finite smooth point, for a common $c\in k$. In odd degree the smooth
branch point at infinity permits $c=0$. Squaring inside the trace gives the same test for
$H_A=FA^2/(F')^2$.

For $c=0$ we claim that the trace test gives $H_A=\chi^2+\chi$ for a rational function $\chi$,
possibly with a pole at infinity. Using the perfect residue fields and partial fractions, we
subtract terms of this form to remove the even leading pole orders. Suppose that a pole of odd order
$j$ remains. There we prescribe a local unit $1+e_0u^j$ modulo $u^{j+1}$, with $e_0$ chosen so that
its product with the leading coefficient has trace one, and at the other excluded places, including
infinity if necessary, a unit congruent to one to high order. By weak approximation a rational
function $p$ realizes these local conditions. As the trace test holds at every other zero or pole of
$p$, the product of the remaining function with $dp/p$ has total residue trace one, contradicting
the residue theorem. The constant that remains is zero by the trace test at a point of odd degree,
which proves the claim.

It remains to solve the equation. The finite pole bounds show that $a_0=F'\chi$ is a polynomial. In
odd degree we take $\chi(\infty)=0$, so that $\deg a_0<n$, and in even degree the equation gives
$\deg a_0\le2g=n-2$. Now
\[
 a_0(a_0+F')=FA^2,\qquad a_0'=A^2,\qquad
                     (a_0/F)'=(a_0/F)^2 .
\]
All poles of $a_0/F$ are simple of residue one, so $a_0/F=U'/U$ for a squarefree divisor $U$ of $F$,
and in even degree the degree bound forces $\deg U$ to be even. For the converse, substitute
$\chi=U'\check U/F'$. The map sending a set of prime factors of $F$, with product $U$, to $A$ is
additive under symmetric difference because $A^2=(FU'/U)'$. Its kernel consists of the empty set and
the set of prime factors of odd multiplicity in $F$, which are distinct because $b\ne0$.
\end{proof}

By Hensel's lemma the pairwise
coprime primary factors of $F$ lift to a factorization of $f$ over $R$. Let $U$ be the product of
some of the lifted factors, of degree $w$, with $w$ even in the even family, and balance the branch
divisor of $U$ by $w\pin$ in odd degree or by $(w/2)\mathcal H$ in even degree. The resulting classes
extend invertibly, because locally the ideal $(U,y)$ is generated by $y$ where $f/U$ is a unit and
is the unit ideal where $U$ is a unit. They form a subgroup of $T_0$ of index at most two, equal to
$T_0$ in odd degree, because the classes are distinct up to complementation by the usual
branch-divisor description of $J[2]$ (or the pole calculation in the proof of
Lemma~\ref{lem:classes}), and counting admissible subsets gives at least $\#W^0$ of them.

To see that these representatives are small, let $U$ be the factor of smaller degree in such a
factorization of $f$, and suppose that its class in $T_0$ becomes effective after twisting by
$m\pin$ in odd degree or by $(m/2)\mathcal H$ in even degree, where $m\le g$ and $m$ is even in the
latter case. Then $w\le m$. The sign is immaterial for $2$-torsion, so we may use the ideal
$(U,y)$ and allow the additional poles from the balancing divisor. Since $m+w\le2g$ in odd degree
and $m+w\le2g+1$ in even degree, where the sum is even, the section must be a polynomial in $x$
divisible by $U$. This forces $2w\le m+w$.
\section{The volume of the Jacobian}\label{sec:vol}

This section bounds the volume $V$, which by
Lemma~\ref{lem:filtration} is the number of cosets in $G$ of the
subgroup $\mathcal P$ of classes extending to line bundles on the
integral model, and which therefore enters every count of local images.
In Theorem~\ref{thm:volume} we allow $b=0$, and then set $H=2g+2$.

\begin{theorem}\label{thm:volume}
For either choice of $n$ and every separable equation, we have
\[
 2S\subseteq\Lambda,\qquad 2^M\le i_\Lambda\le V\in\Z_{\ge1}.
\]
There are an absolute constant $C$ and, for every $\varepsilon>0$, a
constant $C_\varepsilon$ such that
\[
 \log_2 i_\Lambda\le\log_2 V\le
 \min\left\{3(D+H),\
  \tfrac7{50}D+\tfrac{17}{2}H+C,\
  (\tfrac18+\varepsilon)D+C_\varepsilon(H+1)\right\}.
\]
The mean volume is
\[
 \mathbb E V=
 \begin{cases}
  2-2^{-g}&\text{if }n=2g+1,\\
  4+O((g+1)^3\,2^{-g})&\text{if }n=2g+2 .
 \end{cases}
\]
For $p,s\ge0$,
\begin{equation}\label{eq:mom}
 \sup_g\mathbb E[V^p2^{sD}]<\infty
 \qquad\text{if}\qquad s+\frac{216}{875}p<\frac12.
\end{equation}
The supremum in \eqref{eq:mom} is infinite if $s\ge1/2$ or $p+8s>4$.
Finally, $\sup_g\mathbb E[V2^{uH}]<\infty$ for $0\le u<1/2$, and the
threshold $1/2$ is sharp.
\end{theorem}

In particular, \eqref{eq:mom} allows $p<875/432$ when $s=0$, and
$s<443/1750$ when $p=1$. We also prove the refinement
\[
 M\le 3D+6\deg N_1+2\log_2\tau(N_2)\quad (N\ne0),\qquad
 M\le3D\quad(N=0),
\]
where $N=N_1N_2$ is the homogeneous gcd of Sections~\ref{s:5}
and~\ref{s:6}. For use in Section~\ref{sec:gap}, let $\mathcal V_1$
and $\mathcal V$ be the subsets of the separable locus on which $V=1$
and $V\in2^{\Z_{\ge0}}$, respectively.

Sections~\ref{s:5}--\ref{s:6} develop the integral formula and the
moment and pointwise bounds, and Sections~\ref{s:13}--\ref{sec:sqpoint}
adapt them to the even family, including $b=0$.
Section~\ref{sec:count} uses only the statement of
Theorem~\ref{thm:volume}.

\subsection{An integral formula for the volume}\label{s:5}
Assume $b\ne0$, so that $V$ counts classes of rank-one reflexive
sheaves modulo invertible twists. We represent each local class by a
family of pairs of polynomials $(U,v)$ of mass one, and average over
$f$ to obtain the means of $V$.

For monic $U\in R[x]$ of degree $m$ put $A_U = R[x]/U$.
Below, $v$ ranges over the solutions of $v^{2} = f$ in $A_U$, each
represented by its polynomial of degree less than $m$, and $f =
v^{2}+UQ$ defines $Q$. With $dU$ the probability Haar measure on
the lower coefficients of $U$, define
\[
 T_U(f)=\sum_{\substack{v^2\equiv f\bmod U\\ \bar U\mid\bar Q}}
       |\Res(U,2v)|_2^{-1},\qquad
 Z_m(f)=\int T_U(f)\,dU,\qquad Z_0=1 .
\]
We omit the null set of $U$ that are inseparable or share a root with
$f$. Every pair counted in $T_U(f)$ has $\bar U\mid b$,
since $F\equiv\bar v^2\pmod{\bar U^2}$.

\begin{proposition}\label{prop:integral}
For monic $D_0\in k[x]$, write $Z_{D_0}$ for the restriction of the
integral defining $Z_m$ to the $U$ with $\bar U=D_0$. At infinity, write
$Z^\infty_j$ for the same integral formed with $f_\infty$ and
$\bar U=X^j$, and set $m_\infty=g-\deg b$. Then
\[
 V=V_{\rm fin} V_\infty,\qquad
 V_{\rm fin}=\sum_{m=0}^g Z_m,\qquad
 V_\infty=\sum_{j=0}^{m_\infty}Z^\infty_j .
\]
More precisely, $Z_{D_0}$ counts the tuples of finite local classes
with deficit $\ord_P D_0$ at each finite site $P$, and similarly at
infinity. In odd degree $V_\infty=1$, so $Z_m$ counts the cosets of
$\mathcal P$ of deficit $m$.
\end{proposition}

\begin{proof}
We construct, at one finite site, an analytic family of pairs
representing a given local class and compute its Jacobian. We then
show that the family is injective, combine the sites, separate the
cosets, show that every counted pair arises, and glue.

Fix a finite site $P$ of degree $q$ and a lift of $P$, and let
$\mathcal B$ be the completion of $R[x]$ at $(2,P)$. Over the unramified
extension of $R$ of degree $q$, Hensel's lemma
applied to a root $\alpha$ of $P$ identifies $\mathcal B$ with the
power series ring over that extension in a parameter lifting $x-\alpha$.
A rank-one
reflexive module is free of rank two over $\mathcal B$, because $2$
and the parameter form a regular sequence on it, so a basis modulo $2$
lifts to a basis by Nakayama's lemma and the absence of $2$-torsion.
Multiplication by $y$ has trace zero and square $f$, so its matrix in a
basis lifting $1$ and $u^{2c+1}$ in the translated description $B_c$ of
Section~\ref{s:3} is
\[
 \begin{pmatrix}v_0&W_0\\ U_0&-v_0\end{pmatrix},
 \qquad v_0^2+U_0W_0=f .
\]

Write $m_{P} = \ord_P b$. As $y$ is an even term plus $u^{2m_P+1}$
times an even unit, $U_0$ and $W_0$ have orders $l = m_{P}-c$ and
$m_{P}+c+1$, respectively, in the parameter modulo $2$. If $l = 0$,
then $U_0$ is a unit, the first basis vector generates, and the module
is invertible. Otherwise, for each $h\in R[x]$ of degree less than
$ql$, add $h$ times the second basis vector to the first. The new lower
entry and diagonal are
\[
 U(h)=U_0-2v_0h-W_0h^2,\qquad v(h)=v_0+W_0h .
\]

As $\bar W_0$ has order above $l$, the reduction of $U(h)$ has order
$l$ for every $h$, so the ideal of $U(h)$ is generated by a unique
monic $D_h$ of degree $ql$ over $R$ reducing to $P^l$. One
construction is the characteristic polynomial of $x$ on
$\mathcal B/U(h)$. By Weierstrass division in the unramified parameter
this quotient is free of rank $ql$ over $R$, with basis
$1,x,\ldots,x^{ql-1}$ by reduction, and the resulting map
$R[x]/D_h \to \mathcal B/U(h)$ is an isomorphism. So is the surjection
$\mathcal B/(D_h)\to\mathcal B/U(h)$, whose source has the same rank by
Weierstrass division. Alternatively, apply Weierstrass preparation over
the unramified ring and multiply by the conjugate monic polynomials in
$x$. Only the factor at the chosen root is a nonunit in the chosen
local coordinate.

The coefficients of $D_h$ are analytic in $h$, because the division
algorithm, or successive correction of the unit and the monic factor,
works over a restricted power series ring on a small ball of
coefficients. For the latter, shrink the ball so that $h$ is constant
modulo $2$, then lift the factorization modulo
successive powers of $2$, dividing at each correction by the fixed
monic reduction after removing the reduced unit. The corrections
converge in the coefficient Gauss norm.

Let $v_{h}$ be the unique representative of $v(h)$ modulo $D_h$ of
degree less than $ql$. Scaling the second basis vector by a unit and
adding a multiple of the first gives lower entry
$D_h$, diagonal $v_{h}$ and upper entry $(f-v_{h}^{2})/D_h$. Modulo $2$
this upper entry is divisible by $P^l$, as the original one is, and a
change of representative adds a multiple of $D_h$ modulo $2$.

Differentiating the factorization of $U(h)$ as a unit times $D_h$
modulo $D_h$ identifies the derivative of $h\mapsto D_h$ on the free
quotient $R[x]/D_h$ with multiplication by $-2v_{h}$ times a unit,
whose determinant has absolute value
\[
 |\Res(D_h,2v_h)|_2 .
\]
This determinant is nonzero almost everywhere. At a root of $f$ in
this residue disk, the equations $U(h) = v(h) = 0$ impose at most one
value on $h$ unless $U_0,v_0,W_0$ all vanish there, and by
differentiation of $f=v_0^2+U_0W_0$ that would contradict the
simplicity of the root. The exceptional sets are thus null affine
conditions, and off them the inverse function theorem shows that
inseparable $D_h$ occur on a null set.

The pair $(D_h,v_h)$ determines $h$. If $h$ and $h'$ give the same
pair, reducing the differences of the values of $U$ and $v$ modulo
$D_h$ gives $W_{0}(h-h') = 0$ and $2v_{h}(h-h') = 0$ there, so $h=h'$,
because the determinant is nonzero and $h-h'$ has degree less than
$ql$.

At the sites with $l>0$ we multiply the polynomials and combine the
values of $v$ by the Chinese remainder theorem. Coprime reductions make
the Jacobian of multiplication a unit, and the condition on the upper
entry is preserved. The combined determinant is the reciprocal of the
weight in the integrand, so the full parameter domain, of measure one,
contributes one. By the matrix normal form, the data determine the
local modules at these sites, and the modules are free elsewhere.

Different cosets give disjoint families, since isomorphism of local
modules can be checked after completion. Indeed, $\operatorname{Hom}$
commutes with completion for finitely presented modules, so an
isomorphism of completions can be approximated modulo the maximal
ideal by a homomorphism, which is surjective by Nakayama's lemma and
injective by rank and torsion-freeness. So if all local classes agree,
the difference is invertible on the
surface. For
$m=0$ there is only the invertible coset.

Conversely, let $(U,v)$ be an integral pair counted in the sum. On the
affine chart, the ideal $(U,y-v)$ has $R[x]$-basis
$U,y-v$, with multiplication matrix
\[
 \begin{pmatrix}v&Q\\ U&-v\end{pmatrix}.
\]
It is reflexive because $2$ and a local parameter form a regular
sequence on it, extends as the unit ideal at infinity since $U$ is
monic, and has generic degree $-m$. Let $P$ be a prime of multiplicity
$l$ in $\bar U$. Separating even and odd powers in
$\bar U^2\mid F-\bar v^2$ gives $\bar U\mid b$ and $\bar U\mid a-\bar
v$. Dividing the reduced local basis by $\bar U(t^2)$ gives
$B_{m_P-l}$, because the second generator is an even term plus
$u^{2(m_P-l)+1}$ times an even unit. So the deficit is $m$, and the
sites with $l>0$ are the primes of $\bar U$.

Let $e_1,e_2$ be the local basis fixed for this class in
the forward construction, and let $\mathfrak e=Ae_1+Ce_2$ be the image
of the generator $U$ under a local isomorphism. The ideal of
$\det(\mathfrak e,y\mathfrak e)$ is $(U)$, and modulo $2$ this
determinant equals $\bar A^2\bar U_0-\bar C^2\bar W_0$. Its order is
$l$, and the second term has larger order, so $A$ is a unit. After
dividing by $A$ and putting $h_{\ast}=C/A$, the determinant generates
$(U(h_{\ast}))=(U)$, and $v(h_{\ast})\equiv v\bmod U$ because
$y\mathfrak e\equiv v\mathfrak e\bmod U$ in this free module.

Let $D_\ast$ be the Hensel factor of $U$ reducing to $P^l$, which
generates $(U)$ in $\mathcal B$. Replace $h_{\ast}$ by its polynomial
representative $h$ of degree less than $ql$ modulo $D_\ast$. Then
$D_\ast$ divides $U(h)$, with unit quotient by the order of the
reduction, so $D_h=D_\ast$ and $v_h$ is the prescribed remainder.
Combining sites recovers the pair.

The coordinates $X,z$ give the formula at infinity in the same way. To
glue, note that the quotient by invertible classes injects into the
product of the local class groups. Each ideal above is invertible away
from its indicated sites, and its horizontal closure extends it by the
unit ideal across the omitted point of $\PP^1_k$. On the reciprocal
chart this uses $\bar U=X^j$, so that the homogenized divisor misses
the origin $x=0$ of the affine chart. Tensor products followed by
double duals therefore realize independent choices, and an invertible
line bundle of degree one adjusts degrees. The same proof gives
$Z_{D_1D_2}=Z_{D_1}Z_{D_2}$ for coprime reductions, and the analogous
formula for local classes of sheaves of any fixed degree.
\end{proof}

To compute the means, fix $U$. Dividing $f$ by $U$ gives an
independent uniform remainder and monic quotient. We change variables
from the remainder to $v$ by squaring in $A_U$ and summing over the
sheets, and the Jacobian $|\Res(U,2v)|_2$ cancels the weight. The
quotient $Q$ remains uniform monic, since it differs from the quotient
of $f$ by the quotient of $v^{2}$. As $n-m\ge m$, the condition
$\bar U\mid\bar Q$ has probability $2^{-m}$, so
\[
 \mathbb E_f T_U(f)=2^{-m},\qquad \mathbb E Z_m=2^{-m},\qquad \mathbb E V_{\rm fin}=2-2^{-g},
\]
and $\mathbb E V=2-2^{-g}$ in odd degree.

Next we condition on $f\bmod4$, in either degree. Take lifts
$\tilde a,\tilde b$ of $a,b$ respecting the degree bounds and the
leading monic term of the decomposition, and put
\[
 e=(f-\tilde a^2-x\tilde b^2)/2\bmod2,\qquad N_{\rm fin}=\gcd(b,e).
\]
These do not depend on the lifts. Let $N$ be the homogeneous gcd of
$e$ and $b$, homogenized to degrees $2g+2$ and $g$, where the chart at
infinity uses the reciprocal decompositions. When $b\ne0$,
the support of $N$ is the nonregular locus, because at a zero of $b$
the two partial derivatives vanish modulo $2$, and evaluating the
equation at an unramified lift with $y=\tilde a$ gives the hypersurface
regularity criterion $e\ne0$ at that point.

For a finite reduction $D_0$ of degree $m\le g$ we have
\begin{equation}\label{eq:m5.1}
 \mathbb E[Z_{D_0}\mid f\bmod4]=\mathbf1_{D_0\mid N_{\rm fin}},
 \qquad
 \mathbb E[V_{\rm fin}\mid f\bmod4]=\tau(N_{\rm fin})
 \quad(b\ne0).
\end{equation}
Here $\tau$ counts monic divisors, or homogeneous divisors up to
scalars. The first identity holds also at $m=g+1$ in even degree, with
the indicator read as simultaneous divisibility.

To prove \eqref{eq:m5.1}, perform the same Jacobian cancellation at
fixed $U$, use independent uniform $v,Q$, and restrict to $D_0\mid\bar
Q$. The prescribed value of $f\bmod 2$ forces $D_0\mid b$ and
fixes $\bar v=a\bmod D_0$ and $\bar Q$ uniquely, with probability
$2^{-n}$. With $f\bmod2$ fixed, the class of $v$ modulo $4$ has no
effect, and that of $Q$ varies freely through a space of dimension
$n-m$ after multiplication by $D_0$. The prescribed value of $f\bmod4$
is attainable if and only if $D_0\mid e$. For necessity, note that
modulo the ideal $(4,2U,U^2)$ we have $v^2\equiv\tilde a^2$ and
$x\tilde b^2\equiv UQ\equiv0$, as $\tilde a-v,\tilde b,Q$ all lie in
$(2,U)$, and that halving a difference divisible by two carries its
membership in $(4,2U,U^2)$ to membership in $(2,U)$, by reduction of
the coefficient of $U^2$ modulo two. Conversely, the difference modulo
$4$ is thereby fixed modulo $D_0$, and all multiples of $D_0$ of degree
below $n$ occur. If attainable, the value of $f\bmod4$ given $f\bmod2$
has probability $2^{-(n-m)}$. Dividing by the probability $2^{-2n}$ of
the class of $f\bmod4$ and multiplying by the measure $2^{-m}$ of the
class of $U$ gives \eqref{eq:m5.1}.

Conditional on $F$, the polynomial $e$ is uniform of degree below $n$,
so
\[
 \mathbb E[V_{\rm fin}\mid F,\ b\ne0]=\sum_{D_0\mid b}2^{-\deg D_0}.
\]
Averaging over $b$ recovers $\mathbb E V_{\rm fin}$ in odd degree. By
regularity, $V=1$ if $N=1$. With $n_0=\deg N$, we also obtain, in odd
degree and in even degree given $m_\infty=0$,
\[
 \Pr(n_0\ge j)=2^{-j}\quad(0\le j\le g),\qquad
 \mathbb E[V\mid n_0=j]=j+1.
\]
To see this, note that $e\bmod b$ is uniform of degree below $g$. For a
fixed monic candidate divisor of degree $j$, simultaneous divisibility
has probability $2^{-2j}$, and given it the two quotients have the
original distribution with degree $g-j$, so the gcd is uniform given
its degree. By induction, summing over exact gcds, the coprimality
probability is $1/2$ in every positive degree and one in degree zero.
The mean divisor count of a monic polynomial of degree $j$ is $j+1$, by
monic division. This also gives the sharp uniform threshold $t<1$ for
$\mathbb E[V2^{t n_0}]$.

\subsection{Discriminant moments and sharpness}\label{s:12}

We prove the bound on $\mathbb E2^{tD}$, $0\le t<1/2$, used in
Section~\ref{s:6}, and the failure of uniform boundedness asserted in
Theorem~\ref{thm:volume}.

For a prime $P$ of degree $q$ and a Haar random monic $G$ of degree
$qj$, put
\[
 A_{P,j}=\mathbb E[\mathbf 1_{\bar G=P^j}2^{D(G)/2}],\qquad A_{P,0}=1 .
\]
To compute $A_{P,j}$, we change variables to the characteristic
polynomial of a generating integral element of an étale $K$-algebra
$L$, and write $d_L$ for the absolute value of the discriminant of its
maximal order. In coordinates for the maximal order the Jacobian has
absolute value $\sqrt{d_L|\disc G|_2}$, by the embedding determinant
and the Vandermonde determinant of the roots. The fibers have size
$|\operatorname{Aut}(L)|$ and nongenerators form a null set, so
$A_{P,j}$ is the mass of algebras with weight
$\sqrt{d_L}/|\operatorname{Aut}(L)|$, with the given residue condition
on a uniform integral element.

For fields $L$ of residue degree $u_L$ and ramification index $e_L$,
the mass with weight $d_L$ is $2^{-u_L(e_L-1)}/u_L$. To see this, work
over the unramified extension of degree $u_L$ and map each uniformizer
to the coefficients of its Eisenstein polynomial. As a uniformizer
generates the ring of integers over the unramified base, the Jacobian
is the absolute relative discriminant. With $Q=2^{u_L}$,
the box of Eisenstein coefficients has measure $Q^{-e_L}(1-Q^{-1})$
and the uniformizers have measure $Q^{-1}(1-Q^{-1})$, so their ratio is
$Q^{1-e_L}$. Descending to $K$ divides the mass by $u_L$, owing to
the action on the embeddings of the unramified subfield. The Krasner
formula of Hou and Keating~\cite[(1.1)--(1.2)]{HK} bounds the number of
embedded fields by $e_L^{2}2^{u_Le_L-u_L}$, so by Cauchy--Schwarz the
mass with weight $\sqrt{d_L}$ is at most $e_L/\sqrt{u_L}$. When $q$
divides $u_L$, a field contributes the factor $P^{u_Le_L/q}$ to the
reduction with probability $q2^{-u_L}$. Repeated factors carry
factorial denominators, so
\[
 \sum_{j\ge0}A_{P,j}z^j
 =\exp\left(\sum_{j\ge1}c_j z^j\right),\qquad
 c_j\le qj^2 2^{-q},
\]
where $c_j$ is bounded by summing over $e_L$ dividing $j$, with
$u_L = qj/e_L$. Evaluating at any fixed $0 < z_{0} < 1$ gives
$A_{P,j} \le C(z_{0}) q 2^{-q} z_{0}^{-j}$ for positive $j$.

Conditional on $F$, the coprime primary factors of $f$ lift
independently with uniform coefficients, because modulo each
successive power of $2$ the differential of the multiplication map is
invertible by the Chinese remainder theorem. Their cross-resultants
are units. For $0 \le t < 1/2$, concavity of $x\mapsto x^{2t}$ bounds
the conditional moment of a primary lift by $(2^{qj}A_{P,j})^{2t}$,
and simple factors have zero discriminant valuation. Bounding the
probability of each prescribed repeated part by that of divisibility
gives
\[
 \mathbb E2^{tD}\le\prod_P\left(1+\sum_{j\ge2}
  2^{-(1-2t)qj} A_{P,j}^{2t}\right)<\infty
\]
uniformly in the degree. For convergence, choose $z_{0}$ so close to
one that the inner geometric series has ratio below one even for
$q = 1$. The sum over $j\ge2$ at $P$ is then
$O_t(q^{2t}2^{-(2-2t)q})$, which is summable.

The threshold $t<1/2$ is sharp. Suppose that a prime $P$ of degree $q$
occurs exactly twice in $F$, and pass to the unramified extension of
degree $q$. Each of the $q$ conjugate residue roots of $P$ carries a
quadratic factor of $f$ with square reduction, whose linear coefficient
is even and whose discriminant is divisible by four. These factors
contribute at least $2q$ to $D$, additively over such $P$.
For $n \ge 3q$, $P$ occurs exactly twice in $F$ with probability
$2^{-2q}(1-2^{-q})$. Bounding the product of the contributions to
$2^{D/2}$ below by one plus the sum of their excesses gives a harmonic
sum, which diverges as $n$ grows because there are asymptotically
$2^{q}/q$ irreducible polynomials of degree $q$, by
counting elements of exact degree $q$ in the finite field. This proves
the failure of
uniform boundedness for $s\ge1/2$.

Scaling shows that no uniform bound holds when $p+8s>4$. Consider the
subfamily $f(x) = 2^{2rn}f_0(x/2^{2r})$, with $r$ a positive integer
and $f_{0}\in R[x]$ monic of degree $n$. It has Haar probability
$2^{-rn(n+1)}$, and the valuation of the discriminant increases by
$2rn(n-1)$. Rescaling $x$ and $y$ in the basis of differentials
multiplies the volume by $2^{rg(g+\varepsilon_n)}$. We restrict $f_0$
to nonsquare reduction, a subset of relative measure at least $1/2$ on
which its volume is at least one. The exponent of two in the resulting
lower bound for $\mathbb E[V^p2^{sD}]$, divided by $r$, is
\[
 pg(g+\varepsilon_n)+2sn(n-1)-n(n+1).
\]
In the stated range it is positive for some fixed large $g$, and
letting $r$ grow gives divergence at that genus. At $p = 1$ this
excludes $s > 3/8$, leaving a gap above the range $s<443/1750$ of
Section~\ref{s:6}.

\subsection{Moment estimates and pointwise control of the index}\label{s:6}

We prove the pointwise bounds of Theorem~\ref{thm:volume}, the
refinement in terms of $N_1,N_2$, and \eqref{eq:mom} away from square
reduction.

Exponential decay of the moments of the strata $Z_m$ rests on a moment
of the resultant. Let $U$ be
a Haar random monic polynomial of degree $m$, and $v$ an independent
Haar random polynomial of degree less than $m$. For every
$0\le t<1$ the moment $\mathfrak R_m=\mathbb E|\Res(U,v)|_2^{-t}$ is
bounded uniformly in $m$. To prove this, write $v=2^jv_0$ with $v_0$
primitive, and let $i$ be the degree of $\bar v_0$. The pair $(j,i)$
has probability $2^{-jm}2^{i-m}$, for $0 \le i < m$. Moreover, $v_0$ is
a unit on the closed disk times a Haar random monic
polynomial of degree $i$. Indeed, factor its monic reduction times the
constant one and lift by monic division. At each digit the independent
corrections are a remainder of degree less than $i$ and a quotient of
degree less than $m-i$, so the monic factor is uniform and the other
factor reduces to one. Dividing $U$ by the monic factor and repeating
gives
\[
 \mathfrak R_0=1,\qquad \mathfrak R_m=(1-2^{-(1-t)m})^{-1}\sum_{i<m}2^{i-m} \mathfrak R_i ,
\]
so the maximum of the preceding $\mathfrak R_i$ grows by at most the
factor $(1-2^{-m})/(1-2^{-(1-t)m})$, whose product converges.

For $U$ as above, the number $N(U)$ of irreducible factors over $K$ satisfies
\[
 \mathbb E B^{N(U)}\ll_B(m+1)^{O_B(1)}\qquad(B>1).
\]
By Hensel's lemma each irreducible factor reduces to a power of one
prime. We treat separately the primes of degree $q$ with
$2^{q} > 2B^2$ and the finitely many others, and combine them by
Cauchy--Schwarz. For the former, bound the number of
factors by the multiplicity and use the Euler product at $1/2$ with
weight $B^{2}$, truncated at degree $m$, whose logarithm is
$O_B(\log(m+1))$ because there are at most $2^{q}/q$ primes of degree
$q$. At each of the others, $j$ factors force membership in the $j$-th
power of the ideal $(2,P)$. In the expansion of $U$ in powers of a monic lift of
$P$, the coefficient of the $i$-th power must then be divisible by
$2^{j-i}$ for $i < j$. For $qj \le m$ these are independent Haar
coefficients by monic division, giving probability at most
$2^{-qj(j+1)/2}$, and for $qj > m$ it is impossible. These Gaussian
tails prove the claim.

Likewise, for a uniform monic $b$ of any degree, every fixed
positive moment of the number $\tau _{m}(b)$ of monic divisors of
degree $m$ is bounded polynomially in $m+1$. Dominate it by
$\prod_{\deg P\le m}(1+\ord_Pb)$, expand each increasing factor by
successive differences, and use the probability bound $2^{-\deg D_0}$
for joint divisibility by a specified divisor $D_0$. The logarithm of
the resulting product is $O(\log(m+1))$ for each fixed moment.

We now bound the moments of the strata. For use in
Section~\ref{sec:double}, we restrict the $Z_m$ to $(b,e)\ne(0,0)$,
setting them to zero on the complement, and also allow $m=g+1$ in even
degree. When $b=0$ the support bound below uses $e$, by
\eqref{eq:m5.1}, and conditioning on the degree of the nonzero
polynomial gives the same polynomial moment bound for the number of
eligible divisors of degree $m$. For $1 < p < 2$ write $\lambda = p-1$.
For fixed
$U$, convexity of $t\mapsto t^p$, the bound $2^{N(U)}$ for the number
of square roots on the nonsingular locus, and the substitution of
Section~\ref{s:5} give
\[
 \mathbb E_f T_U(f)^p\le
 2^{-m+\lambda m+\lambda N(U)}
 \int_{R^m}|\Res(U,v)|_2^{-\lambda}\,dv .
\]
Integrating over $U$ and applying H\"older's inequality with an
exponent slightly greater than one on the resultant gives at most a
polynomial in $m+1$ times $2^{-(2-p)m}$. For fixed $f$ the support in
$U$ has measure at most $2^{-m} \tau _{m}(b)$. Jensen's inequality on
that support, then H\"older's inequality with the last estimate for
slightly larger $p$ and the moment bounds for $\tau _{m}$, give
\[
 \mathbb E Z_m^p\ll_{p,\varepsilon}2^{-(1-\varepsilon)m}\qquad(1<p<2,\ \varepsilon>0).
\]
Explicitly, the Jensen factor is $(2^{-m}\tau_m)^{p-1}$, and the
exponent saved before polynomial factors are absorbed is
$(p-1)+(2-p')p/p'$ for any $p < p' < 2$, which tends to one as $p'\to
p$. Hence the sum of these finite integrals has every moment of order
below two.

The pointwise bound on $Z_m$ rests on the fact that a few roots of $f$
carry most of the valuation of $\Res(U,f)$. Fix a separable $f$, and
let $\Omega$ be the set of monic $U$ of degree $m$ with $\bar U\mid b$.
For $U\in\Omega$ the valuation $R_0$ of $\Res(U,f)$ is the sum of the
valuations $w_i$ of $U$ at the roots of $f$ lying over repeated residue
factors of $F$. The other roots contribute zero, because $F'=b^2$.
This list of roots is independent of $U$, and its length
$N_{\mathrm r}$ is at most $3D/2$. Indeed, the nullity of
multiplication by $F'$ modulo $F$ is a lower bound for $D$ by the
determinant formula, and a factor of degree $q$ and multiplicity
$j\ge 2$ contributes $qj$ to this nullity when $j$ is even and
$q(j-1)$ when $j$ is odd, in either case at least $2qj/3$.

For a subset $\Sigma$ of these roots let $\Delta (\Sigma)$ be the sum of
the valuations of the differences of pairs of distinct roots in
$\Sigma$. A subset of smallest size maximizing
\[
 \sum_{i\in \Sigma}w_i-\Delta(\Sigma)
\]
has size at most $m$. Otherwise deleting any root $i$ lowers this
quantity, so $w_i$ exceeds the sum of the valuations of its differences
with the other chosen roots, and Lagrange interpolation on any $m+1$ of
them would give positive valuation for the leading coefficient of $U$.
Selecting each root independently with probability $\theta$ gives
expected value at least $\theta R_{0}-\theta ^{2}D/2$, so some subset
of size at most $m$ achieves it, and rounding the $w_{i}$ down on it
loses at most $m$.

For specified integral lower bounds $k_{i}$ on the $w_i$, $i$ in a
subset $\Sigma$ with $|\Sigma|\le m$, the unconditional probability in
$U$ that they hold is at most
\[
 2^{\Delta(\Sigma)-\sum k_i}.
\]
To see this, fix all but the lowest $|\Sigma|$ coefficients. The
differences of solutions form a sublattice of $R^{|\Sigma|}$, and
evaluating a basis by the Vandermonde matrix in a splitting field shows
that its determinant has valuation at least the sum of the $k_{i}$
minus $\Delta (\Sigma)$. A coset of a sublattice has measure the
inverse of its index, so the claim follows, also on any restriction of
the domain of integration.

Fix $1<\varphi<2$ and $\varphi/2<\theta\le1$, and let
$z=(1-2^{-(\theta-\varphi/2)})^{-1}$. On $R_{0} = L$ the rounded
integers sum to at most $L$. For a chosen $\Sigma$ there are
$\binom{L+|\Sigma|}{|\Sigma|}$ tuples of nonnegative integers of sum at
most $L$, and summing against $2^{-(\theta-\varphi/2)L}$ gives
$z^{|\Sigma|+1}$. A union bound over the subsets $\Sigma$ of size at
most $m$ and summation over $L$ thus give
\[
 \begin{aligned}
 \int_{\Omega}2^{\varphi R_0/2}\,dU
 &\le 2^{m+\theta^2D/2}z\sum_{i=0}^m \binom{N_{\mathrm r}}{i} z^i\\
 &\le 2^{m+\theta^2D/2}z\,\zeta^{-m}(1+\zeta z)^{3D/2}
 \end{aligned}
\]
for $0 < \zeta \le 1$. There are at most $2^{N(U)}$ solutions, each of
weight $2^{m+R_0/2}$ by multiplicativity of the resultant. H\"older's
inequality with exponent $\varphi$ on the last integral and
$\varphi/(\varphi-1)$ on $2^{N(U)}$, with the polynomial moment bound
for $2^{N(U)}$, gives
\[
 Z_m\ll_\varphi (m+1)^{O_\varphi(1)}2^m
 \left[z(2/\zeta)^m 2^{(\theta^2/2+(3/2)\log_2(1+\zeta z))D}\right]^{1/\varphi}.
\]

Take $\varphi=1001/1000$, $\theta=33/64$ and $\zeta=2^{-15}$. Then
$z<96$ and the coefficient of $D$ in the outer exponent is less than
$7/50$, both by $\log 2>0.693$, $1-e^{-x}\ge x-x^2/2$ and
$\log(1+x)\le x$ for positive $x$. As $1+16/\varphi<17$, the
polynomial factor is absorbed, giving
\[
 Z_m\ll 2^{17m+7D/50}.
\]

To sum this bound, assume $b\ne0$ until the end of the pointwise
argument, and first bound $V_{\rm fin}$ instead of $V$, with
$n_0=\deg N_{\rm fin}$. By the necessary congruences of
\eqref{eq:m5.1}, $Z_{D_0}$ vanishes unless $D_0\mid N$. Summing up to
$n_0\le H/2$ gives the estimate with coefficient $7/50$ on $D$, since
the primes of $N$ are the nonregular sites by Section~\ref{s:5}. For
the asymptotic coefficient, take $\varphi$ near one, then $\theta$ near
$1/2$ with $\theta>\varphi/2$, and then $\zeta$ small. Both bounds
permit replacing $H$ by $2n_0$.

A bound without additive constant follows by taking $\varphi=1$ in the
integral estimate, $\theta=1$ and $\zeta=3/5$, and using
$2^{N(U)}\le2^m$. Then $z=2+\sqrt2$, and
\[
 Z_m\le z(40/3)^m 2^{b_0D},\qquad
 b_0=1/2+(3/2)\log_2(1+3z/5)<3.
\]
As $z/(1-3/40)<4$, summing for $n_0\ge1$ gives $\log_2 V\le
3D+6n_0$. For $n_0=0$ we already know that $V=1$.

For the refinement in terms of $N_1,N_2$ we remove the sites away from
the zeros of $F$. Write $N=N_1N_2$, where all primes of $N_1$ divide
$F$ and $N_2$ is prime to $F$. For coprime $D_1,D_2$ dividing $b$ the
restricted integrals satisfy $Z_{D_1D_2}=Z_{D_1}Z_{D_2}$, as noted at the end of
the proof of Proposition~\ref{prop:integral}. Directly, Hensel
factorization of $U$ separates the solution rings, and the divisibility
condition on the quotient is local, because changing a representative
adds a multiple of the corresponding factor to the quotient modulo $2$.
Coprime multiplication has unit Jacobian.

If $D_0$ is prime to $F$, the resultant with $f$ is a unit, and
$Z_{D_0}\le\tau(D_0)$, because the factor $2^m$ cancels the measure of
the residue class and the conditional mean of $2^{N(U)}$ on that class
is at most $\tau(D_0)$. To bound this mean, count monic factorizations
of $U$ into two factors, including constants, by changing variables
from their coefficients. Their Jacobian is the absolute resultant, at
most one, and each ordered residue splitting contributes measure at
most $2^{-m}$. All factorizations over $K$ are integral by monicity.
Hence in the three bounds on $V$ one may replace $H$ by $2\deg N_1$ if
the bounds are multiplied by $\tau(N_2)^2$. In particular
$V\le\tau(N)^2$ when $N$ is prime to $F$.

At infinity in even degree the reciprocal polynomial is a unit at zero,
so the same argument gives
\[
  V_\infty\le \sum_{j=0}^{\ord_\infty N}(j+1)
       \le (1+\ord_\infty N)^2 .
\]
Thus $V_\infty$ has all fixed moments on $b\ne0$, because
$\Pr(b\ne0,\ m_\infty\ge j)\le 2^{-j}$. We include infinity in $N_2$.
Multiplicativity proves the three bounds as stated, since
$2\log_2(1+j)\le 2j$ and $2\deg N\le H$. In the bound with an
arbitrary $\varepsilon$ the coefficient of $H$ may be enlarged.

We now prove \eqref{eq:mom} from the bound on $\mathbb E2^{tD}$ of
Section~\ref{s:12}. For nonnegative $p,s$ with $s+(216/875)p < 1/2$,
bound a power $p_0$ of $Z_{m}$ by $Z_m\ll 2^{17m+7D/50}$, and apply
H\"older's inequality to the rest with a moment $p'$ just below two and
the moments of $2^{D}$. If
$\varepsilon>0$ is the small loss in the stratum estimate, exponential
decay in $m$ follows from
\[
 17p_0 < (1-\varepsilon)(p-p_0)/p',\qquad
 s+7p_0/50 < (1-(p-p_0)/p')/2.
\]
As $p'$ tends to two and $\varepsilon$ to zero, take $p_0$ just below
$p/35$. The second condition then follows from the assumed strict
inequality, since $(34/35)/4+(7/50)/35 = 216/875$. This gives summable
decay for positive $p$. Sum by Minkowski's inequality for $p \ge 1$ in
the weighted measure and by subadditivity for $p < 1$. The case $p = 0$
is the bound of Section~\ref{s:12} itself. The argument bounds the
finite sum even on $b=0,\ e\ne0$. On $b\ne0$ the extra factor at
infinity is absorbed by H\"older's inequality, increasing $p,s$
slightly within the open range. Sections~\ref{sec:double}
and~\ref{sec:square} complete the proof of \eqref{eq:mom} for $b=0$.

\subsection{An exact mean in even degree}\label{s:13}

For $n=2g+2$ we prove the exact formula
\eqref{eq:evenmean} for $\mathbb EV$ over all separable equations, and
the pointwise majorant \eqref{eq:Xbound} used when $b=0$.

For separable monic $U$ of degree $m$ let $O_U$ be the maximal order
of $L_U=K[x]/U$, with its probability Haar measure, put $A_U=R[x]/U$,
and write $\xi$ for the image of the coordinate. Define
\[
 \begin{split}
 A_m&=\int [O_U:A_U]\Pr_{y\in O_U}(y^2\in A_U)\,dU,\\
 B_j&=\int_{\bar U=X^j}[O_U:\xi A_U]\,
           \Pr_{y\in O_U}(y^2\in1+\xi A_U)\,dU
              \qquad(\deg U=j),
 \end{split}
\]
where the second measure is not conditioned on $\bar U=X^j$. Set
$A_0=B_0=1$. We claim that
\begin{equation}\label{eq:evenmean}
                   \mathbb E V=\sum_{m+j=g}A_m B_j .
\end{equation}
These are integrals of finite congruence counts. For instance
$B_1=1$, since for a uniform nonzero $\xi\in2R$ the index is
$2^{v(\xi)}$ and the numbers of solutions of $y^2=1$ modulo $2^r$
are $1,2,4,4,\ldots$ for $r=1,2,3,4,\ldots$.

To prove \eqref{eq:evenmean}, we change variables from divisors to
pairs of polynomials. By Riemann--Roch the map from the $g$th symmetric
power of $C$ to $\Pic^g$ has degree one, with no factorial,
because a nonspecial line bundle of degree $g$ has a unique effective
divisor. Outside null sets the $x$-coordinates of the $g$ points are
distinct and avoid the branch points and infinity. We record the
integral $x$-coordinates by a monic $U$ of degree $m$, the remaining
reciprocal coordinates by a monic $U'$ of degree $j$ reducing to $X^j$,
and the $y$-coordinates as square roots in the two maximal orders. The
absolute Jacobian in polynomial coefficients is the product
of $|\operatorname{Nm}(2y)|_2^{-1}$ over the two algebras. In split
coordinates the monomial columns of the differentials give the two
Vandermonde determinants, which are canceled by the Jacobians of
passing from the roots to the coefficients, and cross terms $1-xX$,
which are units. This determinant identity descends to $K$.

For fixed $U$ and $U'$, the random values of the two equations are
independent and uniform on $A_U$ and $1+\xi A_{U'}$, respectively. To
see this, divide the reciprocal variation by $X$. The map of free
coefficient modules is onto modulo two, because the top $j$ variable
coefficients give the required reciprocal jet and the lowest $m$ the
finite remainder, so it is surjective by Nakayama's lemma. Changing
variables by squaring on each maximal order proves \eqref{eq:evenmean}.
The same determinant calculation gives the pointwise majorant
\begin{equation}\label{eq:Xbound}
 V\le \sum_{m=0}^g(g-m+1)\mathfrak X_m,\quad
 \mathfrak X_m=2^m\int 2^{N(U)}\,2^{v(\Res(U,f))/2}\,dU ,
\end{equation}
where $N(U)$ counts the field factors and $\mathfrak X_0=1$. Here the
reciprocal values are units, and
$2^j\int_{\bar U=X^j}2^{N(U)}dU\le j+1$ by the factorization argument of
Section~\ref{s:6}.

\subsection{A double special fiber}\label{sec:double}

For even equations with $b=0$ and $e\ne0$ we prove the lattice and
integrality assertions of Theorem~\ref{thm:volume}, the bound
\eqref{eq:mom} and the refinement for $M$, leaving the pointwise bounds
to Section~\ref{sec:sqpoint}. The special fiber is a double line. Let
$e_h$ be the homogenization of $e$, of degree $2g+2$.

Write $w=y-\tilde a$, so that $w^2+2\tilde a w=2E$ with $\bar E=e$. This
equation is Eisenstein at the generic point of the reduced special line
$C_0$, the surface is normal, and $\operatorname{div}(2)=2C_0$. The
ideal of $C_0$ is not invertible at infinity, since $e_h$ vanishes
there and $2,w$ are linearly independent modulo the square of the
maximal ideal. Thus restriction of line bundles to the generic fiber is
injective. On the special fiber, the ideal of $C_0$ has square zero and
is isomorphic to $\mathcal O(-g-1)$, and its units sequence gives $2^g$
degree-zero classes of exponent two. The logarithm calculation of
Section~\ref{sec:fil} then shows that $\mathcal P$ has volume one and
gives the same lattice inclusions as for an integral special fiber.

To bound $V$, note that a rank-one reflexive module is again free of
rank two on the base. Modulo $2$, $w$ acts as a nonzero square-zero
matrix over the function field of $C_0$, since the module is free at
the generic point of $C_0$. At each site $P$, of degree $q_P$, a basis
$e_1,e_2$ adapted to the
saturated kernel of this matrix gives, in the notation of
Section~\ref{s:5},
\[
       \bar v_0=a,\quad\bar W_0=0,\quad
       \ord_P\bar U_0=l,\qquad
                          \bar U_0\,\overline{W_0/2}=e ,
\]
where the equalities use the local frames in the respective charts.
The reflexive tensor product with the ideal of $C_0$ exchanges $l$ and
$\ord_P e-l$, since the saturated product has basis $2e_1,e_2$, as one
sees by computing the product at the generic point of $C_0$ and at all
horizontal primes, which determine the reflexive hull. Its off-diagonal
entries are $2U_0,W_0/2$, and exchanging the basis vectors gives the
assertion. As the twist is generically trivial, we may choose the
representative with $\sum q_P l_P\le g+1$, where $l_P$ is $l$ at $P$.

The forward construction of Section~\ref{s:5} applies verbatim to every
positive $l$, since $\bar W_0=0$ ensures that the reduction of the
lower entry $U(h)$ still has order $l$ for every $h$, and gives an
integral of mass one for each tuple of local classes.
Different cosets of $\mathcal P$ have different tuples, since otherwise
their difference would extend invertibly. At infinity the integral with
reduction $X^j$ is at most $j+1$. We obtain
\[
                 V\le (g+2)^2\sum_{m=0}^{g+1} Z_m .
\]
Section~\ref{s:6} bounds the joint moment of this sum on this locus. To
absorb the polynomial factor, we increase $p,s$ slightly inside the
open range and use H\"older's inequality with $\Pr(b=0)=2^{-g-1}$.

On this locus $N=e_h$, and
$M\le3D+6\deg N_1+2\log_2\tau(N_2)$. To see this, group the tuples by
their components at the primes of $N_1$. The components at the primes
of $N_2$, including infinity, contribute at most a factor
$\tau(N_2)^2$, by multiplicativity and the bound of Section~\ref{s:6}
for divisors prime to $F$. On $N_1$, each sum of degree $m$ is bounded
by $Z_m$, with $m\le\min(\deg N_1,g+1)$, and the geometric summation of
that section applies.

\subsection{Equations that are squares modulo four}\label{sec:square}

On the remaining event $\mathcal R=\{b=e=0\}$ we prove the integrality
assertions of Theorem~\ref{thm:volume} and complete the proof of
\eqref{eq:mom} for the even family. This event has probability
$2^{-3g-3}$, since the $g+1$ odd-degree coefficients vanish modulo two
and the $2g+2$ lower coefficients are prescribed modulo $4$.
Conditional on $\mathcal R$, $f=A^2+4h$ with $A$ Haar random monic of
degree $g+1$ and $h$ independent and Haar random of degree less than
$n$, as one sees by fixing $\bar A$ first, because all its lifts have
the same square modulo four.

Setting $y=A+2z$ gives a model $z^2+Az=h$ with the usual reciprocal
chart. Its special fiber is generically \'{e}tale over $\PP^1_k$, since
$\bar A$ is monic, reduced by flatness over $\PP^1_k$, and
connected since its only global functions are constants. The surface is
normal by the depth and codimension argument of Section~\ref{s:3}. We
claim that restriction to the generic fiber is injective on the
subgroup $\mathcal U'_1$ of bundles trivial on the special fiber. A
vertical Cartier divisor may be made effective with minimum
multiplicity zero by subtracting multiples of the special fiber. If it
is nonzero, its canonical section has a zero on an adjacent component
outside the support and is generically nonzero there, which is
impossible for a trivial restriction.

The basis of differentials for this model is $x^i\,dx/(2z+A)$, twice
the original basis. Hence, with $\mathcal U'_2$ defined as in
Section~\ref{sec:fil} for this model, $\log$ identifies $\mathcal U'_2$
with $2S$ in the original coordinates. The units sequence still gives
$[\mathcal U'_1:\mathcal U'_2]=2^g$ and
$2\mathcal U'_1\subseteq\mathcal U'_2$. So $\mathcal U'_1$ has volume
one and logarithm in $S$, whence
$V=[J(K):\mathcal U'_1]$ is an integer and $i_\Lambda\le V$.

We claim that for $1<p'<2$ and every $\varepsilon>0$,
\begin{equation}\label{eq:rare}
        \mathbb E[\mathbf1_{\mathcal R}\mathfrak X_m^{p'}]
             \ll_{p',\varepsilon} 2^{-(1-\varepsilon)g},\qquad m\le g.
\end{equation}
We split $\mathfrak X_m$ into strata by the part of $\bar U$ over the
primes of $\bar A$.

For the roots $\alpha$ of $U$ define
$R_A=\sum_\alpha\min(1,v(A(\alpha)))$ and
$T'=v(\Res(U,f))/2-R_A\ge0$. Let $r$ be the degree, with multiplicity,
of the part of $\bar U$ supported on primes of $\bar A$, so that
$R_A\le r$. Writing $\int_r$ for the integral over the stratum of
given $r$, H\"older's inequality with exponents $\lambda=p'/(p'-1)$ and
$p'$ bounds its contribution to $(2^{-m}\mathfrak X_m)^{p'}$ by
\begin{equation}\label{eq:separate}
 \left(\int_r 2^{\lambda R_A}dU\right)^{p'-1}
       \int_r 2^{p'N(U)+p'T'}dU.
\end{equation}
By monic division and the resultant moment of
Section~\ref{s:6}, the first integral averaged over $A$ is
$\ll_\varepsilon 2^{(\lambda-1+\varepsilon)r}$.

For fixed $A$ and $U$, only the field factors on which
$v(A(\alpha))\ge1$ contribute to $T'$, and on them $2T'$ is the sum of
the norm valuations of the coordinates of $h+A^2/4$. The variable $h$
is uniform in $A_U$, so its density in $O_U$ is at most $[O_U:A_U]$,
and the shift on the indicated factors is integral. Geometric summation
on each discrete valuation ring gives
\[
 \mathbb E_h\,2^{p'N(U)+p'T'}
            \le C_{p'}^{N(U)}[O_U:A_U].
\]

For any fixed $C>1$ the integral of $C^{N(U)}[O_U:A_U]$ on the stratum
is
\begin{equation}\label{eq:indexmass}
                 O_{\varepsilon,C}(2^{-r+\varepsilon g})
\end{equation}
uniformly in $A$. To check this, change variables as in
Section~\ref{s:12}, where multiplication by the index turns the
Jacobian into $d_L$. Fix a reduction $F_0$ of degree $m$. For a prime
of degree $q$, the field mass and the residue probability of
Section~\ref{s:12} show that the logarithm of the local generating
series in its multiplicity has coefficient at $t^j$ equal to
\[
 C\sum_{u_Le_L=qj,\ q\mid u_L} (q/u_L)\,2^{-u_Le_L}\le Cj\,2^{-qj}.
\]
After factoring out $2^{-qj}$, each coefficient is at most
$C_\vartheta\vartheta^{-j}$ for each $0<\vartheta<1$, by evaluation of
$\exp(C\sum_{j\ge1}jt^j)$ at $\vartheta$. With $\nu$ as in
Section~\ref{s:4}, $\nu(F_0)=o(g)$ uniformly, by splitting at a fixed
degree and then increasing that degree. Each
reduction thus contributes $\ll_\varepsilon 2^{-m+\varepsilon g}$.
There are at most $2^{m-r+o(g)}$ eligible reductions, since the
multiplicities of the $o(g)$ primes of $\bar A$ have at most
$\binom{g+\nu(\bar A)}{\nu(\bar A)}=2^{o(g)}$ choices. Adjusting
$\varepsilon$ proves \eqref{eq:indexmass}.

By concavity in the first factor of \eqref{eq:separate}, the exponents
of $2^r$ cancel, since $(\lambda-1)(p'-1)=1$. Summing over $r$ by
convexity of $t\mapsto t^{p'}$, the conditional moment is
$\ll_{p',\varepsilon}2^{p'm+\varepsilon g}$, which gives
\eqref{eq:rare}, as $\Pr(\mathcal R)=2^{-3g-3}$, $m\le g$ and
$p'<2$.

By Section~\ref{sec:sqpoint}, $\mathfrak X_m\ll2^{17g+7D/50}$ on
$\mathcal R$. We interpolate this bound with
\eqref{eq:rare} and the bound on $\mathbb E2^{tD}$ of
Section~\ref{s:12}, using the two strict inequalities of
Section~\ref{s:6} with $g$ in place of $m$. The spare exponential decay
absorbs the polynomial in \eqref{eq:Xbound}, which proves \eqref{eq:mom}
for the full even family.

\subsection{The mean volume in even degree}\label{sec:infty}

We prove the asymptotic for $\mathbb EV$ when $n=2g+2$. Rather than
summing \eqref{eq:evenmean} over orders, we evaluate its leading term
with the integrals $Z_m,Z^\infty_j$ of Section~\ref{s:5}, now on all
equations, including $b=0$. We claim that for $m+j\le g$,
\[
 \mathbb E[Z_m Z^\infty_j]=2^{-m}b_j,\qquad
 b_0=1,\qquad b_j=3\cdot4^{-j}\quad(j\ge1).
\]

For fixed $U,U'$ the two integrands depend only on the remainders
modulo $U^2$ and $(U')^2$, and they are independent because the free
polynomials $f\bmod U^2$ and $(f_\infty-1)/X\bmod(U')^2$ are
independent Haar elements, with lengths $2m,2j$, by the surjection
argument of Section~\ref{s:13}. The finite expectation is $2^{-m}$.

At infinity take $j\ge1$, first let the constant coefficient of
$f_\infty$ vary, and then condition it to be one modulo $2^l$, with
$l\ge3$. At fixed $U'$ with $\bar U'=X^j$, change variables to $v,Q$ as
in Section~\ref{s:5}. The Jacobian cancels, and $\bar Q$ must be
divisible by $X^j$, which has probability $2^{-j}$. The condition on
the constant term is
\[
              v(0)^2+U'(0)Q(0)\equiv1\pmod{2^l}.
\]
After division by $2^{-l}$, its weight in $v(0)$ is four if
$8\mid U'(0)Q(0)$ and zero otherwise, because a unit is a square modulo
$2^l$ only when it is one modulo $8$, and then it has four square roots.
The same integral results at the exact value one, since we may solve for
the unit $v(0)$ on its two square-root branches, each of inverse
Jacobian two, with the other coefficients free. As $U'(0),Q(0)$ are
independent uniform elements of $2R$, the divisibility has
probability $3/4$. The residue class of $U'$ contributes another factor
$2^{-j}$.

For $b\ne0$ the sum over $m+j\le g$ is $V$. On $b=0$ we have
$Z^\infty_j\le j+1$, and \eqref{eq:m5.1} gives
$\mathbb E[Z_m\mid b=0]=1$ by averaging over $e$. Hence $b=0$
contributes $O((g+1)^3 2^{-g})$ to that sum. The same bound holds for
its contribution to $\mathbb E V$, by the estimate of
Section~\ref{sec:double} on $e\ne0$ and by Cauchy--Schwarz with
\eqref{eq:mom} on $\mathcal R$. Extending the triangular sum to all
$m,j\ge0$ changes it by $O(2^{-g})$, and both series sum to two. As
$H=2g+2$ on $b=0$, it also follows that
$\mathbb E[\mathbf1_{b=0}V2^{uH}]$ is bounded for $u<1/2$.
Section~\ref{s:9} proves the assertion involving $H$ on $b\ne0$.

\subsection{Individual equations with square reduction}\label{sec:sqpoint}

We prove the pointwise bounds of Theorem~\ref{thm:volume} for even
equations with $b=0$, and the refinement $M\le3D$ when $N=0$.
All residue roots are then repeated, so the domain $\Omega$ of
Section~\ref{s:6} contains every $U$, and the integral used there for
$Z_m$ bounds $\mathfrak X_m$ itself. Thus
$\mathfrak X_m\ll2^{17m+7D/50}$ and
$\mathfrak X_m\ll_\varepsilon2^{C_\varepsilon m+(1/8+\varepsilon)D}$.
Summing in \eqref{eq:Xbound}, with $H=2g+2$, gives the last two bounds on
$\log_2 V$ in Theorem~\ref{thm:volume}.

For the bound $\log_2 V\le 3(D+H)$, without implicit constant, we
take $\varphi=1$, $\theta=4/5$ and $\zeta=1/16$ in the estimate for
$\int_{\Omega}2^{\varphi R_0/2}\,dU$ and use $2^{N(U)}\le2^m$. Then
$z=(1-2^{-3/10})^{-1}<11/2$ and
$\theta^2/2+(3/2)\log_2(1+z/16)<1$. Thus
\[
 \mathfrak X_m\le6\cdot 2^{7m+D},\qquad
 V\le 6\cdot 2^{7g+D}\sum_{j\ge0}(j+1)2^{-7j}<2^{7g+3+D}.
\]
This implies $\log_2 V\le 3(D+H)$, since $D\ge 2g+2$ by the nullity
bound of Section~\ref{s:6}. If $N=0$, then $f=A^2+4h$, and at every
root of $f$ we have $v(A)\ge1$ and $v(f')\ge2$, so $D\ge4g+4$. Hence $M\le3D$.
\section{Counting the local images of symmetric powers}\label{sec:count}

We now prove the bounds \eqref{eq:Imean} and \eqref{eq:Tmean} of
Theorem~\ref{thm:local}. The locus $b=0$ occurs only in even degree, with
probability $2^{-g-1}$, and on it $T^*\le 2^g$ and $|I|\le2^g-1$. This locus therefore contributes at most $1/2$ to each of the means in
\eqref{eq:Imean}, \eqref{eq:Tmean} and \eqref{eq:starmean}, and we assume $b\ne0$
from now on. By Lemma~\ref{lem:filtration}, a twist is recorded by the binary
digits of its logarithm, and we must decide for which twists a primitive section
modulo $2^j$ survives modulo $2^{j+1}$. In these terms Sections~\ref{s:7}
and~\ref{s:8} bound the local images of one curve, and Sections~\ref{s:9}
and~\ref{s:10} average these bounds.

\subsection{Lifting sections through two successive reductions}\label{s:7}
We study how sections of a fixed sheaf lift modulo powers of two, for use in
Sections~\ref{s:8} and~\ref{sec:even}. Fix a reflexive extension $\mathcal{F}$ of a
degree-$d$ class with reductions $\mathcal{F}_{j}$ to $\mathcal{X}_{j}$, so
that $\mathcal G=\mathcal F_1$, and put
$A_{j} = H^{0}(\mathcal{X}_{j},\mathcal{F}_{j})$ and $A_{0} = 0$. Let
$V_{j}\subseteq H^0(Y,\mathcal G)$ be the image of $A_j$, and $h_{j}$ its dimension.

\begin{lemma}\label{lem:one}
A twist by an element of $\mathcal U_{j}/\mathcal U_{j+1}$ is given by its digit
$\xi\in H^{1}(Y,\mathcal{O})$, via transition functions $1+2^{j}a$. For fixed nonzero
$s\in V_{j}$, the digits preserving a primitive lift of $s$ form an affine space of
dimension $d+1-h_{j}$, whose translation space contains
\[
 K_s=\ker(H^1(Y,\mathcal O)\xrightarrow{s}H^1(Y,\mathcal G)).
\]
\end{lemma}
\begin{proof}
The obstruction $\beta _{j}$ to lifting a section from level $j$ to level $j+1$
is the connecting map, with values in $H^{1}(Y,\mathcal G)$, of the exact sequence
whose kernel is $\mathcal G$, embedded by multiplication by $2^{j}$. Multiplying
transition functions shows that twisting by $\xi$ adds $\xi s$ to the obstruction. The
cup product map $\xi\mapsto\xi s$ is surjective, because multiplication by $s$ embeds
$\mathcal{O}$ into $\mathcal G$ with cokernel of finite length.

For fixed $s$, applying $\beta _{j}$ to $2A_{j-1}$ shows that the obstructions of the
lifts of $s$ form a translate of the image of $\beta _{j-1}$, which is zero for
$j = 1$. This image has dimension $h_{1}-h_{j}$, because $|A_j|=2^{h_j}|A_{j-1}|$ and
the kernel of $\beta _{j-1}$ has size $|A_j|/2^{h_1}$. By Euler characteristic,
$H^1(Y,\mathcal G)$ has dimension $g-d-1+h_{1}$, which proves the lemma.
\end{proof}

Summed over $s$, the digits in Lemma~\ref{lem:one} number at most $2^{d+1}$.

Fix $j\ge1$. The \emph{normalized classes} at level $j$ are the values of
$\log P\bmod 2\Lambda_0$, for $P\in\mathcal P$, such that the twist of $\mathcal F$ by
$2^jP$ has a primitive section modulo $2^{j+2}$.

\begin{lemma}\label{lem:two}
The number of normalized classes is at most
\[
 \min\left\{2^{d+h_j},\
   2^{d+1-h_j}\sum_{0\ne s\in V_j}|W\cap K_s^\perp|\right\}.
\]
In particular, the second bound is at most $r\,2^{d+1}$.
\end{lemma}
\begin{proof}
The first digit of $2^jP$ belongs to $L_0$, and because $4S\subseteq2\Lambda_0$, the
normalized class depends on the second digit only through its image modulo $L_0$.

For fixed $s$, let $B_s$ be the translation space of Lemma~\ref{lem:one} for the first
digit and, for each surviving first digit, $B_{s}'$ the one for the second digit. Then
$B_{s}'$ contains $B_{s}$, because at the second step the obstructions of the lifts form
a translate of the image of $\beta _{j}$ for the sheaf twisted by the first digit.
This sheaf agrees with $\mathcal F$ to level $j$, so the new map applied to
$2A_{j-1}$ recovers the old image of $\beta _{j-1}$, and taking preimages under the
same cup product map proves the inclusion. Moreover $\dim B_{s}' \le d$ whenever $s$
survives.

There are at most $|B_s\cap L_0|$ choices for the first digit, and we fix a lift of
each. Changing the lift translates the second digit, so for each first digit at most
\[
 \frac{|B'_s|}{|B'_s\cap L_0|}\le\frac{2^d}{|B_s\cap L_0|}
\]
second digits are possible modulo $L_0$. Each $s$ thus gives at most $2^d$ normalized
classes, and summing over the $2^{h_j}-1$ choices of $s$ gives the first bound. For
the second bound we allow all $r$ values of the second digit modulo $L_0$. By
Lemma~\ref{lem:one},
\[
 r\,|B_s\cap L_0|
 =|B_s|\,|(B_s+L_0)^\perp|
 \le 2^{d+1-h_j}|W\cap K_s^\perp|,
\]
and summing over $s$ again proves the lemma.
\end{proof}

We next show that the lifting conditions are constant on boundedly many intervals.
Let $D_0$ be the differential of the free two-term complex of Section~\ref{s:3}, with
unit Smith entries removed if convenient. For a width $m \ge 1$ and a level
$t \ge m$, the pairs formed by a section at level $t$, reduced to level $m$, and its
obstruction in $H^{1}(\mathcal{X}_{m},\mathcal{F}_{m})$ to lifting to level $t+m$ are,
in terms of $D_{0}$,
\[
 (v\bmod 2^m,\ 2^{-t}D_0v\bmod(2^m,\im D_0)),
 \qquad D_0v\equiv0\bmod 2^t.
\]
Changing the integral lift changes the obstruction by an element of $\im D_0$.
For a single Smith entry $2^{a}$ with $a\ge t$, the pairs are $(v,2^{a-t}v)$
modulo $2^{m}$. If $a<t$, we write $v = 2^{t-a} w$, and the coordinates are
$2^{t-a} w$ modulo $2^{m}$ and $w$ modulo $2^{\min(a,m)}$. For fixed $a$, the set
of pairs thus depends on $t$ only through $a-t$ clipped to $[-m,m]$. Zero rows
and columns give conditions independent of $t$, and the first coordinate detects
primitivity.

Hence at most $1+2m h_1$ distinct sets of pairs occur as $t$ varies, since each
positive finite exponent contributes one dimension modulo two and its clipped value
changes at most $2m$ times. More strongly, the sum of $2^{h_t}$ over one
representative $t$ of each maximal interval of constant clipped values is at most
$C(m+1)2^{h_1}$, where $h_{t}$ counts the free kernel columns plus the exponents at
least $t$. On an interval of constant $h_{t}$ no exponent is crossed, so only
the first and last $m+1$ levels can vary, with a single set in between, and we sum the
geometric series over the distinct values of $h_t$.

Finally, on $\mathcal{X}_{t+m}$, a twist that is trivial modulo $2^{t}$ has a
\emph{square-zero class} $\xi$ in $H^{1}(\mathcal{X}_{m},\mathcal{O})$. For a pair
$(u,\upsilon)$ as above, with section $u$ and obstruction $\upsilon$, the
twisted lift exists if and only if $\upsilon+\xi u = 0$, as comparing local lifts on
overlaps and dividing by $2^{t}$ shows. The twist determines $\xi$ because global units
lift.

\subsection{Bounds for an individual curve}\label{s:8}
We now bound the local images of a single curve. Put $c = v_2(V)$, let $\nu$ be as in
Section~\ref{s:4}, and put
\[
 L_d(F)=\#\{U: U\mid F,\ \gcd(U,F/U)=1,\ \deg U\le 2d,\ U\text{ monic}\}.
\]
Let $C(F)$, which may depend on the whole model, be the maximum of $1$ and
$|W\cap K_s^\perp|$ over all reductions $\mathcal G$ of reflexive degree-$d$
extensions on this model and all $0\ne s\in H^0(Y,\mathcal G)$. Let $I_0$ and
$I_{>0}$ be the subsets of $I$ arising from logarithms of level zero and of positive
level.

\begin{proposition}\label{prop:individual}
For $b\ne0$ and $1\le d\le g$ we have
\begin{equation}\label{eq:m8.1}
 T\ll V(1+c)2^d\min\{2^{\lfloor d/2\rfloor},\ (d+1)C(F)\},
\end{equation}
\begin{equation}\label{eq:m8.2}
 |I_{>0}|\ll V(1+c)L_d(F)2^d
 \min\{2^{\lfloor d/2\rfloor},(d+1)C(F)\},
\end{equation}
\begin{equation}\label{eq:m8.3}
 |I_0|\ll V(1+\lfloor d/2\rfloor)2^{d+1}\min\{r,2^{d+1}\}.
\end{equation}
\end{proposition}

The trivial bounds are $|I|\le 2^g-1$ and $T\le 2^g$, and $C(F)\le r\le 2^{\nu(F)}$.
In each estimate the maximum defining $C(F)$ may be restricted to the sheaves and
sections used in that count. We always have $L_d \le 2^{2d+1}$, and more sharply $L_d \le 2^{\nu_{\le 2d}(F)}$, where
$\nu_{\le 2d}(F)$, the number of distinct factors of $F$ of degree at most $2d$, is
bounded in terms of $d$ alone.

\begin{proof}
At level zero, let the special twist vary, within one coset of $\mathcal P$, through
all special bundles of degree zero. We claim that at most
\[
2^\alpha \prod_{P\mid b} 2^{q_P\lfloor\ord_P h/2\rfloor}
\]
of these twists admit a given homogeneous section $h$ of degree $L$ as in
Section~\ref{s:3}.
The local bound is automatic where the order of $h$ is at least $2c_P$. Below
$2c_P$ the order must be even, say $2i$, and the unit is prescribed modulo
$B_{c_P-i}^\times$, so counting unit classes gives the formula. We bound the product
by the sum of $2^{\deg A}$ over all homogeneous $A$ with $A^{2}\mid h$, and counting
the sections $h \ne 0$ first, with $A$ fixed, gives at most
\[
 2^\alpha\sum_{i\le L/2}2^{i+1} 2^i 2^{L-2i+1}
 \le (1+\lfloor d/2\rfloor)2^{d+2}
\]
pairs. Inside each special class the logarithm varies within a coset of $2S$, whose
image modulo $2\Lambda$ has size at most $r$. Alternatively, Lemma~\ref{lem:one}
applies to the twist in $\mathcal U_{1}$, whose digit determines the logarithm modulo
$4S$, which suffices because $4S\subseteq 2\Lambda$. This gives \eqref{eq:m8.3} up to
an absolute factor, and with constant one in odd degree, where the point at infinity
is smooth and only affine $A$ count. For the full target at $j = 0$, the variation by
$\mathcal U_{1}$ modulo $2\mathcal P$ contributes at most a factor $r$, since the
logarithm is injective on $\mathcal U_{1}$ and $\log(2\mathcal P) = 2\Lambda _{0}$,
and division by $|G[2]| \ge r$ cancels it. Both alternatives in \eqref{eq:m8.1} absorb
the remaining factor $d+1$.

To see that $B$ has at most $V$ centers at each positive level, decompose the finite
group $G/\mathcal P$ into its $2$-primary and odd parts. Each class in the
odd part lifts uniquely to a torsion point of odd order, because by the filtration
multiplication by an odd integer is an automorphism of $\mathcal P$. Choose
representatives $\gamma$ of the $2$-primary part with $2^{c}\gamma$ in $\mathcal P$,
and write each element of $G$ as $\gamma +\tau +Q$ with $\tau$ odd torsion and $Q$ in
$\mathcal P$. At each level the possible odd components $2^{j}\tau$ run over the same
set, and changing the odd component has no effect modulo $2G$. The variable twist
$2^{j}Q$ lies in $\mathcal U_{j}$, and its normalized class
$\log Q\bmod 2\Lambda _{0}$ determines $Q$ modulo $2\mathcal P$ up to the kernel of the
induced logarithm map, of size at most $r$, a factor that the normalizing denominator
of $T$ again cancels.

For $I$, a class whose logarithm is divisible by $2^{j}$ in $\Lambda$ can be written
$2^{j}(\gamma +Q)+\tau$ with $\gamma$ representing $\Lambda /\Lambda _{0}$, $Q$ in
$\mathcal P$ and $\tau$ arbitrary torsion. As classes of odd order in
$G/\mathcal P$ lift to torsion, we may take $\gamma$ among the $2$-primary
representatives above. The exact sequence
\[
 0\longrightarrow G_{\mathrm{tors}}/T_0
 \longrightarrow G/\mathcal P\xrightarrow{\ \log\ }
 \Lambda/\Lambda_0\longrightarrow0
\]
shows that there are exactly $V$ choices for $(\gamma,\tau\bmod T_0)$.

We claim that for each such pair at most $2L_d(F)$ choices of the remaining
component in $T_{0}$ contribute, and at most $L_d(F)$ in odd degree. Separate the at
most two cosets of the branch subgroup of Section~\ref{s:4}, and take two twists in
one coset that admit special sections. Their normalizations use the same frame of
degree $L$, as the degree-zero twists pull back trivially. Multiplying their two
normalized polynomials, and then by the square of the product of the $P^{l_P}$, gives
a nonzero section of degree at most $2d$ of the difference torsion bundle twisted by
$d\mathcal H$, because at every place, including infinity, the square of the common
gluing unit belongs to $B_{m_P}^\times$, multiplication by $u^{2l_P}$ carries
$B_{c_P}$ into $B_{m_P}$, and the torsion units multiply to the difference class. If
$2d \le g$, Section~\ref{s:4} bounds its smaller part by $2d$, and if $2d>g$, every
partition already has smaller part at most $2d$. For $I$, a normalized class modulo
$2\Lambda _{0}$ gives at most one direction.

To sum over the positive levels, call the levels $j\le 2c+2$ \emph{shallow} and the
levels $j\ge 2c+3$ \emph{deep}. We take width $m=c+2$ for both counts and apply
Lemma~\ref{lem:two} at each shallow level separately. At deep levels the special class
of the moving $2$-primary part is trivial, so the choices in $T_0$ found above serve the
entire deep range, and we set $t = j-c$. The center $2^{j}\gamma$ is trivial on
$\mathcal{X}_{t}$, because $2^{c}\gamma$ belongs to $\mathcal P$ and multiplication by
two carries $\mathcal P$ into $\mathcal U_{1}$ and $\mathcal U_{i}$ into
$\mathcal U_{i+1}$. Fix $\tau$ and take the reflexive extension of $\mathcal O(D_d)\otimes\tau$.

The square-zero class of $2^{j}\gamma$ on $\mathcal{X}_{t+m} = \mathcal{X}_{j+2}$ is
independent of $j$, because squaring $1+2^{t}a$ gives $1+2^{t+1}a$ modulo
$2^{t+m+1}$, as $t \ge m+1$. The same holds for $2^{j}Q$, simultaneously for
every $Q$, and these classes depend only on $\log Q$ modulo $4S$, since the logarithm
identifies $\mathcal U_{j+2}$ with $2^{j+2}S$. On each interval of constant clipped
values (Section~\ref{s:7}), the necessary primitive-section test therefore has one
common set of possible normalized classes modulo $2\Lambda _{0}$. Only this necessary
condition on the thickening need be constant on each interval, while effectivity on
the generic fiber may vary.

At a representative level, the lifting dimension of the moving center at $j$
is at most the dimension $h_{t}$ of the fixed sheaf, since the center is trivial at
level $t$. For the first alternatives of \eqref{eq:m8.1} and \eqref{eq:m8.2} we apply
the first bound of Lemma~\ref{lem:two} and the weighted geometric sum of
Section~\ref{s:7}, and for the second alternatives the second bound and the unweighted
number of intervals.
\end{proof}

\subsection{The Kummer image for large degrees}\label{s:9}

We show that, with high probability, the second bound of Lemma~\ref{lem:two} is at
most a constant times $2^d$, and averaging then proves \eqref{eq:Tmean}. Regard every
nonzero $A$ in $W^0$ as a binary form of degree $g-1$, and let $G_{\max}$ be the
largest degree of a homogeneous common divisor of two distinct nonzero forms in $W^0$,
or zero if no such pair exists. Then
\begin{equation}\label{eq:m9.1}
 C(F)\le 2[W:W^0]\le4\quad\text{if}\quad 2G_{\max}<d-H/2 .
\end{equation}
We prove \eqref{eq:m9.1} by a residue computation, and then bound the tails of
$G_{\max}$ and $H$.

We claim that, in the digit coordinates of Section~\ref{sec:fil}, the functional
defined by $A$ is the sum of the traces of the residues of principal parts against
\[
 \omega_A=\frac{A(t^2)}{b(t^2)}\,dt .
\]
These are the dualizing differentials, because generically $dx/(2y)=dy/f'$ and on
the normalization of $Y$ we have $dy=b(t^2)dt$. The reciprocal chart gives the same
formula in its local frame, and the product with $B_m$ has zero residue by parity. The
claim follows by duality, or directly by the residue theorem on the normalization.

Suppose that $s$ is represented by $h$ and $A$ annihilates $K_s$. We claim that the
homogeneous $h$ divides $A(t^2)$ on the normalization. At each place, including
infinity in its local frame, the module contains $u^{2m}$ times the whole power series
ring, so all principal parts $u^{2m}v/h$ with $v$ integral give classes in $K_s$.
As $u^{2m}/b(t^2)$ is a unit, the vanishing of all the traces of residues forces
$A(t^2)/h$ to be regular. Two distinct nonzero forms of $W^0$ in this annihilator
therefore have a gcd of degree at least $L/2$, and as $L=d-\alpha\ge d-H/2$, the
hypothesis of \eqref{eq:m9.1} rules out such a pair. The extra index $[W:W^0]$
accounts for the factor two in even degree.

Next we show that there are absolute positive constants $C$ and $\psi$ such that
\begin{equation}\label{eq:m9.2}
 \Pr(G_{\max}\ge l)\le C(n+1)^C 2^{-\psi l}\qquad(l\ge1).
\end{equation}
For monic $J$ put $J^\flat = \sqrt{J^\prime}$, omitting zero values in divisor
estimates. For each split of $n$ into fixed degrees, each ordered tuple of independent
uniform monic factors has weight $2^{-n}$, so counting their products under the
original uniform law loses no factor, and we may sum over the polynomially many degree
splits in all the union bounds below.

For a single nonzero form $U^\flat V^\flat$, the loss of degree at infinity from $g-1$
is the sum of the losses from the individual maximal degrees
$\lfloor(\deg U-1)/2\rfloor$ and $\lfloor(\deg V-1)/2\rfloor$. For a factor $J$ of odd
degree the loss is zero, and for $J$ of even degree the successive top coefficients of
$J^\flat$ are independent binary digits under the uniform monic law. A loss of at
least $l/2$ at infinity thus has exponentially small probability, up to a polynomial
factor.

For the finite gcd, we write two subset partitions as
\[
 F=\mathfrak a\mathfrak b\mathfrak c\mathfrak d,\qquad
 A_1=(\mathfrak a\mathfrak b)^\flat(\mathfrak c\mathfrak d)^\flat,\qquad
 A_2=(\mathfrak a\mathfrak c)^\flat(\mathfrak b\mathfrak d)^\flat,
\]
where the letters denote polynomial factors, for example $\mathfrak a$ the gcd of the
two squarefree subset products. The fourth factor is integral because the least common
multiple of the two subset products divides $F$. If the finite gcd
has degree at least $l/2$, then one of the four pairs formed by a factor of $A_1$ and
a factor of $A_2$, say $(\mathfrak a\mathfrak b)^\flat$ and $(\mathfrak a\mathfrak c)^\flat$
after relabeling, has gcd of degree at least $k_{0} = \lceil l/8\rceil$, as
complementing either subset leaves the form unchanged. In all such relabelings
$(\mathfrak b\mathfrak c)'$ is nonzero, for otherwise the two corresponding subset
products have identical logarithmic derivatives, which forces $A_{1}=A_{2}$ by
Section~\ref{s:4}.

We first rule out that $\mathfrak b$ and $\mathfrak c$ both have small degree, using
the identity
\[
 \mathfrak c(\mathfrak a\mathfrak b)'+\mathfrak b(\mathfrak a\mathfrak c)'
 =\mathfrak a(\mathfrak b\mathfrak c)'.
\]
Write $\mathfrak a = \mathfrak a_{0}^{2}+x \mathfrak a_{1}^{2}$. If
$\deg\gcd(\mathfrak a_0,\mathfrak a_1) \ge k_{0}/16$, then $\mathfrak a$ has a square
divisor whose root has degree at least $k_{0}/16$, which by a union bound has
probability $O(2^{-k_0/16})$. We may therefore assume that
$\deg\gcd(\mathfrak a_0,\mathfrak a_1)<k_0/16$. By the identity, the square of the
common factor divides $\mathfrak a(\mathfrak b\mathfrak c)'$. For a monic divisor
$D_{1}$ of the common factor with its full multiplicities, if $D_{1}^{2}$ divides
$\mathfrak a$ times a nonzero polynomial $Z$, then
\[
 \deg D_1\le \deg\gcd(\mathfrak a_0,\mathfrak a_1)+\deg Z,
\]
because at primes occurring once in $\mathfrak a$, each new power of the square
root requires at least one degree from $Z$. When $\deg \mathfrak b$ and
$\deg \mathfrak c$ are both less than $k_{0}/3$, we take $Z=(\mathfrak b\mathfrak c)'$.
Then $\deg Z<2k_0/3$, and the displayed bound contradicts $\deg D_1\ge k_0$.
Otherwise we may assume $\deg \mathfrak b\ge k_0/3$ by symmetry.

Fix $\mathfrak a$ and $\mathfrak c$. For each monic divisor $D_{1}$ of
$(\mathfrak a\mathfrak c)^\flat$ of degree at least $k_{0}$, the condition that $D_{1}$
divides $(\mathfrak a\mathfrak b)^\flat$ imposes at least $k_{0}/16-2$ independent
binary equations on $\mathfrak b$, where
\[
 (\mathfrak a\mathfrak b)^\flat=\mathfrak a_0 \mathfrak b_1+\mathfrak a_1 \mathfrak b_0,
 \qquad \mathfrak b=\mathfrak b_0^2+x \mathfrak b_1^2.
\]
Each coordinate of $\mathfrak b$ contains freely varying polynomials of degree below
$\lfloor(\deg \mathfrak b)/2\rfloor$. Modulo $D_{1}$, the larger of the two
multiplication maps has rank at least the minimum of this length and
$(\deg D_1-\deg\gcd(\mathfrak a_0,\mathfrak a_1))/2$. To see this, compute the rank as
the minimum of the length and $\deg D_1$ minus the degree of the relevant gcd with
$D_{1}$, and then use the gcd of both coefficients.

The expected number of candidate divisors $D_1$ is polynomial in $n$, because the law
of $\mathfrak a\mathfrak c$ is bounded relative to the uniform monic law by the divisor
count, which has polynomial second moment by Section~\ref{s:6}. By the distribution of
$J^\flat$ conditional on its degree, the same holds for the divisor count of
$(\mathfrak a\mathfrak c)^\flat$ under the uniform law. The Cauchy--Schwarz inequality
completes the proof of \eqref{eq:m9.2}, including common factors at infinity.

It remains to bound the tail of $H$. For a place $P$ of degree $q$, conditional on $F$
with $P\mid b$, nonregularity means that $f(x_{0})-y_{0}^{2}$ vanishes
modulo four at an unramified lift of the special point. This is the hypersurface
criterion, as both partial derivatives vanish modulo two, and taking
$y_0=\tilde a(x_0)$ shows that it is the condition $P\mid e$ in \eqref{eq:m5.1}. By the
Chinese remainder theorem, since the total degree is at most $g$, the next binary
coefficients make these conditions independent for any set of finite places, with
individual probabilities $2^{-q}$. Conditional on $m_\infty$ and $b\ne0$, the affine
$b$ is uniform monic of degree $g-m_\infty$. For the finite contribution $H_{\rm fin}$,
expanding over subsets and multiplicity thresholds gives, for $0 \le t < 1/2$,
\[
 \mathbb E[2^{tH_{\rm fin}}\mid m_\infty,b\ne0]\le
 \prod_P\left(1+2^{-q}\sum_{j\ge1}2^{-(1-2t)qj}\right)<\infty .
\]

In the even family a zero of $b_h$ at infinity is always nonregular, since the leading
coefficient is one, so $H=H_{\rm fin}+2m_\infty$. Because $H$ is a function of
$f\bmod4$, the same argument bounds $\mathbb E[V2^{uH}]$ uniformly for
$0\le u<1/2$. Conditional on $m_\infty$ and $b\ne0$, we replace $V$ in this expectation
by the upper bound $(1+m_\infty)^2\tau(N_{\rm fin})$ of \eqref{eq:m5.1}, whose fixed
positive moments are bounded by the geometric law and the polynomial divisor moments of
Section~\ref{s:6}. We then apply H\"older's inequality with the exponent on the
exponential close to one, and sum over $m_\infty$ with weight at most
$2^{-m_\infty}2^{2um_\infty}$, absorbing the polynomial factor.

The restriction $u<1/2$ is sharp, as one sees on $m_\infty=0$ by fixing a linear $P$
and summing over the disjoint events $\ord_P b=j$ and $P\mid e$ for $1\le j<g$. Each
has probability $2^{-j-2}$ and gives $H\ge 2j$, while $V\ge1$.

Combining the tails of $G_{\max}$ and $H$ with
\eqref{eq:m9.1} bounds the probability of the event $2G_{\max}\ge d-H/2$ by a
polynomial in $g$ times $2^{-\psi' d}$ for an absolute $\psi' > 0$. On this event we
use $C(F) \le r$, and on its complement $C(F)\le4$. All fixed moments of $r$ are
bounded polynomially in $n$, by squarefree divisor expansion, and the factor $V(1+c)$
has bounded moments of some order strictly greater than one by Section~\ref{s:6}.
H\"older's inequality now gives
\[
 \mathbb E[\mathbf1_{b\ne0}V(1+c)C(F)]\ll 1+(g+1)^{C}2^{-\psi''d}.
\]
With \eqref{eq:m8.1}, after we enlarge the constant $A$ of \eqref{eq:Tmean} to absorb
polynomial factors, this proves the asserted estimate for $T$ on $b\ne0$, hence
\eqref{eq:Tmean} and the odd case of \eqref{eq:global}. In odd degree one can take the exceptional bound $O(2^{-g/2})$
uniformly up to degree $\lfloor g/2-\log_2(g+1)\rfloor$, and the exceptional density is
$O(2^{-g})$ for any fixed cutoff.

\subsection{The mean number of logarithm directions}\label{s:10}

We now prove \eqref{eq:Imean}, improving \eqref{eq:m8.3} at level zero by means of
the smooth zeros of the special section.

At positive levels we use $L_d\le2^{\nu_{\le 2d}(F)}$. For any fixed $x > 1$,
expanding over squarefree divisors bounds the expectation of $x^{\nu_{\le 2d}(F)}$ by
\[
 \prod_{\deg P\le 2d}(1+(x-1)2^{-\deg P})\ll_x (d+1)^{x-1}.
\]
Hence \eqref{eq:m8.2} and H\"older's inequality give a polynomial in $d$ times
$2^{d+\lfloor d/2\rfloor}$, which is $O(4^d/\sqrt{d+1})$, while the other alternative
gives a polynomial in $g$ times $2^d$.

At level zero, fix a nonzero special section $h$. Each distinct finite prime $P$
dividing $h$ and prime to $bF$ gives a vector in $K_s$, namely the tangent direction,
in the parameter $y$, of the smooth point above $P$. Its pairing with $A$ is
\[
 A\longmapsto\Tr_{k_P/k}\!\left(\frac{\beta A(\alpha)}{F'(\alpha)}\right),
 \qquad \alpha=x(P),\quad \beta^2=F(\alpha),
\]
where we identify primes on the normalization and on the base by Frobenius. The vector
lies in $K_{s}$ by the principal part with a simple pole at that zero of $h$,
multiplied by $\beta$ in the $y$-parameter, or by the residue calculation of
Section~\ref{s:9}. By Section~\ref{s:4}, the span of these vectors meets
$L_0$ in codimension at most one, and in codimension zero in odd degree. The vectors
are independent by interpolation and nondegeneracy of the trace, because the sum of
the prime degrees is at most $d \le g$. For a fixed special class, the admissible first
digits of the twist in $\mathcal U_{1}$ for the section $s$ form an affine space with
translation space $K_{s}$, whose image in the quotient by $L_{0}$ therefore has size
at most
\[
 2^{d+1} 2^{-\nu_{\rm good}(h)},\qquad
 \nu_{\rm good}(h)=\#\{P:P\mid h,\ P\text{ finite},\ P\nmid bF\}.
\]

Digits with the same image give logarithms congruent modulo $2\Lambda$. After
multiplication by the special twist count of Section~\ref{s:8}, it remains, in each of
the $V$ cosets, to sum over $h$ with weight
\[
 w(h)=2^{-\nu_{\rm good}(h)}
       \prod_{P\mid b} 2^{q_P\lfloor\ord_P h/2\rfloor}.
\]
Here $h$ runs over nonzero homogeneous sections of degree $L$, written as affine
polynomials of degree at most $L$, with the homogeneous order at infinity. We claim
that, for absolute constants,
\[
 \sum_{\deg h\le L}w(h)\ll
 \frac{2^L}{\sqrt{L+1}}\,C_b,\qquad
 C_b=\prod_{P\mid bF}(1+C2^{-q_P/2}).
\]

Call a finite prime \emph{good} if it does not divide $bF$, and \emph{exceptional}
otherwise. In the Euler product in which the degree is recorded by powers of $z/2$,
write $u = (z/2)^{q}$. For a good prime the local factor $1+u/(2(1-u))$ is bounded
coefficientwise by $(1-u)^{-1/2}$ times $1+u^{2}/(1-u)$. At an exceptional prime we
bound the factor by the series with coefficient $2^{q\lfloor j/2\rfloor}$ on $u^{j}$,
which is also bounded by its product with $(1-u)^{-1/2}$. Up to an absolute factor,
the factor for infinity is bounded by the exceptional series. By unique factorization, the product of the factors
$(1-u)^{-1/2}$ over the finite primes is $(1-z)^{-1/2}$. The remaining nonnegative
series has value $O(C_b)$ at $z=2^{1/8}$, since the errors at good primes are summable
and an exceptional factor there is $1+O(2^{-3q/4})$. Splitting the convolution with the
coefficients $\binom{2k}{k}4^{-k}$ of $(1-z)^{-1/2}$ at half the degree, and using the
exponential tail for the second part, gives the bound at each degree after
normalization. Geometric summation yields the display.

All fixed moments of $C_b$ are uniformly bounded, by squarefree expansion for $b$ and
for $F$ and Cauchy--Schwarz. Including the factor $2^{\alpha}$
from the special twist count of Section~\ref{s:8} and using $(d+1)/(L+1) \le 1+\alpha$,
we obtain
\[
 |I_0|\ll V C_b\sqrt{1+H}\,\frac{4^d}{\sqrt{d+1}} .
\]
Theorem~\ref{thm:volume} and H\"older's inequality now give \eqref{eq:Imean}.
\section{Translates by the points at infinity in even degree}\label{sec:even}

It remains to prove \eqref{eq:starmean} for $n=2g+2$, still with $b\ne0$. In a test at positive level $j$ the new
parameter is a scalar multiplying $a_\infty$, and enumerating it modulo $2^j$ would
multiply the bound by a factor growing with $j$. We count the possible obstruction
maps instead. A test with many independent sections comes from a much smaller degree
(Lemma~\ref{lem:peel}), where all the relevant obstructions are encoded by the graph of
a matrix in one variable (Lemma~\ref{lem:graph}). Section~\ref{s:17} bounds the Smith
exponents of this matrix in mean, and Section~\ref{sec:star} assembles the proof.

\subsection{Lifting sections as the divisor varies}\label{s:16}
We first show that sections whose reductions span a large space are generated by
sections vanishing on several fibers.

\begin{lemma}\label{lem:peel}
Let $E$ be a rank-two bundle on $\PP^1_R$ of degree $d-g-1$,
$d\le g$, and let $E_t$ be its reduction modulo $2^t$. Write $V_t$
for the image of $H^0(E_t)$ on the special line and $h_t$ for its
dimension. If $h_t\ge l+1$, then
\[
 H^0(E_t(-l))\otimes H^0(\OO(l))\longrightarrow H^0(E_t)
\]
is surjective. The same assertion holds at every earlier level.
\end{lemma}
\begin{proof}
First consider $V_t$, which lies in the unique nonnegative
summand $\OO(a)$ of the splitting. Over the algebraic closure, choose a point where
one of the sections does not vanish. There every other section at level $t$ has value
proportional to that of this one, since their wedge is a section of
a negative line bundle and the chosen value is primitive. Every reduction vanishing
at the point is therefore such a section divided by its linear factor.
To realize the division, subtract the appropriate multiple of the chosen section, with
scalar zero modulo two, to obtain actual vanishing on a lifted section of the base
line. The reduction space for $E(-1)$ thus has dimension $h_t-1$ if $h_t>0$, and
the computation descends by flat unramified base change.
Multiplying a nonzero space of binary forms by the two linear
variables increases its dimension by at least one, as the least
order at infinity shows. It follows successively that the products
span $V_t$ for every $l<h_t$. We subtract lifts of these products.
As the kernel of reduction on sections is $2H^0(E_{t-1})$,
induction on $t$, using $h_{t-1}\ge h_t$, proves the lemma.
\end{proof}

We apply Lemma~\ref{lem:peel} to the pairs of Section~\ref{s:7} at
width $w\le t$. The set of pairs in degree $d$ is the sum of the
images of the set of pairs in degree
\begin{equation}\label{eq:remove}
                    m=d-2(h_t-1)
\end{equation}
under multiplication by the $h_t$ monomials of degree $h_t-1$, and obstructions
commute with these multiplications. This remains true even if the number of sections
drops at the next level.

Next we count the reductions of graphs of a matrix depending analytically on the
twist parameter, with a single factor $2^w$ in the bound.

\begin{lemma}\label{lem:graph}
Let $D(\varpi)$ be an integral restricted analytic matrix on $R$ with
$h$ columns, whose $\varpi^i$-coefficients are divisible by $2^i$.
Suppose at $\varpi=0$ it is injective and all its Smith exponents are at
most $N$. As $\varpi \in R$ and $t\ge w\ge1$ vary with $w$ fixed, the
saturated graph lattices
\[
 \{(u,2^{-t}D(\varpi)u): u\in R^h,\ D(\varpi)u\equiv0\bmod 2^t\}
\]
have at most $2^w(1+h+N+w)^C$ distinct reductions modulo $2^w$,
even if one records $\varpi\bmod2^w$ at the same time, where the
exponent $C$ does not depend on the number of rows.
\end{lemma}
\begin{proof}
We encode the lattice by its Pl\"ucker vector, subdivide the disk,
analyze the chains of the subdivision and the annuli leaving them,
and finally count the faces of a line arrangement.

The Pl\"ucker vector of the graph has blocks $2^{-it}F_i(\varpi)$,
where $F_i$ lists the $i$-minors with their signs and repetitions,
and $F_0=1$. We normalize the vector by a power of two so that it is primitive. Its
residue modulo $2^w$ determines the reduced lattice, since a unit minor puts the
corresponding coordinates in identity form. By the determinantal ideals at $0$, each
block has Gauss valuation at most $hN$ at the root disk, and once normalized its
reduction has degree at most $hN$.

On any subdisk $\varpi=a+2^l u$ we normalize each block by its Gauss
valuation, and for a normalized block we let $r$ be the largest degree
of its reduction. We claim that on the two children the sum of the new
degrees is at most $r$. To see this, take a coordinate attaining degree
$r$. At a residue $\alpha$, its order
of vanishing $s$ modulo two bounds the increase of the block
valuation by $s$, as the coefficient of $u^s$ after substituting
$\alpha+2u$ shows. Every coefficient of index greater than that
increase vanishes after normalization. Summing over the two
residues proves the claim.

We subdivide while the sum of degrees is positive. By the claim
there are at most $O(1+h^2N)$ vertices at which both children have
positive sum or the sum decreases. Between them lie chains along
which only one child has positive sum and all degrees are constant.
Along such a chain each valuation increases by its degree at each
step. We use a common center in the final disk, or in the
intersection for an infinite chain. On an annulus departing the
chain at depth $l$, write $\varpi=a+2^lu$ with $u$ odd. Except within
$w$ steps of either end, a block of degree $r$ then reduces, after
normalization, to a fixed vector times $u^r$ modulo $2^w$, because
the valuations of the Taylor terms of index $j$ have slope $j$ in $l$
and lie above the line of slope $r$ throughout the chain, so for
$j\ne r$ the excess there is at least $w$. This includes the case $r=0$. On the at
most $2w$ end annuli, and on the disks of degree sum zero, ordinary substitution
modulo $2^w$ suffices. On an infinite chain we also include its center, discarding
zero blocks.

On a middle annulus, that is, one that is not an end annulus, for
fixed $u\bmod 2^w$ the remaining block valuations are affine
functions of $(l,t)$ with slopes $(r,-i)$. To normalize their
concatenation, it suffices to know which of them is smallest and
every difference from the minimum clipped at $w$. The comparisons
at the integers between $-w$ and $w$ give $O((h+1)^2(w+1))$ lines.
Inserting the lines one at a time shows that their planar
arrangement, including edges and vertices, has quadratically many
faces. On an end annulus or a terminal disk, only $t$ varies after
the residue of its parameter is fixed. The residue of $\varpi$ is
already fixed on the middle annuli, and on the other pieces it is
determined by that same parameter. Multiplying these bounds proves
the lemma.
\end{proof}

To apply Lemma~\ref{lem:graph} to cohomology, let $B_0\in\UU_2$, and let
$\FF(\varpi)$ be the extension obtained by twisting a fixed reflexive sheaf by
$\varpi B_0$, $\varpi \in R$. We claim that the two-term complex of
Section~\ref{s:3} may be chosen analytic in $\varpi$, with $\varpi^i$-coefficients
divisible by $2^i$ and with $h^0(Y,\FF(0)_1)$ columns after removal of unit
entries. To construct it, write a transition function for $B_0$ as
$\exp(4a)$ on the formal overlap, work over $R[[Z]]$, with ideal
$(2,Z)$, and twist by the formal series $\exp(2Za)$, whose
coefficients are integral. Only after constructing the complex do we substitute
$Z=2\varpi$. The formal existence theorem on the
projective line algebraizes the resulting pushforward bundle, and
the large twist and restriction construction works over this local
ring by cohomology and base change. Splitting off unit entries by
invertible row and column operations over the same ring leaves a
matrix with the claimed properties. Modulo $2^w$, the bundle and
the complex, including the identifications with cohomology, depend
only on $\varpi\bmod2^w$.

For this matrix the pairs of Section~\ref{s:7} are the reduction
of the graph followed by the quotient of the second coordinate by
the image of the matrix modulo $2^w$, so Lemma~\ref{lem:graph}
counts the obstruction tests as well. When we apply
Lemma~\ref{lem:peel}, we form the analytic complex only in the
smaller degree \eqref{eq:remove}, and the multiplication maps at width
$w$ are fixed once $\varpi\bmod2^w$ is fixed.

\subsection{Varying the marked point}\label{s:17}
We now bound $N$ in Lemma~\ref{lem:graph} in mean. A chosen
integral translate might itself have a section, so we choose an
unbalanced translate and vary the marked point in a disk on the same
curve. Large Smith exponents then force a Wronskian to be small,
which the next lemma shows to be rare.

\begin{lemma}\label{lem:wron}
Let $f_1,\ldots,f_h\in R\langle s\rangle$ have coefficients of
index $i$ divisible by $2^i$. Suppose every primitive integral
combination has Gauss valuation at most $b_0$. The Wronskian
$\mathcal W=\det(f_j^{(i)})_{0\le i<h,1\le j\le h}$
has Gauss valuation and normalized reduction degree at most
$(2+b_0+h)^C$. For each fixed $a>0$,
\[
       \int_R (1+v(\mathcal W(s)))^a ds
                      \ll_a (2+b_0+h)^{C_a}.
\]
\end{lemma}
\begin{proof}
We choose the columns inductively, bound the resulting differential
operators, and then apply Weierstrass preparation. Write $\mu$ for the Gauss valuation on the fraction field of
$R\langle s\rangle$, and permute the columns successively. With
$\mathcal W_i$ the Wronskian of the first $i$ columns and
$\mathcal W_0=1$, put
$\mathcal D_i(f)=\mathcal W(f_1,\ldots,f_i,f)/\mathcal W_i$, so that
$\mathcal D_0(f)=f$. As the next pivot $p$ we choose a remaining
column minimizing $\mu(\mathcal D_i(p))$. These monic differential
operators satisfy
\[
              \mathcal D_{i+1}(f)=\mathcal D_i(p)\big(\mathcal D_i(f)/\mathcal D_i(p)\big)',
\]
because both sides are monic differential operators of order $i+1$ that annihilate the
same $i+1$ independent columns, and $\mathcal W_{i+1}\ne0$.

Suppose $\mu(\mathcal D_i(f))\le b_i$ for every primitive combination of
the remaining columns. For a primitive combination $f$ excluding
$p$, the quotient $u=\mathcal D_i(f)/\mathcal D_i(p)$ has
nonnegative valuation. Choose $c\in R$ maximizing $\mu(u-c)$. This
maximum is finite and at most $b_i-\mu(\mathcal D_i(p))$, by the
induction hypothesis applied to $f-cp$. The normalized reduction of
$u-c$ is a nonconstant rational function, since otherwise we could
improve $c$. Its numerator and denominator have degrees at most
$L=1+\mu(\mathcal W_i)+b_i$, because the unnormalized determinants have
integral coefficients of index $j$ divisible by $2^j$ and
valuations at most $\mu(\mathcal W_i)+b_i$. We pass to a finite unramified
extension with enough residues to choose one avoiding the zeros of
the reduced denominator, and translate to a lift of that residue.
Translation preserves the Gauss valuation on integral series, and the
denominator is a unit in that local expansion. Subtracting the constant value of the
reduced fraction shows that some Taylor coefficient of index between one and $L$ is a
unit, and differentiation loses at most $\log_2 L$ in valuation. Consequently
one can take
\[
 b_{i+1}=b_i+\log_2 L,\qquad
             0\le\mu(\mathcal W_{i+1})\le\mu(\mathcal W_i)+b_i.
\]
This proves the nonvanishing by induction. As
$L\le1+(i+1)b_i$, these bounds are polynomial, by
$\log_2(1+x)\le 2\sqrt{x}$ and summation of the increments of
$\sqrt{1+b_i}$. The assertion on the reduction degree follows from
the divisibility of the coefficients.

For the integral bound, Weierstrass preparation writes the
remaining valuation as a sum of distances $v(s-\alpha)$ to at most
that many roots in the closed disk. Each distance has bounded
moments of every fixed order, since $v(s-\alpha)\ge l$ confines $s$
to at most one class modulo $2^l$.
\end{proof}

Let $P_s$ be the point on the
reciprocal chart with $X=8s$ and $z=\sqrt{f_\infty(8s)}$, the square
root chosen by the binomial series at one. Write $P'_s=\iota P_s$
and $a_s=[P'_s-P_s]$. For fixed $s\in R$, moving the marked point to
$P_s$ preserves the law of the coefficients, because the new polynomial
\[
    f_s(x)=(1+8sx)^n f\!\left(\frac{x}{1+8sx}\right)/f_\infty(8s)
\]
has a coefficient map that is an isometry on residue classes at every
precision, with inverse obtained by changing $s$ to $-s$. The
coordinate change and the unit square root give isomorphic integral
models, so $V$, $m_\infty$, $H$ and the reduction data
are unchanged, and the differential frame changes by a unimodular
matrix reducing to the identity.

The next lemma bounds these Smith exponents, uniformly in the fixed twist.

\begin{lemma}\label{lem:sample}
Fix any $\gamma\in J(K)$ and integers $0\le m\le g-1$, $k\ge m+1$.
Let $N_s$ be the largest level admitting a primitive section for
the reflexive extension of
\[
              \gamma+k\HH-(2k-m)P_s ,
\]
with value zero if no such level exists and infinity if unbounded.
For each fixed $a>0$,
$\int_R (1+N_s)^a ds\ll_a(k+1)^{C_a}$,
uniformly in the curve and $\gamma$.
\end{lemma}
\begin{proof}
We embed the sheaf in an extension of $\gamma+k\HH$, extract at most
$e$ functions of $s$ from the columns of large Smith exponent, and apply
Lemma~\ref{lem:wron} to their Wronskian.

Let $\mathcal M$ extend $\gamma+k\HH$, and set $e=2k-m$.
Subtracting the horizontal Weil divisor $eP_s$ gives a natural
inclusion of the indicated sheaf into $\mathcal M$. The inclusion is an isomorphism at
the generic point of the special fiber and the reductions are torsion free, so it
preserves primitivity. Its image on the generic fiber vanishes along $eP_s$.

Fix an integer $b_1>6k+1$. In the two-term complex of Section~\ref{s:3} for
$\mathcal M$, in Smith normal form, take the columns of exponent at least $b_1$,
including infinite exponents (free kernel columns). Modulo $2^{b_1}$ these give
sections with independent reductions. Every section at level
$2b_1$ reduces modulo $2^{b_1}$ into their span, since its
coordinates in the other columns vanish to that precision. We claim
that the number $h$ of these columns is at most $e$. The
pushforward on the special line splits with total degree
$2k-g-1$ and larger degree at most $k$, since torsion-free rank-one
sheaves of negative degree on the integral curve have no sections.
Hence $h\le\max(k+1,2k-g+1)\le e$. If $h=0$, the desired level is
impossible.

To obtain functions of $s$, trivialize the rank-two pushforward of
$\mathcal M$ over $R[[X]]$, and write $M$ for multiplication by $z$.
Lift the local coordinates of each column to
$v_j(X)\in R[[X]]^2$, evaluate at $X=8s$, and apply a row of
$M(8s)+\sqrt{f_\infty(8s)}\,I$ of maximal Gauss norm, the same for
all columns. Call the resulting functions $f_j(s)$. This
matrix has rank one over the fraction field, so the chosen row
controls the Gauss norm of the whole output on every vector. By
the binomial series, the coefficients of index $i$ are divisible by
$2^i$.

We claim that every primitive combination of the $f_j$ has Gauss
valuation at most $6k$. For a primitive combination $v$ of the
$v_j$, the determinant $\det(v,Mv)$ modulo two has order at most
$2k$ at infinity, because it is a nonzero section of
$\det(\pi_*\mathcal M)_1\otimes\OO(g+1)=\OO(2k)$, where $\pi$ is
the double cover. It is nonzero at the generic point because $z$
generates the quadratic function field of the special fiber. After the
substitution $X=8s$ its Gauss valuation is at most $6k$. Replacing
$Mv$ by $(M+zI)v$ leaves the determinant unchanged, and the claim
follows.

Finally, suppose that a primitive section exists at level $2b_1$
for the subsheaf. Then a primitive combination of the $f_j$ and its
first $e-1$ derivatives vanish at $s$ modulo $2^{b_1}$. To see this,
also for a singular specialization of $P_s$, lift the section
locally in the source bundle over $R[[X]]$, where the inclusion is
an integral matrix. On the generic disk, the row used above factors
through projection onto the chosen sheet, since it annihilates the
opposite eigenline. The local image therefore vanishes to order at
least $e$ at the given parameter, and reduction and differentiation
in the disk coordinate preserve the congruence. It follows that
$v(\mathcal W(s))\ge b_1$ for the Wronskian of these $h$ columns. By
Lemma~\ref{lem:wron} and Markov's inequality, this event has probability
$O_{a'}((k+1)^{C_{a'}}b_1^{-a'})$ for any fixed $a'$. The columns may
depend on $b_1$, but the estimate is uniform. Taking $a'>a+1$ and
summing the tail proves the lemma.
\end{proof}

\subsection{Proof of the estimate for translates}\label{sec:star}
We now prove \eqref{eq:starmean}. We may assume $d<g$, since for $d=g$ the trivial bound suffices. We
average first over $s$ on the fixed curve and then over $f$, which
is legitimate by the measure-preserving change of Section~\ref{s:17}.
Put $b_*=4V_\infty$. Then $b_*a_s\in\UU_2$ for every $s$, because the local class of
$a_s$ is supported at infinity, so that $V_\infty a_s\in\mathcal P$
by Section~\ref{s:5}. The translates to be tested are therefore covered by
\[
     (d-i)P_s+iP'_s+\varpi b_* a_s,\qquad
          i\bmod b_*,\quad \varpi \in R,
\]
and one representative per residue suffices, as $\Z$ is dense in $R$. The level-zero
contribution is at most twice the level-zero bound of Section~\ref{s:8}, because
$\Gamma_\infty$ has at most two classes modulo $2G$.

At the positive levels we use the same $V$ centers $\gamma,\tau$
as in Section~\ref{s:8}. At the shallow levels
$1\le j\le 2c+2$ we absorb $2^j\gamma+\tau$ into the fixed twist
and take $t=j$, $w=2$. At $j=1$, where $t<w$, we take
$\varpi$ modulo four, since $4b_*a_s\in\UU_4$. At the deep levels
$j\ge2c+3$ we take the fixed
twist $\tau$ and put $t=j-c$, $w=c+2$. As proved in
Section~\ref{s:8}, the square-zero perturbation by
$2^j(\gamma+Q)$, $Q\in\mathcal P$, at width $w$ is independent of
$j$, and so is the perturbation by $2^jQ$ at each fixed shallow
level. In either range, therefore, a single reduced
graph with the common width-$w$ bundle determines a single
necessary test. By Section~\ref{s:7}, the number of normalized
classes it admits is at most
\[
                 2^d\min\{2^{h_t},\,2C(F)\},
\]
since the moving part is trivial at level $t$ and $h_j\le h_t$. Here
$h_t$ is taken before the square-zero perturbation. As before, the
possible torsion lifts cancel against the denominator.

For each positive value $h_t=h$ we remove $h-1$ fibers by
Lemma~\ref{lem:peel}, which leaves the degree $m=d-2h+2$. Subtracting
these fibers changes $i$ to $i-h+1$, and we choose its new
representative $k$ in $[m+1,m+b_*]$, which only translates $\varpi$ by
an integer. At $\varpi=0$ the sheaf in this smaller degree is the one in
Lemma~\ref{lem:sample}, with the fixed twist for the level in
question. Hence, for almost every $s$, its matrix is injective and its
largest Smith exponent has all fixed moments bounded polynomially
in $m+b_*+1$. Lemma~\ref{lem:graph} and its application to
cohomology bound the mean number of tests for this $h$, one center
and one residue by
\[
                        2^w(1+m+b_*+w)^C .
\]
The count covers the whole deep range at once. A representative of
each realized graph may be chosen among the parameters with the given
$h$, so the digit bound applies even when a graph serves many levels.

Summing, with $b_*\ll(1+m_\infty)^2$ and $2^c\le V$, we obtain
\begin{equation}\label{eq:averageP}
 \int_R T^*(f_s)\,ds\ll
 V^2(1+c+m_\infty)^C 2^d
          \min\{2^{\lfloor d/2\rfloor},(d+1)^C C(F)\}.
\end{equation}
For the first alternative we use
$\sum_{1\le h\le1+\lfloor d/2\rfloor}2^h(1+d-2h+2)^C
\ll_C2^{\lfloor d/2\rfloor}$, which is why we passed to the smaller
degree, and for the second the unweighted sum. The level-zero bound of
Section~\ref{s:8} fits both alternatives.

Finally, $V^2$ has a bounded moment of order strictly greater than one by
\eqref{eq:mom}, and the remaining powers of $c,m_\infty$ require only arbitrarily
small additional moments. To the second term we apply the bound of
Section~\ref{s:9} for the probability that $2G_{\max}\ge d-H/2$ and
the polynomial moments of $r$, absorbing polynomial factors into $A$.
This proves \eqref{eq:starmean} and completes the proof of Theorem~\ref{thm:quant}.
\section{Degrees close to the genus in odd degree}\label{sec:gap}

We now prove Theorem~\ref{thm:near}. For large $d$ the bound
\eqref{eq:Tmean} loses a factor of $d+1$, which at sufficiently deep
levels comes entirely from the odd-order torsion in $G$. This torsion
vanishes when $V$ is a power of $2$, and when $V=1$ the leading constant
can be tracked as well. We therefore bound $T$ on the subfamilies
$\mathcal V$ and $\mathcal V_1$ of Section~\ref{sec:vol}, and their
densities from below.

\begin{proposition}\label{prop:volume1}
In odd and even degree we have
\begin{align*}
 \mathbb E[\mathbf1_{\mathcal V}T]&\ll
  2^d\min\{2^{\lfloor d/2\rfloor},1+(g+1)^A2^{-d/A}\},\\
 \mathbb E[\mathbf1_{\mathcal V_1}T]&\le
  2^d(2\Pr(\mathcal V_1)+o(1))\qquad(g/2\le d<g).
\end{align*}
In odd degree it follows that
\begin{align*}
 E_{\mathcal V}(g,d)&\ll 2^{d-g}
   \min\{2^{\lfloor d/2\rfloor},1+(g+1)^A2^{-d/A}\},\\
 E_{\mathcal V_1}(g,d)&\le
    2^{2+d-g}\Pr(\mathcal V_1)+o(1)\qquad(g/2\le d<g).
\end{align*}
Both $o(1)$ terms are uniform in $d$ in the indicated range as $g\to\infty$.
In odd degree and for $d<g$, the same bounds hold for the failure of the
stronger conclusions of Proposition~\ref{prop:transfer}.
\end{proposition}

In odd degree, $E_{\mathcal V}(g,d)\ll 2^{d-g}$ once
$d\ge C_1\log_2(g+1)$, which with a lower bound for the density of
$\mathcal V$ gives the second term in Theorem~\ref{thm:near}, and
$\mathcal V_1$ gives the explicit constant at $d=g-3$. In even degree
these estimates bound $T$ rather than the $T^*$ required by
Proposition~\ref{prop:transfer}. For $b\ne0$,
Sections~\ref{s:14}--\ref{sec:gap-one} treat level zero, the positive
levels, and the positive levels when $V=1$; the proof of
Proposition~\ref{prop:volume1} then restores the locus $b=0$.

\subsection{The count at level zero}\label{s:14}

We count the twists of a fixed invertible reference class of degree
$d$ that have a section at level zero, beginning with invertible
extensions. Let $A_d$ count the pairs of a degree-zero twist in the
special Picard group and a nonzero section of the twisted reference
sheaf, and $U_d$ the twists with at least one such section. We claim
that for $2\le d\le g$,
\begin{equation}\label{eq:m14.1}
 U_d=A_d-2A_{d-2}.
\end{equation}
We use references in degrees $d$ and $d-2$ that differ by
$\mathcal H$. For a twist with a section, the sections in degree $d-2$
form a subspace of codimension one in those in degree $d$, so the
number of nonzero sections in degree $d$ minus twice the number in
degree $d-2$ is one. To see this, split the pushforward to $\PP^1_k$
into its two summands. Their degrees sum to $d-g-1<0$, so at most one
has sections, and twisting down by one on $\PP^1_k$ lowers the dimension
of its sections by one whenever it is positive. This holds for every
local module type.

To compute $A_d$, put $q=\deg P$, $Q=2^q$ and $u=(z/2)^q$ for
$P^m\parallel b_h$. The local factor of the section polynomial in the
normalized degree series is
\[
 \sum_{a=0}^{m-1}Q^a u^{2a}+\frac{Q^m u^{2m}}{1-u},
\]
because, by the unit calculation in Section~\ref{s:8}, orders of
vanishing at $P$ below $2m$ must be even, an order $2a$ permits $Q^a$
twists, and every order at least $2m$ permits $Q^m$ twists. Away from
$b$ the local factor is $(1-u)^{-1}$, so $2^{-d}A_d$ is the coefficient
of $z^d$ in
\[
 \frac{G_b(z)}{(1-z)(1-z/2)},\qquad
 G_b(z)=\prod_{P^m\parallel b}
 \left((1-u)\sum_{a=0}^{m-1}Q^a u^{2a}+Q^m u^{2m}\right).
\]

The factor $(1-z/2)^{-1}$ accounts for infinity, and since sections are
homogeneous, $G_b$ includes the correction at infinity whenever
$m_\infty>0$. Each factor of $G_b$ equals $1$ at $z=1$, and by the
geometric series the absolute values of its coefficients at
$z=2^{1/8}$ sum to at most $1+C2^{-q/2}$. With $C_b$ as in
Section~\ref{s:10}, enlarging the absolute constant if needed, summing
coefficients up to $d$ and bounding the tail gives
\[
 2^{-d} A_d=2+O(C_b 2^{-d/8}),\qquad
 2^{-d} U_d=1+O(C_b 2^{-d/8}).
\]

The same estimate holds for a coset with noninvertible extension, with
$d$ replaced by $L=d-\alpha$ in the error and the multiplicities in
$G_b$ by the $c_P$, because each section count acquires the factor
$2^\alpha$ from the kernel of the local unit maps and the degree cutoff
becomes $L$. For $L=0,1$ the count in degree $L-2$ is taken to be zero,
and for $L<0$ there are no sections. After the level-zero cancellation
of Section~\ref{s:8}, the contribution of level zero to $T$ is
therefore at most
\begin{equation}\label{eq:m14.2}
 V\left(1+O(C_b2^{-(d-H/2)/8})\right)2^d .
\end{equation}
After division by $2^d$, the mean absolute error in \eqref{eq:m14.2} is
$O(2^{-d/8})$, by H\"older's inequality applied to $C_b$, $V$ and
$2^{H/16}$ with exponents $4,2,4$.

\subsection{Odd-order torsion at positive levels}\label{sec:gap-odd}

We now isolate the odd-order torsion in \eqref{eq:m8.1}. Let
$\omega=0$ if $V$ is a power of $2$ and $\omega=1$ otherwise. We claim
that for every separable dyadic equation with $b\ne0$ and every
$1\le d\le g$,
\begin{equation}\label{eq:m14.3}
 T\ll 2^d\min\Big\{V(1+c)2^{\lfloor d/2\rfloor},\
   V\big(1+C_b2^{-(d-H/2)/8}\big)+V(1+c)(1+\omega d)\,C(F)\Big\}.
\end{equation}

The first bound in the minimum is \eqref{eq:m8.1}, which also suffices
for $d=1$. In the second, the first term is the level-zero bound
\eqref{eq:m14.2}. The positive levels have at most $V$ centers, and by
the one-digit expression of Section~\ref{s:7} the $2c+2$ shallow
positive levels contribute $O(V(1+c)2^dC(F))$. In the deep range, the
fixed sheaf attached to a center depends only on its odd-torsion
component. For the zero component it is the reflexive extension of
$D_d$, and all its sections on the special fiber lift, because the
generic dimension is $1+\lfloor d/2\rfloor$ and Section~\ref{s:3}
bounds the special dimension by the same number. The Smith normal form
of its matrix therefore has no positive finite exponents, and the zero
component gives only one deep test.

A nonzero odd-torsion component exists only when $\omega=1$. By the
bound for $h^0(Y,\mathcal G)$ in Section~\ref{s:3}, the Smith normal
form of its matrix has at most $1+\lfloor d/2\rfloor$ positive finite
exponents, so Section~\ref{s:7} yields at most
$1+2(c+2)(1+\lfloor d/2\rfloor)$ runs, each contributing $O(2^dC(F))$
per center. This proves \eqref{eq:m14.3}.

\subsection{Positive levels when the volume is one}\label{sec:gap-one}

On $\mathcal V_1$ the positive levels contribute at most as much as
level zero, up to a lower-order error, which gives the factor $2$ in
the second bound of Proposition~\ref{prop:volume1}. We show that the
first obstruction test is independent of the level, describe it by
binary forms, and average over the first digit.

The condition $V=1$ forces the special fiber to be smooth at infinity,
because in even degree with $a_1$ even the reciprocal integral
$Z^\infty_1$ counts unit square roots averaged at $X=2z$. For $z\in2R$
we have $f_\infty(2z)\equiv1\bmod8$, which has two square roots, so
$Z^\infty_1\ge1$, which would give $V_\infty\ge2$.

Write $\infty$ for the smooth reduction of the marked points. When
$V=1$ we have $J(K)=\mathcal P$ and $|J(K)[2]|=r$. For $Q\in\mathcal P$
and all $j\ge1$, the first digit of $2^jQ$ is the same element
$\xi=\log Q\bmod 2S$ of $L_0$. The reference sheaf reduces to
$\mathcal O_Y(d\infty)$, whose sections all lift by the dimension
argument of Section~\ref{sec:gap-odd}. The first obstruction test is
therefore $\xi\in K_s$ for some nonzero special section $s$,
independently of $j$. After normalization such a digit contributes at
most $r$ to $T$, since its fiber in $\mathcal P/2\mathcal P$ has size
$r^2$.

Write $d=2l+\varepsilon_d$ with $\varepsilon_d\in\{0,1\}$, and let
$k[X,Z]_i$ be the space of binary forms of degree $i$ in $X,Z$, with
$Z=0$ at infinity. A nonzero section $s$ is represented by a nonzero
form $p\in k[X,Z]_l$. We claim that in the perfect pairing with
$k[X,Z]_{g-1}$,
\[
 K_s^\perp=pZ^{\varepsilon_d} k[X,Z]_{g-1-l-\varepsilon_d}.
\]
The homogeneous polynomial on the normalization is the pullback of $p$
under squaring, times the extra factor at infinity when $d$ is odd. The
divisibility test of Section~\ref{s:9} forces the stated factor on the
base, which gives one inclusion, and equality follows from
$\dim K_s=l+\varepsilon_d$ (Section~\ref{s:7}).

Assume $l\ge1$. For $i=l,l-1$ let $\mathcal K_i(\xi)$ be the space of
$p\in k[X,Z]_i$ for which $\xi$ annihilates
$pZ^{\varepsilon_d} k[X,Z]_{g-1-i-\varepsilon_d}$. We claim that
\[
 \mathbf 1_{\mathcal K_l(\xi)\ne0}
 \le (|\mathcal K_l(\xi)|-1)-2(|\mathcal K_{l-1}(\xi)|-1).
\]
If $\mathcal K_{l-1}(\xi)$ is nonzero, the products of its elements
with $X$ and with $Z$ span a subspace of $\mathcal K_l(\xi)$ of
dimension at least $\dim \mathcal K_{l-1}(\xi)+1$, because the product
with $X$ of a form of least order along $Z=0$ lies outside the image of
multiplication by $Z$. This proves the claim.

Put $\Sigma_i=r\sum_{\xi\in L_0}(|\mathcal K_i(\xi)|-1)$. Interchanging
the sums and counting the intersection of two subspaces gives
\[
 \Sigma_i=2^{i+\varepsilon_d}\sum_{0\ne p\in k[X,Z]_i}
 \big|W\cap pZ^{\varepsilon_d} k[X,Z]_{g-1-i-\varepsilon_d}\big|.
\]
The zero form in each intersection gives
$2^{i+\varepsilon_d}(2^{i+1}-1)$. The rest of $\Sigma_l$ is at most
$2^{l+\varepsilon_d+o(g)}$ uniformly in $F$, because $|W|=2^{o(g)}$ and
each nonzero binary form of degree $g-1$ has at most $2^{o(g)}$
homogeneous divisors. For the divisor bound, fix a degree threshold
$a$. Primes of degree at most $a$, including infinity, contribute a
factor polynomial in $g$, and the others a factor at most $2^{g/a}$.
Letting $a$ grow after $g$ gives the bound $2^{o(g)}$, and the same
argument bounds the number of divisors of $F$, whose degree is at most
$2g+2$. The positive-level contribution on $V=1$ is therefore at most
\begin{equation}\label{eq:m14.4}
 \Sigma_l-2\Sigma_{l-1}\le 2^d+2^{l+\varepsilon_d+o(g)}.
\end{equation}
For $g/2\le d<g$ the last term is $o(2^d)$ uniformly.

\begin{proof}[Proof of Proposition~\ref{prop:volume1}]
On $\mathcal V_1$ we combine \eqref{eq:m14.2} and \eqref{eq:m14.4}.
Restoring the square locus $b=0$ changes the mean by at most $1/2$, and
we obtain
\[
 \mathbb E[\mathbf 1_{V=1}T]\le
 2^d\left(2\Pr(V=1)+o(1)\right).
\]
On $\mathcal V$ the term $\omega d$ in \eqref{eq:m14.3} vanishes. The
bound for the mean error after \eqref{eq:m14.2}, the estimate for
$\mathbb E[\mathbf1_{b\ne0}V(1+c)C(F)]$ in Section~\ref{s:9}, and
the square locus give, in both degrees,
\[
 \mathbb E[\mathbf 1_{\mathcal V}T]\ll
 2^d\min\{2^{\lfloor d/2\rfloor},1+(g+1)^A2^{-d/A}\}.
\]
In odd degree $T^*=T$, so applying \eqref{eq:transfer} to the last two
displays proves the remaining assertions.
\end{proof}

\subsection{The probabilities of the two subfamilies}\label{s:15}

We now bound the densities of $\mathcal V_1$ and $\mathcal V$ from
below. In odd degree the event $N=1$ alone gives $\Pr(V=1)\ge1/2$ for
every $g$, by Section~\ref{s:5}, and we improve this by allowing $N$ to
have simple roots. Below, $P$ runs over the monic irreducible
polynomials of $k[x]$, and $Q=2^{\deg P}$.

\begin{proposition}\label{prop:prob}
In odd degree, and in even degree conditional on $a_1$ odd, we have
\[
 \begin{aligned}
 \liminf_g\Pr(V=1)&\ \ge\
 c_1=\frac12\prod_P\left(1+\frac{Q-1}{2Q^3(Q+1)}\right)>0.5245,\\
 \liminf_g\Pr(V\in 2^{\Z_{\ge0}})&\ \ge\
 c_2=\frac78\left(1-\sum_P\frac{1}{2(Q+1)(Q^2+1)}\right)>0.8096 .
 \end{aligned}
\]
\end{proposition}
\begin{proof}
We compute the local factor of $V$ at a prime dividing $N$ simply,
average over primes, and check the numerical bounds.

Restrict to squarefree $N$. By the multiplicativity in
Section~\ref{s:6},
\[
 V=\prod_{P\mid N}(1+Z_P).
\]
Each $Z_P$ is a nonnegative integer, by the exact parametrization,
which preserves the residue polynomial, and has mean one conditional on
the equation modulo $4$.

Fix $P\mid N$, a residue root $\alpha$ of $P$ and a lift $x_0$ of
$\alpha$ to the unramified integer ring $R_P$, and put $A=a(\alpha)$.
We use the absolute value with $|2|_P=Q^{-1}$ and Haar probability
measure on $R_P$. A monic lift of $P$ has a unique root $x_0+2z$ in the
residue disk of $x_0$, with $z$ uniform in $R_P$, because each
successive digit of the coefficients acts on the root by evaluation at
$\alpha$ divided by $P'(\alpha)\ne0$, an isomorphism. The solution ring
is $R_P$, and the extra quotient condition holds since $P\mid b$. The
measure $Q^{-1}$ of the residue class cancels the norm factor of two,
so
\begin{equation}\label{eq:m15.1}
 Z_P=\int_{R_P}\ \sum_{v^2=f(x_0+2z)} |v|_P^{-1}\,dz.
\end{equation}
As elsewhere, the finitely many zero values can be omitted.

Put $b_1=b'(\alpha)$ and $e_1=e'(\alpha)$, with $e$ as in
\eqref{eq:m5.1}, and expand $f(x_0+2z)$ modulo $8$ as
$f(x_0)+4(Bz+Cz^2)$. Writing $f=\tilde a^2+x\tilde b^2+2\tilde e$ for
an integral lift of $e$ and using $\tilde b(x_0)\equiv0\bmod 2$, we find
\[
 B=Aa'(\alpha)+e_1,\qquad C=a'(\alpha)^2+\alpha b_1^2 .
\]

Suppose first that $A\ne0$, and set $v_0=\tilde a(x_0)$. Since
$P\mid N$, the constant $c_0=(f(x_0)-v_0^2)/4\bmod 2$ is defined.
Hensel's lemma applied to $w^2+v_0w$, where $v=v_0+2w$, shows that
there are two unit roots if and only if
\[
 \Tr_{k_P/k}\!\left(\frac{c_0+Bz+Cz^2}{A^2}\right)=0 .
\]
As the trace is invariant under squaring, the linear part of this
condition in $z\bmod 2$ is nonzero unless
\begin{equation}\label{eq:m15.2}
 e_1+\sqrt{\alpha}\,A b_1=0.
\end{equation}
If the linear part is nonzero, half of the disk contributes and
$Z_P=1$. If \eqref{eq:m15.2} holds, the trace is constant on the disk,
and conditional on $f\bmod4$ its value is fixed by the next digit and
uniform on $\{0,1\}$, so $Z_P=0$ or $2$ with probability $1/2$ each.
These values at distinct such primes are independent by the Chinese
remainder theorem, as the sum of their degrees is at most $g$.

Suppose next that $A=0$, so that \eqref{eq:m15.2} becomes $e_1=0$. When
it fails, the integral polynomial $G(z)=f(x_0+2z)/4$ has unit
derivative on the disk, so it maps the Haar probability measure on each
residue class to the Haar probability measure on one residue class.
Substituting $v=2w$ in \eqref{eq:m15.1} expresses $Z_P$ through the sum
of the inverse Jacobians $|2w|_P^{-1}$ of the squaring map over the
solutions of $w^2=G(z)$. By change of variables and bijectivity of
squaring on the residue field, this sum averages to one on each residue
class, so again $Z_P=1$. When \eqref{eq:m15.2} holds, the conditional
mean one gives $\Pr(Z_P\ge2\mid f\bmod4)\le1/2$.

By division by monic polynomials, for a fixed finite set of primes the
residues of $a,b,e$ modulo any fixed powers of these primes become
independent and uniform as $g\to\infty$. Hence $P^m\mid N$ with
probability $Q^{-2m}$, and conditional on $P\parallel N$ the pair
$(b_1,e_1)$ is uniform among nonzero pairs, independently of $A$, so
\eqref{eq:m15.2} holds with probability $1/(Q+1)$ for every $A$. These
calculations pass to all primes, since some prime of degree above $l$
divides $N$ with probability at most $\sum_{q>l}2^{-q}/q$ uniformly in
$g$.

For the first bound we require at each $P$ either $P\nmid N$, or
$P\parallel N$ together with $A\ne0$, \eqref{eq:m15.2} and the trace
value giving $Z_P=0$. This forces $V=1$, with limiting local factor
\[
 (1-Q^{-2})\left(1+Q^{-2}\frac{1-Q^{-1}}{2(Q+1)}\right).
\]
For the second bound, $N$ is squarefree with limiting probability
$\prod_P(1-Q^{-4})=7/8$, and conditional on this each prime occurs with
probability $1/(Q^2+1)$ in the limit. At each prime $P\mid N$ the
condition $Z_P\in\{0,1\}$ fails with probability at most
$1/(2(Q+1))$, and a union bound suffices without any independence of
these failures. This proves the two bounds, using
$\prod_P(1-Q^{-2})=1/2$ for the first. Both product evaluations follow
from unique factorization in $k[x]$.

For the numerical bounds we truncate at degree $12$, using that there
are $q^{-1}\sum_{a\mid q}\mu(a)2^{q/a}$ primes of degree $q$. The
truncated product bounds $c_1$ from below, and the omitted part of the
sum defining $c_2$ is at most $\sum_{q>12}2^{-2q}/(2q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}]
Let $n=2g+1$ and $d=g-h$ with $h\ge3$ fixed. By
Proposition~\ref{prop:volume1},
\begin{align*}
 \delta_{g,d}&\ge\Pr(\mathcal V_1)-E_{\mathcal V_1}(g,d)
      \ge (1-2^{2-h})\Pr(\mathcal V_1)-o(1),\\
 \delta_{g,d}&\ge\Pr(\mathcal V)-E_{\mathcal V}(g,d)
      \ge \Pr(\mathcal V)-C_3\,2^{-h}
\end{align*}
for an absolute constant $C_3$ and all large $g$. The two subfamilies
have Haar densities, as $V$ is locally constant on the separable locus.
Taking lower limits as $g\to\infty$ and applying
Proposition~\ref{prop:prob} gives the first assertion, and for $h=3$
the first estimate gives $c_1/2>0.26225$. If $g-d\to\infty$, fix $h$,
use $\delta_{g,d}\ge\delta_{g,g-h}$ for all sufficiently large $g$, and
let $h\to\infty$. All these estimates also hold for the stronger
conclusions of Proposition~\ref{prop:transfer}.
\end{proof}

In even degree the same method gives the unconditional bounds
\[
 \liminf_g\Pr(V=1)\ge c_1/2,\qquad
 \liminf_g\Pr(V\in 2^{\Z_{\ge0}})\ge 3c_2/4 .
\]
The event that $a_1$ is odd gives half of each constant. For the second
bound we also use the event $a_1\equiv2\bmod4$ in the reciprocal
equation, which has probability $1/4$. Then $b_h$ vanishes at infinity
and $e_h$ has a simple zero there, so $\ord_\infty N=1$ on $b\ne0$. The
reciprocal version of \eqref{eq:m15.1} has $A=1$, $\alpha=0$ and
$e_1=1$, so $Z^\infty_1=1$ and $V_\infty=2$. The finite calculation
giving $c_2$ is unchanged, because conditional on any fixed finite
value of $m_\infty$ the conditions already imposed on the leading
coefficients leave the finite jets uniform as $g\to\infty$, with the
same large-prime bound. The omitted values of $m_\infty$, together with
the event $b=0$, have a geometric tail. This supplies the other quarter
of $c_2$.

\section{Lower bounds for the two local images}\label{s:11}

In this section we prove the lower bounds in Theorem~\ref{thm:local},
completing its proof. We first show that $W^0$ has a large image
under restriction to a fixed finite set of primes. For $I$ we then vary
points in smooth residue disks independently, and for $T$ we vary pairs
of points near fibers of $\pi$, so that their classes are divisible by
arbitrarily large powers of $2$. We let $g\to\infty$ for each fixed $d$
and obtain lower bounds for the actual local targets, with constants
independent of $d$. In even degree we restrict throughout to $a_1$ odd.
This set has probability $1/2$, and on it the special fiber is smooth at
infinity, $\pin$ and $\pinf$ have equal reductions, and the lower
coefficients remain independent. In this family we also take the degree
$h$ of the polynomials below to be even.

\subsection{Restrictions of $W^0$ at fixed primes}\label{sec:low-restrict}

To prove the dimension formula \eqref{eq:m11.1}, fix a finite list of
residue primes. We show that with
probability tending to one the logarithmic derivatives $P'/P$ of the
primes $P\mid F$ outside the list span all logarithmic derivatives of
units modulo the fourth powers of the primes in the list. These
derivatives are taken modulo the same fourth powers, which is well
defined in characteristic $2$, and units of the quotient lift to units of the
completed local rings.

Let $\mathfrak m$ be the product of those fourth powers. Each
nontrivial quadratic character of the finite unit group modulo
$\mathfrak m$ takes the value $-1$ on a set of primes whose reciprocal
norms have divergent sum. For real $0<t<1/2$, the Euler product of the
character is its generating series on monic polynomials, extended by
zero on nonunits, and this series is a polynomial, by complete
cancellation of the residues in degrees at least $\deg \mathfrak m$.
The Euler product of the trivial character diverges as $t$ increases to
$1/2$, and since the prime-power terms of order at least two stay
bounded, the logarithm of the ratio of the two products diverges. For a fixed finite
collection of such primes, the events that they divide $F$ become
independent once $n$ exceeds the sum of their degrees, so the
probability that $F$ is divisible by none of them can be made
arbitrarily small. As the logarithmic derivative is a homomorphism
to an $\F_2$-vector space, a union bound over the finitely many
characters proves the claim.

In even degree the spanning products must have even degree. The same
proof applies to the characters multiplied by $(-1)^{\deg}$, since the
series for a nontrivial unit character at $-t$ is still a polynomial
and the Euler product for the trivial character at $-t$ stays bounded.
Hence the products of even degree suffice.

Consequently, for fixed squarefree $p$, with probability tending to one
on the event that all primes of $p$ are good, the restrictions of $W^0$
modulo $p$ and $p^{2}$ have dimensions
\begin{equation}\label{eq:m11.1}
 \deg p-\nu(p),\qquad 2\deg p-\nu(p).
\end{equation}
To see this, put $z = U'/U$ for a subset product $U$. Then
$A^{2} = (Fz)' = F'z+Fz^{2}$. Locally at a good prime $P$ of degree $q$,
the space of logarithmic derivatives of units modulo $P^{2a}$, for
$a=1,2$, has dimension $aq$, because the kernel of the logarithmic
derivative on units is the group of units that are polynomials in $x^2$
and the dimension of the image follows by dividing orders. The kernel
of $z \mapsto F'z+Fz^{2}$ on this image consists of zero and $F'/F$:
since $F$ and $F'$ are units and the two possible roots have invertible
difference, lifting from the residue field is unique, and the nonzero
root is itself a logarithmic derivative. Taking square roots of
polynomials in $x^2$ identifies reduction modulo the $2a$-th power with
the restriction modulo the $a$-th power, and the Chinese remainder
theorem gives \eqref{eq:m11.1} simultaneously for all fixed $p$ under
consideration. When the list includes primes of $F$ not dividing $p$,
we use only the spanning assertion projected onto the good components.
The upper bound holds because every subset product is a unit at these
components.

\subsection{A supply of good polynomials}\label{sec:low-supply}

The lower bounds of Sections~\ref{sec:low-I} and~\ref{sec:low-T} rest
on the sum of $2^{-\nu(p)}$ over squarefree monic good $p$ of degree
$h$, for fixed $h$. For large $g$ its mean is at least a positive
absolute constant times $2^h/\sqrt{h+1}$, and the deterministic sum is
at most a constant times this quantity. The probability that $p$ is
good is the product of $(1-2^{-q})^{2}$ over its primes, since by
uniformity of residues modulo $p^{2}$ the value and the derivative are
independent. The normalized generating series therefore has factors
\[
 1+\frac{(1-2^{-q})^2}{2}(z/2)^q .
\]
Factoring out $(1-z)^{-1/2}$ leaves a product that converges absolutely
on a disk of radius greater than $1$ and is positive at $z=1$, because
the first-order terms cancel up to $O(2^{-2q})$. Convolution with the
normalized central binomial coefficients is asymptotic to that value
divided by $\sqrt{\pi h}$. The same proof with $(1-2^{-q})^2$ replaced
by $1$ gives the upper bound, and the finitely many small $h$ have
positive sums.

For each fixed $h$ we may also impose \eqref{eq:m11.1} for all these
$p$, and $V\le C_2$ for a sufficiently large absolute constant $C_{2}$.
The first condition fails with probability $o(1)$, and the second with
probability at most $2/C_2$ by the mean in Section~\ref{s:5} and its
conditional version for smooth infinity in even degree. The
deterministic upper bound controls the excluded equations, so the
restricted sum still has mean $\gg2^h/\sqrt{h+1}$.

\subsection{The lower bound for the logarithm directions}\label{sec:low-I}

To bound $\mathbb E\#I$ from below, we build special classes from good
polynomials, separate their first digits, and perturb the points. Take $h=d$ in odd degree and
the largest even $h\le d$ in even degree. Lift the smooth points of
each good $p$ of degree $h$ over their unramified fields, and add
$D_{d-h}$, where $D_0=0$, to obtain special classes.

We claim that in odd degree distinct $p$ give distinct residues of the
logarithm in $\Lambda _{0}/2S$, all nonzero when $g\ge2d$. If two are
equal, their difference is a special $T_{0}$ class. As the special
Picard group has exponent two, the sum of the two divisors represents
the same difference. By Section~\ref{s:4} the smaller branch part has
degree at most $2d$. Adding this branch divisor gives a section of a
multiple of infinity of degree at most $4d \le 2g$, and its normalized
polynomial must be a polynomial in $x = t^{2}$. Away from $F$, parity
of multiplicities forces the two squarefree polynomials to coincide.
Comparison with the empty divisor excludes zero in the same way.

In even degree the argument with $(h/2)\mathcal H$ works whenever the
difference belongs to the branch subgroup. Equivalently, with the ideal
$(U,y)$ and $w\le 2h$, a section with divisor equal to the sum of the
two smooth divisors must come from a base polynomial with poles bounded
by $(2h+w)\mathcal H/2$. Its order at each good point is even, so each
residue has multiplicity at most two. Keeping one representative of
each residue, maximizing $2^{-\nu(p)}$, loses at most a factor of two
in the weighted sum.

Now perturb the $y$-coordinates independently by twice integral
elements of their unramified fields. By the disk expansion of
Section~\ref{s:4}, including the even linear coefficient, the logarithm
changes modulo $4S$ by twice the traces of the tangent vectors, with
arbitrary residue coefficients, so \eqref{eq:m11.1} gives at least
$2^{h-\nu(p)}$ distinct values modulo $2\Lambda _{0}$. Passing to
$\Lambda /2\Lambda$ loses at most a factor $[\Lambda :\Lambda _{0}] \le
V$ and one zero class, and every remaining value contributes a
direction. Summing on the event of Section~\ref{sec:low-supply} proves
the lower bound for $I$ for all large $d$, since the zero class is
discarded once, after summing. For the finitely many smaller $d$ we use
$|I|\ge1$, which follows from the nonzero derivative at $\infty$ and
padding.

\subsection{The lower bound for the divided Kummer target}\label{sec:low-T}

We now bound $\mathbb E T$ from below. Let
$h=\lfloor d/2\rfloor$ in odd degree and the largest even $h\le d/2$ in
even degree, and assume first that $h\ge1$. For each prime $P$ of a good $p$ of degree $h$ we choose an unramified lift
$x_{0}$ of a root of $P$, and take the two roots $y$ of
\[
 y^2-sy-f(x_0)=0,\qquad s=2^j z,\qquad \bar z=\beta .
\]
For each root $y$ we solve $f(x) = y^{2}$ in the residue disk of
$x_{0}$. The trace over the unramified field of the sum of the two
points is an effective divisor of degree $2\deg P$, even when the two
points are conjugate, and adding $D_{d-2h}$ gives a divisor of degree
$d$. At $s = 0$ the hyperelliptic involution exchanges the two points.

We claim that for large $j$ their adjusted class lies in
$\mathcal U_{j}$, and that its normalized logarithm modulo $4S$ is the
sum of the traces of
\[
 z\,(1,x_0,\ldots,x_0^{g-1})/f'(x_0) .
\]
At $s = 0$ the two roots $y$ are distinct in characteristic zero, each
has derivative $dy/ds=1/2$, and the logarithm in the parameter $y$ has
derivative $x^i/f^\prime$, so the sum has the displayed first
derivative. For large $j$ the class tends to zero, so it lies in
$\mathcal U_{1}$, and the logarithm isomorphism of
Section~\ref{sec:fil} gives membership in $\mathcal U_{j}$. Only
finitely many lifts modulo $4$ are needed for a fixed equation and
cutoff, so one $j$ serves for all.

The first digit lies in $L_0$ by the smooth-point trace formula, as $h$
is even in even degree. By the parity argument of
Section~\ref{sec:low-I}, it has multiplicity at most two (one in odd
degree) as $p$ varies. Since the normalized logarithm belongs to
$\Lambda _{0}$ and the logarithm is injective on $\mathcal U_{j}$, the
class equals $2^{j}$ times some $Q$ in $\mathcal P$. Now vary $z$ and
$x_{0}$ independently modulo $4$, with their residues fixed. The second
digit tests values and first derivatives at the roots of $p$, and the
change of variables is triangular with nonzero diagonal because $\beta$
and $F'$ are units, so \eqref{eq:m11.1} gives at least
$2^{2h-\nu(p)}$ normalized logarithm classes modulo $2\Lambda _{0}$.

Because $j\ge1$, each class gives all $T_{0}$-translates of $Q$ modulo
$2\mathcal P$. Here we use that $T_0$ injects into
$\mathcal P/2\mathcal P$, as $2\mathcal P\subseteq\mathcal U_1$ is
torsion free. Passing from $\mathcal P/2\mathcal P$ to $J(K)/2J(K)$
loses at most a factor $V$, by the doubling map on the quotient. Since
$|J(K)[2]| \le Vr$, after cancelling $r$ the normalized count loses at
most a factor $V^{2}$. Summing as in Section~\ref{sec:low-I}, again
keeping for each first digit the representative maximizing
$2^{-\nu(p)}$, proves the lower bound. Rounding $h$ down affects only the implied absolute constant. For $h=0$ we use $T\ge1$.

\section{Disk estimates for individual curves}\label{sec:5}

In this section and in Section~\ref{sec:9} we bound the number of
logarithm directions of a single curve, with no hypothesis on its
reduction at $2$. Of these results only Lemma~\ref{lemma:11} is used
for Theorem~\ref{thm:main}, in Section~\ref{s:4}.

\begin{theorem}\label{thm:disks}
There is an absolute constant $C$ such that for every separable
equation of odd or even degree and every $1\le d\le g$,
\[
 |I|\le\min\{2^g-1,[C(1+D/d)(d+M+2)]^d\}.
\]
Put $L(u)=0.087u+0.5964u^2$. If $4d\le g$, then
\[
\begin{split}
 |I|\le 2i_\Lambda\min\Big\{&
 310000^d\inf_{0<\theta\le1}\theta^{-d}e^{\theta(1+D/7)},\
 C\min_{(B,\beta)\in\mathcal P_0}B^d2^{\beta D},\\
 & C\inf_{B\ge372} B^d\exp(L(372/B)D)\Big\},\\
 \mathcal P_0=\{&(372,0.986),(310,2.387),(287,4.421),
                    (730,0.1586),(990,0.0907)\}.
\end{split}
\]
\end{theorem}

By Theorem~\ref{thm:volume}, the first estimate is polynomial in the
discriminant valuation for fixed $d$. We prove it here by expanding the logarithm on
small disks, covering the divisors by few configurations of disks, and
counting the reductions of a polynomial approximation on each.
Section~\ref{sec:9} proves the others.

\subsection{Coordinates on a disk}\label{sec:disk-coords}
We fix charts and expand the logarithm on balls of large margin. Write $S=R^g$, choose $A\in\GL_g(K)$ with
$A\Lambda=S$, and use the maximum norm. In odd and even degree
$2S\subseteq\Lambda$, by Sections~\ref{sec:fil}, \ref{sec:double}
and~\ref{sec:square}.

The charts are $(X,Y)=(x,y)$ for $|x|\le1$ and $(X,Y)=(1/x,y/x^{g+1})$
otherwise, including infinity. On each we write $Y^2=F(X)$ over
$K$ and take the vector of differentials $\varsigma\Xi(X)dX/(2Y)$,
where $\Xi=(1,X,\ldots,X^{g-1})^t$ and $\varsigma=1$ on the first
chart, while on the second the order is reversed and $\varsigma=-1$. The
only possible root of $F$ on the second chart is $X=0$, which occurs in odd
degree.
We use the centered logarithm $\lambda(Q)=\tfrac12\log[Q-\iota Q]$,
so opposite sheets have opposite logarithms. In every sum for
$X_d(K)$ we include the fixed correction $-\varepsilon_d\lambda(\pin)$,
where $\varepsilon_d=d\bmod2$; it cancels in every difference below.

For $[F:K]=q$ let $G_F=\Gal(\bar K/F)$, and let
$N(j,q)$ be the number of embedded extensions of $F$ of relative degree $j$.
Krasner's formula \cite[(1.1)--(1.2)]{HK} gives
\begin{equation}
N(j,q)=\sum_{l\mid j} l\sum_{i=0}^{v_2(l)}2^i(B_i-B_{i-1}),\qquad B_{-1}=0,\qquad B_i=2^{qj(1-2^{-i})}. \label{eq:T1}
\end{equation}
In particular $N(1,q)=1$, $N(2,q)=4\cdot2^q-1$, and telescoping with
$2^i\le l\le j$ gives $N(j,q)\le j^3 2^{(j-1)q}$. In a field of
absolute degree $r$ the count of classes from integer depth $j$ to
depth $j+b$ is $2^{rb}$, by the rank of its integer ring over
$\Z_2$. Let $N(j,q;e)$ be the summand of ramification
index $e$, and write $B(a,m)=\{X:v(X-a)\ge m\}$ for a ball of positive
integer depth $m$. Centers of balls come from the following lemma.

\begin{lemma}\label{lemma:1}
A $G_F$-stable ball of depth $m$ has an $F$-point in its enlargement
to depth $m-1$.
\end{lemma}
\begin{proof}
Apply the optimal Ax--Sen--Tate estimate
\cite[Th\'eor\`eme 1.7]{LeB} to the center, with $p=2$, first with
any threshold strictly below $m$, and pass to the limit by compactness.
\end{proof}

The \emph{margin} of $B(a,m)$ is at least $s$ if $m\ge s$ and
$v(a-\alpha)\le m-s$ for every root $\alpha$ of $F$, except that for a
\emph{branch ball}, whose center $a$ is a root of $F$, we omit
$\alpha=a$. A nonbranch ball with these inequalities is
\emph{ordinary}.

\begin{lemma}\label{lemma:11}
On a ball $B(a,m)$ of margin $s\ge3$ put $r=2^m$, let $e=1$ if the ball is ordinary
and $e=2$ if it is a branch ball, and set
\[
G=F/(X-a)^{e-1},\quad b^2=r^{e-1}G(a),\quad q(Z)=G(a+rZ)/G(a),\quad \eta=q^{-1/2},\quad c=\varsigma er/(2b).
\]

For a fixed square root $b$, the parametrization
\[
X=a+rT^e,\qquad Y=bT^{e-1}q(T^e)^{1/2},\qquad |T|\le1
\]
covers, over $\bar K$, one ordinary sheet ($-b$ gives the other) or the whole
inverse image of a branch ball. Square roots of power series are taken with constant term one.
Writing $P(T)=(X,Y)$ and $\ell(T)=\lambda(P(T))$ gives
\begin{equation}
\ell(T)=\ell(0)+c\sum_{k\ge0} B_k\frac{T^{ek+1}}{ek+1},\qquad
 B_k=[Z^k]\eta(Z)\Xi(a+rZ),\qquad
 \|B_k\|,\ |[Z^k]\eta|\le2^{-(s-2)k}. \label{eq:4}
\end{equation}
For $k\ge1$ the stronger bound $|[Z^k]q^{\pm1/2}|\le2^{-(s-2)k-1}$ holds. The opposite
ordinary sheet has logarithm $-\ell(T)$.
\end{lemma}
\begin{proof}
Each factor of $q$ is $1+uZ$ with $|u|\le2^{-s}$, including the reciprocal unit factors
$1-\alpha X$, as $|\alpha|\le1$. For exponent $\pm1/2$ the binomial coefficient of
index $k\ge1$ has valuation at least $-k-v_2(k!)\ge-2k+1$, so the stronger estimate
holds factor by factor, hence for the product. The coefficients of
$\Xi(a+rZ)$ in degree $k$ have norm at most $|r|^k$, which gives the bound in
\eqref{eq:4}. To invert the parametrization for $e=2$, take
$T=Y/(b\sqrt{q((X-a)/r)})$, which has the required square and norm, and for $e=1$ use
$T=(X-a)/r$ and the two signs. The involution handles the opposite sheet.

For the logarithm on the whole disk, pass to a finite extension containing the
data and elements $\gamma,\beta$ of valuations $1/8,3/2$. Set $U=\gamma T$ and
$1+\beta W=\sqrt{q(T^e)}$. Then
$W+(\beta/2)W^2=(q((U/\gamma)^e)-1)/(2\beta)$.
The right side is integral, since its coefficient in degree $ek$, $k\ge1$, has
valuation at least $3k-ek/8-5/2\ge0$. The left side has derivative one in
$W$ at the origin, so this model is smooth there with formal parameter $U$. By the
square-root coefficient bound every stated parameter has $v(U)>0$, $v(W)>0$, so its
point lies in the residue disk of the origin even at $|T|=1$. On the generic fiber the
substitutions give the map to $C$, hence to its Jacobian with the
center subtracted. By the existence and mapping property of N\'{e}ron models of
abelian varieties over local fields \cite[\S\S~1.2 and 1.4, Theorem 3]{BLR}, such
a map from the generic fiber of a smooth scheme over the valuation ring extends
uniquely to the scheme. We apply this over the valuation ring of the extension, on
the smooth neighborhood of the origin. The image of the residue disk lies in the formal
group, where the formal logarithm converges, because the coefficients of the invariant
differentials are bounded and integrating the term of degree $k$ multiplies its norm
by at most $|1/k|$.

The resulting homomorphism agrees with the abelian logarithm near zero, and hence on the
formal group, because a sufficiently small open subgroup has finite index. In
both charts, the pulled-back vector of invariant differentials is
$\varsigma\Xi(a+rT^e)dX/(2Y)=c\eta(T^e)\Xi(a+rT^e)dT$. Integrating term by term, with
constant term $\ell(0)$ at the center, gives \eqref{eq:4}, also after finite extension.
\end{proof}

\subsection{A cover for polynomial approximation}\label{sec:cover}
We cover the rational divisors of degree $d$ by disks refining a
partition adapted to the roots of $F$, and count the choices orbit by
orbit with the following bound for multisets.

\begin{lemma}\label{lemma:12}
Let $c\ge1$, $D\ge0$ and $h\ge1$. If there are at most $(1+D)c^q$ objects of each
positive integer weight $q$, the number of multisets of total weight at most $h$ is at most
\begin{equation}
[C_5 c(1+D/h)]^h . \label{eq:3}
\end{equation}
\end{lemma}
\begin{proof}
Evaluate the product of geometric series at $t=h/(2c(h+D+1))$. Its logarithm is at most
\[
2(1+D)\sum_{q\ge1}(ct)^q\le4(1+D)ct\le2h,
\]
since $-\log(1-z)\le2z$ for $0\le z\le1/2$. Multiply by $t^{-h}$ and use $h+D+1\le2(h+D)$.
\end{proof}

\begin{lemma}\label{lemma:13}
Both charts admit a Galois-invariant partition into balls of margin $16$. Each
degree-$q$ extension $L/K$ meets at most $(D+1)C_4^q$ partition balls. Each
partition ball $B(x,m)$ of depth $m>33$ can be associated to a pair $(\alpha,m)$ among at
most $2D$ possibilities such that $v(x-\alpha)>m-17$.
\end{lemma}
\begin{proof}
For each root $\alpha$ on the first chart set $h_\alpha=\max_{\beta\ne\alpha}
v(\alpha-\beta)$, the maximum over the other roots $\beta$. Summing the pair valuations gives
$\sum h_\alpha\le D$, since $D=2\sum_{\alpha<\beta}v(\alpha-\beta)$ for any ordering of the
roots. On the second chart we put $h_0=0$.

Refine from depth one in each chart, stopping
on ordinary balls of margin $16$ and on balls containing a root $\alpha$ at depth
$m\ge16+\lceil h_\alpha\rceil$, recentered there; every other ball is divided into
balls of depth $m+1$. If a ball at depth $m\ge17$ is reached, its parent failed the
ordinary test, so for each $x$ in the ball some root satisfies $v(x-\alpha)>m-17$. If
$m-17\ge16+\lceil h_\alpha\rceil$, the ancestor at the latter depth would have stopped.
Hence $m\le32+\lceil h_\alpha\rceil$, which also proves termination. For $m>33$ there
are at most $\sum_\alpha\max(0,\lceil h_\alpha\rceil-1)\le D$ such pairs. At depths
through $33$ there are at most $2\sum_{m=1}^{33}2^{mq}$ balls meeting $L$, since
$|\mathcal O_L/2^m|=2^{mq}$. For a fixed deeper pair the possible $L$-centers differ
by elements of $2^{m-17}\mathcal O_L$, giving at most $2^{17q}$ balls.
\end{proof}

A \emph{configuration} consists of occupied geometric base balls, an occupancy for each,
and the signs of the ordinary sheets. Below, $r_i=2^{m_i}$, so
the radii are $|r_i|=2^{-m_i}$. The parameter domain of a configuration may be larger than the set of
tuples giving rational divisors.

\begin{lemma}\label{lemma:14}
All rational degree-$d$ effective divisors are covered by at most
\begin{equation}
[C_8(1+D/d)]^d \label{eq:6}
\end{equation}
configurations with the following data. There are Galois-equivariant base centers
$a_i$ and radii $|r_i|=2^{-m_i}$ in the two charts with margin $s=12$. The positive
occupancies $p_i$ are Galois-invariant and sum to $d$. For $i\ne j$ put
$d_{ij}=|a_i-a_j|$ if the two centers lie in the same chart and $d_{ij}=1$ otherwise. Then
\begin{equation}
\max(|r_i|,|r_j|)\le 2^{-s}d_{ij}. \label{eq:7}
\end{equation}
We take $p_i$ parameters in \eqref{eq:4}, with specified signs for the ordinary
sheets and all ordinary parameters of norm at most $1/4$. Branch parameters may range
over the unit ball. Within each configuration the covered points may all be
evaluated over one finite extension.
\end{lemma}
\begin{proof}
We build a forest of balls along the points of a divisor, check \eqref{eq:7} at its
leaves, and count the forests by Galois orbits of nodes.

Mark the $d$ base coordinates with multiplicities, take their occupied initial
balls from Lemma~\ref{lemma:13}, and add as an auxiliary mark the root in each
occupied branch ball. The marked multiset is Galois-invariant. At each node of depth
$m$, partition the marks among its children, the occupied subballs of depth $m+16$. If only one child
occurs, it is terminal; otherwise each child is processed again. Since a split
decreases the number of marks along each path, there are at most $2d$ leaves, at
most $2d$ branching nodes (the sum of outdegrees minus one over branching nodes is
leaves minus roots), and at most $2d$ unary nodes, as each has a distinct leaf child.
The forest is Galois-invariant.

For each terminal node of depth $l$, pass to its enlargement of depth $l-2$, use
the further enlargement of depth $m_i=l-4$ as working ball, and discard leaves containing only auxiliary marks. For
\eqref{eq:7}, distinct initial balls are disjoint, so in one
chart the difference of their marks has valuation less than the smaller initial depth,
while two marks separated in a split at child depth $m$ have difference of valuation
less than $m$. In either case each relevant terminal node has gained at least one
further step of $16$ after separation, because the children of a split are reprocessed, so \eqref{eq:7} holds even after the depths decrease by four. The same reasoning separates any
auxiliary mark split off, and the initial margin separates every other root. Recenter at a root if there is one. For ordinary leaves a center chosen in the
depth $l-2$ ball gives $|T|\le1/4$. Mixed-chart distances satisfy \eqref{eq:7} by
the depths alone.

We encode the forest orbit by orbit. Before discarding, choose for each orbit of nodes of
size $q$ a representative $B(x,l)$ containing a mark $x$. The fixed field $L$
of its setwise stabilizer has degree $q$, since this open subgroup contains the
stabilizer of $x$. All $L$-conjugates of $x$ are in the ball, so by
Lemma~\ref{lemma:1} the enlarged ball of depth $l-2$ has a center $y\in L$. We
record $L$ and the class of $y$ modulo $2^{l-2}\mathcal O_L$, with the depth and the
chart. The $q$ conjugates recover the multiset of enlarged node balls, even if
they coincide for internal nodes. At the terminal level the enlarged balls are
disjoint, so their stabilizers are unchanged. For equivariant centers, fix an
$L$-lift for a representative of each enlarged terminal orbit and take
conjugates, using the unique root on branch balls. These choices may be fixed
from the enlarged balls alone, since the stabilizer field is then determined and a
lift exists. The root, when present, belongs even to the original node, because the
initial branch root was marked and separated if not retained with that leaf.

For an initial orbit of size $q$ the number of records is at most $(1+D)C_9^q$, because
there are at most $q^32^q\le16^q$ fields by \eqref{eq:T1}. At depths through $33$ we
count all classes, and for greater depths Lemma~\ref{lemma:13} supplies at most $2D$ pairs
with $v(y-\alpha)>l-17$, hence at most $2^{17q}$ classes per pair for each field.
As initial orbit sizes sum to at most $d$, \eqref{eq:3} gives the desired factor for
their multiset.

Each noninitial orbit has a unique parent orbit. Fix a representative enlarged parent
ball, of depth $l-2$, from its recorded multiset. Conjugating the child
representative, we may assume that its parent enlarges to that particular ball, since
the parents of the orbit exhaust the parent orbit. The enlarged ball of the child lies
in it at depth $l+16-2$. For each degree-$q$ child field, the possible child
centers in the parent ball, if any, differ by elements of $2^{l-2}\mathcal O_L$,
giving at most $2^{16q}$ choices, hence at most $C_{10}^q$ choices for each
child record, independently of the number of parent conjugates. Recovering the leaf
list requires no incidences among individual enlarged nodes.

The encoding lists the multiset of initial records in a fixed order, the shape of
the orbit forest with this root order and any child orders, and the orbit size of
each nonroot in traversal order. The number of ordered forest shapes with at most $6d$
nodes is at most $C_{11}^d$, by balanced parentheses with a dummy root. Compositions
give at most $2^{6d}$ choices of ordered positive sizes of total at most $6d$. The
product of the numbers of choices for child records is at most $C_{10}^{6d}$, since
the orbit sizes sum to the actual number of nodes. The ordered forest specifies the
subtree at each occurrence of a repeated root record.

We then specify the occupancies, including zero for discarded leaves, in a fixed
ordering of at most $2d$ geometric leaves, by one of at most $2^{3d}$ weak
compositions of $d$. We fix a square root in \eqref{eq:4} at each center and give at
most $d$ signs. Ordering parameters within a leaf does not affect sums. These
estimates give \eqref{eq:6}.

Each point of a rational divisor is defined over a field of degree at most $d$, so
the compositum of all such fields is finite by \eqref{eq:T1}. Adjoin the finitely
many centers and square roots $b$. The inverse parametrizations in the proof of
Lemma~\ref{lemma:11} converge over this extension, and we use the common field for compactness.
\end{proof}

\subsection{Paired differences and projection}\label{sec:6}
By comparing the logarithms of two divisors in a configuration, we
approximate a projection of the logarithm by a polynomial with
relative error less than one. Throughout we use
\begin{equation}
2S\subseteq\Lambda\subseteq 2^{-M}S,\qquad \|A\|\le2,\quad \|A^{-1}\|\le2^M.\label{eq:5}
\end{equation}

Fix a configuration and a finite extension $E/K$ as in Lemma~\ref{lemma:14}, and write
$z=(T_{ih})_{i,1\le h\le p_i}$ on the compact product of the indicated parameter balls
over $E$. Let $\Phi(z)=-\varepsilon_d\lambda(\pin)+\sum_{i,h}\sigma_{ih}\ell_i(T_{ih})$,
with $\sigma_{ih}=\pm1$ for the ordinary sheet and $+1$ on branch balls. For two
tuples $z,z'$ set
\[
U_{ik}=\sum_h\sigma_{ih}\frac{T_{ih}^{e_i k+1}-(T'_{ih})^{e_i k+1}}{e_i k+1},\qquad
 L_i=\max_{0\le k<p_i}|U_{ik}|.
\]
By the next lemma the denominators cause no loss.

\begin{lemma}\label{lemma:15}
For all $k\ge0$, $|U_{ik}|\le L_i$, including when $L_i=0$.
\end{lemma}
\begin{proof}
Suppress $i$ and put $p=p_i$. We use formal power series in $t$ with the
supremum norm on coefficients; each series below has finitely
many contributions in each degree, and the entries may repeat. In the ordinary case, list the $p$
positive entries of the signed difference as $x_h$ and the $p$ negative ones as $y_h$,
and set $P=\prod(1-x_ht)$, $Q=\prod(1-y_ht)$. Then
\[
-\sum_{k\ge0}U_k t^{k+1}=\log(P/Q)=\log(1+H/Q),\qquad H=P-Q.
\]
Here $H$ has degree at most $p$, zero constant term and norm $b\le1/4$ by the
parameter restriction. As $Q^{-1}$ has integral coefficients and constant term one,
$H/Q$ has coefficients bounded by $b$, and if $b>0$ it first attains
$b$ at the same index as $H$. The terms of order $j\ge2$ in the formal logarithm
have norm at most $jb^j<b$ when $b>0$. This proves the assertion, which is trivial if
$H=0$.

In the branch case let $x_h$ list the $2p$ entries $T_h,-T'_h$, and put
$P=\prod_{h=1}^{2p}(1-x_ht)$, $Q=P(-t)$ and $H=(P-Q)/2$, an integral odd polynomial
of degree at most $2p-1$. Since the exponents are odd,
\[
-\sum_{k\ge0}U_k t^{2k+1}=\tfrac12\log(P/Q)=\sum_{j\ge1}(-1)^{j+1}\frac{2^{j-1}}{j}(H/Q)^j.
\]
All scalar coefficients on the right are integral, since $v_2(j)\le j-1$. If $H\ne0$,
let $b\le1$ be its norm and $a$ the least index attaining it. Again $H/Q$ first
attains $b$ at $a$. All terms have norm at most $b$, and for $j\ge2$ the terms of
degree $a$ have strictly smaller norm, since each contributing factor has positive
index less than $a$. Thus the left side attains $b$ at the odd index $a\le2p-1$. If
$H=0$ it vanishes.
\end{proof}

We pair these sums with forms adapted to the centers. Put $v_i(Z)=(a_i+r_iZ,1)$ on
the first chart and $(1,a_i+r_iZ)$ on the other. In homogeneous variables $(U,V)$ put
$(\mathcal L_i,\mathcal H_i)=(U-a_iV,V)$ or $(V-a_iU,U)$ respectively. Thus
$\mathcal L_i(v_i)=r_i Z$, $\mathcal H_i(v_i)=1$ and $|\mathcal
L_j(v_i(0))|=d_{ij}$ for $j\ne i$, since mixed-chart constant terms are units.
Identify forms of degree $g-1$ with coefficient rows in the order $U^jV^{g-1-j}$, and
define
\[
w_i=|r_i|^{p_i}\prod_{j\ne i}d_{ij}^{p_j},\qquad \mathcal R=\max_i w_i|c_i|L_i,\qquad W=\prod_i\mathcal L_i^{p_i}.
\]
By equivariance $W$ has coefficients in $\Z_2$, and it has norm one because each factor
reduces to a nonzero linear form and the residue polynomial ring is a domain. For
$d<g$ let $H$ be the $(g-d)\times g$ matrix with rows the forms $W U^jV^{g-1-d-j}$,
$0\le j<g-d$.

\begin{lemma}\label{lemma:16}
For $d\le g$, $\|\Phi(z)-\Phi(z')\|\ge \mathcal R$. For $d<g$ let $\Phi_N$ be the
truncation of $\Phi$ that keeps the constants and the terms $k<N$ in \eqref{eq:4}. For every $N\ge d$,
\begin{equation}
\|H((\Phi-\Phi_N)(z)-(\Phi-\Phi_N)(z'))\|\le 2^{-10(N-d)} \mathcal R. \label{eq:8}
\end{equation}
\end{lemma}
\begin{proof}
For a form $P$ let $A_{jl}(P)=[Z^l]\eta_j(Z)P(v_j(Z))$. By \eqref{eq:4}, the pairing
of $P$ with the difference of sums equals $\sum_j c_j\sum_l A_{jl}(P)U_{jl}$. The lower
bound is trivial when $\mathcal R=0$. Otherwise choose $i$ attaining $\mathcal R$ and $k<p_i$ attaining
$L_i$, and take the integral test row
\[
P=\mathcal L_i^k\prod_{j\ne i}\mathcal L_j^{p_j}\mathcal H_i^{g-1-k-\sum_{j\ne i}p_j} .
\]
The exponent is nonnegative since $k+\sum_{j\ne i}p_j\le d-1$. At $i$ all coefficients
below $k$ vanish and
\[
|A_{ik}|=w_i|r_i|^{k-p_i},\qquad |A_{i,k+b}|\le |A_{ik}|2^{-10b}\quad(b\ge1).
\]
Indeed, by \eqref{eq:7} each other linear factor, divided by its constant, has linear
coefficient of norm at most $2^{-12}$; multiply by the estimate for
$\eta_i$. At $j\ne i$ the coefficients below $p_j$ vanish and
\[
|A_{j,p_j+b}|\le w_jd_{ij}^{k-p_i}2^{-10b}\qquad(b\ge0).
\]
Here we extract $(r_jZ)^{p_j}$, normalize the other $\mathcal L$ factors as before,
and use that $\mathcal H_i(v_j)$ has constant of norm at most one and linear
coefficient of norm at most $2^{-12}$, without dividing by its constant. By
Lemma~\ref{lemma:15} the $(i,k)$ term has norm $\mathcal R|r_i|^{k-p_i}$, dominates the
later terms at $i$, and dominates all terms at $j\ne i$, since their ratio is at most
$(|r_i|/d_{ij})^{p_i-k}<1$. An integral row cannot increase the norm, which proves the
lower bound.

For any row of $H$ the same calculation at every $i$ gives vanishing below $p_i$ and
$|A_{i,p_i+b}|\le w_i2^{-10b}$, since the extra monomial has integral constant and
coefficients of order $b$ bounded by $|r_i|^b$. As $k\ge N$ implies $k-p_i\ge N-d$,
Lemma~\ref{lemma:15} bounds every omitted term by $\mathcal R 2^{-10(N-d)}$, which
proves \eqref{eq:8}.
\end{proof}

\begin{lemma}\label{lemma:17}
For $d<g$ there exist a matrix $\mathcal S\in\GL_g(\Z_2)$ and a vector $Q$ of
$g-d$ polynomials over $E$ in $d$ variables, of total degree at most $2(d+M+2)$, such
that for $\Phi(z)\ne0$,
\begin{equation}
\|\pi \mathcal S A\Phi(z)-Q(z)\|<\|\mathcal S A\Phi(z)\|, \label{eq:9}
\end{equation}
where $\pi$ is the projection onto the first $g-d$ coordinates.
\end{lemma}
\begin{proof}
The rows of $H$ are independent modulo $2$, since multiplication by the reduction of
$W$ is injective, so a unit minor yields an integral right inverse $J_0$. The row space
of $H A^{-1}$ over $K$ meets $\Z_2^g$ in a saturated direct summand of rank $g-d$, by
the Smith normal form over a discrete valuation ring. Take a basis of it as the first
rows of $\mathcal S$ and extend to an integral basis. Then $\pi \mathcal S A=T H$ with
$T=\pi \mathcal S A J_0$ of norm at most $2$ by \eqref{eq:5}.

Choose $z_0$ minimizing $\|\mathcal S A\Phi\|$ on the compact product. As $\mathcal
S$ is an isometry, Lemma~\ref{lemma:16} and \eqref{eq:5} give for the pair $z,z_0$
\[
\mathcal R\le\|\Phi(z)-\Phi(z_0)\|\le 2^M\|\mathcal S A\Phi(z)\|.
\]
Take $N=d+M+2$ and $Q(z)=T H(\Phi_N(z)+(\Phi-\Phi_N)(z_0))$. By \eqref{eq:8} the error
is bounded by $2^{1+M-10(N-d)}\|\mathcal S A\Phi(z)\|$, as required, and the degree is
at most $2N$. This estimate does not require the quotient to have a nonzero direction.
\end{proof}

\subsection{Counting reductions}\label{sec:6.1}
Counting the reductions of the values of the polynomials in
Lemma~\ref{lemma:17} proves the polynomial bound of Theorem~\ref{thm:disks}.

\begin{lemma}\label{lemma:18}
Let $E/\Q_2$ be a finite extension, and consider a vector of polynomials over $E$ in
$d$ variables, of total degree at most $m\ge1$. The projective reductions of its
nonzero values include at most $(2^{d+1}-1)m^d$ points over $\F_2$, even when it is
evaluated on an arbitrary subset of $E^d$.
\end{lemma}
\begin{proof}
Suppose that the vector is not identically zero, and let $Y$ be the projective
closure of its image, of dimension $k\le d$. We first show $\deg Y\le m^k$. Over
$\bar E$ restrict to a $k$-plane on which the map is still dominant: $k$
algebraically independent coordinate ratios have a nonzero Jacobian minor in
characteristic zero, and we fix the other coordinates at a point where the minor and
denominators are nonzero. Substitution embeds the degree-$t$ graded piece of the
homogeneous coordinate ring of $Y$ into the polynomials of degree at most $mt$ on the
plane, and comparing leading
terms of Hilbert polynomials gives the claim.

In the homogeneous coordinate ring of the closure of $Y$ over $\mathcal O_E$ every
graded piece is torsion free, hence free, so the special fiber has the Hilbert
polynomial of $Y$. It is pure of
dimension $k$ on its support by the principal ideal theorem and the dimension formula
over a discrete valuation ring \cite[Tags 02IJ, 00NM]{Stacks}. The sum of the degrees
of its geometric components is at most $m^k$ by additivity with multiplicities
\cite[I, \S7]{Hartshorne}. Every projective reduction lies on this fiber. By
\cite[Theorem~2.1]{LR}, the number of its $\F_2$-points is at most
$(2^{k+1}-1)m^k$, even for components defined over a larger field.
\end{proof}

\begin{proposition}\label{proposition:19}
The polynomial bound of Theorem~\ref{thm:disks} holds for $1\le d\le g$.
\end{proposition}
\begin{proof}
If $d=g$ we use $2^g-1$ alone, enlarging the absolute constant if necessary.
Otherwise we argue per configuration. For a rational divisor with nonzero
sum, $\mathcal S A\Phi$ is a nonzero $K$-vector; scale it by a power of $2$ to norm one. By
\eqref{eq:9} the same scaling of $Q$ has integral coordinates, and its reduction is
the reduction of the first $g-d$ coordinates of the normalized vector. A nonzero
reduction has its projective class counted by Lemma~\ref{lemma:18}, and
each point of $\PP^{g-d-1}(\F_2)$ has a unique nonzero representative in
$\F_2^{g-d}$. Including the zero reduction, each choice of the first $g-d$
coordinates modulo $2$ has at most $2^d$ completions. Since $\mathcal S$ acts invertibly on
reductions, each configuration contributes at most
\[
2^d\big(1+(2^{d+1}-1)[2(d+M+2)]^d\big).
\]
Multiplying by \eqref{eq:6} and using also the bound $2^g-1$ proves the proposition.
\end{proof}
\section{An exponential bound with the lattice index}\label{sec:9}

This section proves the bounds of Theorem~\ref{thm:disks} involving the
lattice index $i_\Lambda$, all from one partition and with smaller margins than in
Section~\ref{sec:5}. We bound $|I|$ in terms of $i_\Lambda$ and the total weight of
configurations of balls, and this weight by a tree recursion.

\subsection{Combinations of three values}\label{sec:9-three}
The next lemma is the source of the factor $i_\Lambda$ in \eqref{eq:Wbound}.
\begin{lemma}\label{lemma:22}
Put $S=R^g$ and let $\Lambda\subset K^g$ be a full lattice containing $2S$. Let
$Z\subseteq\Lambda$, and suppose that the images in $S/2S$ of all integral zero-sum linear
combinations of three elements of $Z$ lie in a common subspace $L\subseteq S/2S$ of
dimension at most $\nu$, where the coefficients lie in $K$ and sum to zero, and a
combination is integral if it lies in $S$. Then the number of primitive directions in
$\Lambda/2\Lambda$ attained by $Z\setminus\{0\}$ is at most $2[\Lambda:\Lambda\cap
S]2^\nu$.
\end{lemma}
\begin{proof}
Assume that some direction is attained, take one nonzero witness for
each of the finitely many attained directions, and call the integer $j_x$ with
$2^{-j_x}x\in\Lambda\setminus2\Lambda$ the \emph{level} of a witness $x$. Fix a witness
$x_*$ of maximum level. To each witness of this level (the first group) we attach
$2^{-j_x}x$, and to each other witness (the second group)
$2^{-j_x}(x-x_*)$, which is congruent to $2^{-j_x}x$ modulo $2\Lambda$ because
$2^{-j_x}x_*$ lies in $2\Lambda$ whenever $j_x<j_{x_*}$. The
difference of two vectors of the first group is a two-term combination, by the common scaling. In the
second group, the difference of $2^{-j_x}(x-x_*)$ and $2^{-j_y}(y-x_*)$ has
coefficients $2^{-j_x}$, $-2^{-j_y}$ and $2^{-j_y}-2^{-j_x}$ on $x$, $y$ and $x_*$.
So every difference within one group, and every scalar multiple of it, is
a zero-sum combination of at most three elements of $Z$.

To count one group, put $U=\Lambda\cap S$. Within a
coset of $U$ the differences have images in $S/2S$ lying in $L\cap(U/2S)$, so the
vectors fall into at most $2^{\dim(L\cap(U/2S))}$ classes modulo $2S$. Within such a
class the halves of differences have images in $L$ and
$2S/2U\simeq(S/2S)/(U/2S)$, so there are at most $2^{\dim
L-\dim(L\cap(U/2S))}$ possibilities modulo $2U$. Multiplying over the cosets of $U$ and
the two groups, and passing to the coarser modulus $2\Lambda$, proves the bound.
\end{proof}

\subsection{Weighted jets of the logarithm}\label{sec:9-jets}
The next lemma verifies the hypothesis of Lemma~\ref{lemma:22} for sums of
logarithms over configurations of disks.
\begin{lemma}\label{lemma:24}
Consider finitely many geometric chart balls, ordinary or branch, of integer depths
$m_i\ge3$ and margin at least three, meaning that on an ordinary ball every chart
root has distance valuation at most $m_i-3$ from the center $a_i$, and on a
branch ball the center is a root and the same holds for all other roots. Set
$r_i=2^{m_i}$, put $h_i=2$ for ordinary and $h_i=1$ for branch balls, and let
$d_{ij}=|a_i-a_j|$ if the two balls lie in one chart and $d_{ij}=1$ otherwise. Assume that
\[
h_i|r_i|<d_{ij}\quad(i\ne j).
\]

Given positive occupations $p_i$ summing to $d$, fix signs for the sheets of the
ordinary balls, and take all signs positive on branch balls. Let $\Phi$ be the product disk map summing the corresponding signed primitives of Lemma~\ref{lemma:11} over a finite
extension $E/K$ containing the data. Set
\[
n(p)=\begin{cases}2&p=1,\\5&p=2,\\4p-4&p\ge3,\end{cases}\qquad
n_i=\begin{cases}n(p_i)&\text{ordinary},\\3p_i&\text{branch},\end{cases}\qquad \nu=\sum_i n_i.
\]

If $4d\le g$, then the images in $S/2S$ of all $\Delta=\sum_{b=1}^3
u_b\Phi(z_b)\in S$ with $z_b\in\mathcal O_E^d$, $u_b\in K$ and $\sum_bu_b=0$ lie in a
common subspace of $S/2S$ of dimension at most $\nu$.
\end{lemma}
\begin{proof}
We bound the moments of $\Delta$ on each ball, then its pairings with suitable rows,
and finally test $\Delta$ against one row.

Write $e_i=1$ on ordinary and $e_i=2$ on branch balls. For the parameters $t_{ia,b}$
and signs $\sigma_{ia}$, put
\[
S_{ik}=\sum_{a,b}u_b\sigma_{ia}t_{ia,b}^{e_i k+1},\quad T_{ik}=S_{ik}/(e_i k+1),\quad M_i=\sup_{k\ge0}h_i^{-k}|T_{ik}|.
\]
We claim that $M_i$ is attained at some $k<n_i$. The sums $S_{ik}$ satisfy the monic
integral recurrence with roots $t_{ia,b}^{e_i}$, so all $|S_{ik}|$ are bounded by their
maximum for $0\le k<l_i$, where
$l_i=3p_i$ on branch and $l_i=3p_i-1$ on ordinary balls, on which the recurrence
starts with the additional zero $S_{i,-1}=\sum_{a,b}u_b\sigma_{ia}=0$. On branch balls
the odd denominators then give the maximum for $k<n_i$. On an ordinary
ball, with $p=p_i$, the maximum of $|S_{ik}|$ over $k<l_i$ is at most $2^{3p-2}$ times the
maximum there of $2^{-k}|T_{ik}|$. The resulting relative bound is $2^{-p}$ at
$k=4p-2$, at most $(k+1)2^{3p-2-k}\le p/2^{p-1}\le1$ for $k\ge4p-1$, and
$2^{2-p}$ at $k=4p-3$ with $p\ge2$ (as $4p-2$ has valuation one) and at
$k=4p-4$ with $p\ge3$ (as the denominator is odd). This proves the claim.

On the finite chart we use $w_i(Z)=(a_i+r_i Z,1)$ and the linear forms $L_i=U-a_iV$,
$H_i=V$; on the reciprocal chart, $w_i(Z)=(1,a_i+r_i Z)$ and $L_i=V-a_iU$,
$H_i=U$. Let $c_i$ and $\eta_i$ be the nonzero scalar and the inverse
square-root series of Lemma~\ref{lemma:11}, where $\eta_i$ has constant term one
and $|[Z^s]\eta_i|\le2^{-s-1}$ for $s>0$. The constants cancel, so the
pairing with a homogeneous row $P$ of degree $g-1$ is
\[
P\cdot\Delta=\sum_i c_i\sum_{k\ge0}[Z^k](\eta_i P(w_i(Z)))\,T_{ik}.
\]
Set $\Pi=\prod_i L_i^{n_i}$, $w_i^*=|r_i|^{n_i}\prod_{j\ne i}d_{ij}^{n_j}$ and
$\mathcal T=\max_i w_i^* |c_i| h_i^{n_i}M_i$. For $P=\Pi Q$ with $Q$
integral, the local coefficients at $i$ vanish below $n_i$ and are at most
$w_i^*h_i^{-s}$ at $n_i+s$, because each $L_j(w_i)$ with $j\ne i$ has constant term of norm $d_{ij}$ and normalized linear coefficient of norm at most
$|r_i|/d_{ij}<1/h_i$, while an integral $Q$ contributes at most $|r_i|^s$
in degree $s$. With the bound for $\eta_i$, this gives $|P\cdot\Delta|\le
\mathcal T$.

Next, the maximum vector norm of $\Delta$ exceeds $\mathcal T$. If
$\mathcal T=0$, all moments vanish. Otherwise choose $i$ attaining $\mathcal T$ and
$k<n_i$ attaining $M_i$. The integral row
\[
L_i^k\prod_{j\ne i}L_j^{n_j}H_i^{g-1-k-\sum_{j\ne i}n_j}
\]
exists since $\nu\le4d\le g$. At $i$ its leading contribution has norm $\mathcal
T(h_i|r_i|)^{k-n_i}>\mathcal T$, and the higher contributions at $i$ are strictly smaller,
because by the normalized factors above and $H_i(w_i)=1$ each positive offset $s$ in
the coefficient series contributes less than $h_i^{-s}$ times the leading
coefficient. At $j\ne i$ the same factor estimate, applied at $j$ with the changed exponent
and the integral power of $H_i$, gives the bound $\mathcal T d_{ij}^{k-n_i}$,
strictly below the leading norm.

Consequently, for nonzero $\Delta\in S$, all rows $\Pi$ times monomials of degree
$g-1-\nu$ pair with $\Delta$ to norm below one. Their reductions over the residue
field of $E$ have rank $g-\nu$, because multiplication by the nonzero reduced
product is injective (there are no rows if $g=\nu$). We intersect the kernel with
$\mathbf F_2^g$, using that linear independence over $\mathbf F_2$ persists over the
residue field of $E$.
\end{proof}

\subsection{Configurations of balls}\label{sec:9-config}
We obtain the configurations for Lemma~\ref{lemma:24} by refining an initial
partition one depth at a time, from depth one in each chart. At depths $m\ge3$ we stop at an ordinary ball of margin
three, or at a ball containing a root $\alpha$ with $m\ge3+\lceil\mu_\alpha\rceil$,
which we recenter at $\alpha$. Here $\mu_\alpha=\max_{\beta\ne\alpha}v(\alpha-\beta)$
for finite roots, and $\mu_0=0$ for the root $0$ of the reciprocal chart, if present.
Every root path then stops, so the refinement terminates. A ball with
center $x$ reached at depth $m\ge4$ has a witness root $\alpha$ with
$v(x-\alpha)>m-4$, because the preceding ball did not stop, and
$m\le6+\lceil\mu_\alpha\rceil$, since otherwise $m-4\ge3+\lceil\mu_\alpha\rceil$ and the
path of $\alpha$ would already have stopped. An ordinary stop also satisfies $v(x-\beta)\le m-3$ for every root
$\beta$.

\begin{lemma}\label{lemma:25}
For the local equation and $d\ge1$, the following procedure gives configurations as in
Lemma~\ref{lemma:24} for all effective $K$-divisors of degree $d$. Start with the
initial stopped balls, keeping each occupied initial branch ball unchanged. In each
occupied initial ordinary ball, partition the base marks (with multiplicity) among
the occupied children one depth deeper. If there is only one child, keep it as terminal,
and at a split process every child in the same way. Only the terminals and the
unchanged branch balls are used for integration. For any real $z>0$, assign to an
ordinary terminal orbit of size $q$ and occupation $p$ per ball the weight
\[
(p+1)2^{q n(p)}z^{qp},
\]
and to a branch orbit the weight $(8z)^{qp}$. Then the product of these weights bounds
$z^d$ times the sum of $2^\nu$ over the sheet signs for those terminal
orbits and occupations.
\end{lemma}
\begin{proof}
A split decreases the number of marks on each path, so the ordinary refinement
terminates. Refinement only improves the margin from roots, and different initial
balls in a chart have distance valuation strictly less than either initial depth.
Ordinary terminals descend at least one level, and one more after a split,
from the distinct child balls. This gives the strict inequalities of
Lemma~\ref{lemma:24}, including across charts. Branch balls need no auxiliary marks.

All partitions are equivariant, and a terminal orbit has constant occupation. The
square roots of Lemma~\ref{lemma:11} differ only by sign after a change of center or a
conjugation, because their quotient squares to one in the domain of convergent disk
series. As conjugation permutes the two sheets, the sheet counts at a representative
determine the others, so an orbit has at most $p+1$ choices. The branch parameter
needs no signs, and the weights follow by multiplication.
\end{proof}

Let $\mathcal Z_d$ be the sum of $2^\nu$ over degree-$d$ configurations and
compatible sheet counts. For each configuration take a finite extension
containing the chosen centers and their square roots, all point fields of degree at
most $d$, and the quadratic extensions of the resulting compositum, which suffices for
the branch parameters. By Lemmas~\ref{lemma:11} and~\ref{lemma:24}, the set of actual sums in $\Lambda$
satisfies the hypothesis of Lemma~\ref{lemma:22}, and therefore
\begin{equation}\label{eq:Wbound}
                     |I|\le 2 i_\Lambda\mathcal Z_d\qquad(4d\le g).
\end{equation}
\subsection{A recursion for the weights}\label{sec:9-recursion}
We bound $\mathcal Z_d$ by summing the weights of Lemma~\ref{lemma:25} over processing
trees, organized by stabilizers, and solving the recursion by a supersolution.
Fix a finite extension $F/K$ of degree $q$, and count $G_F$-stable balls at integer
depth $m$ up to translation by $F$. The balls meeting $F$ form a single \emph{centered}
class.
\begin{lemma}\label{lemma:31}
For a fixed $H/F$ of degree $j$, the number of translation classes
of stable balls with center in $H$ is at most
\[
 M(j,q)=\begin{cases}1&j\text{ odd},\\2^{q(j-1)}&j\text{ even}.\end{cases}
\]
For each integer $p\ge1$, the number of classes of stable balls containing a
$G_F$-invariant multiset of $p$ algebraic coordinates is at most
\[
C(p,q)=\begin{cases}1&p\text{ odd},\\4&(p,q)=(2,1),\\
 1+\sum_{2\le j\le p,\ 2\mid j}N(j,q)(M(j,q)-1)&\text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
For odd $j$ we use the trace average. Otherwise we translate by Lemma~\ref{lemma:1}
and scale to depth zero, leaving at most $2^{qj}$ representatives modulo $\OO_H$
in $2^{-1}\OO_H$, and translation by $2^{-1}\OO_F/\OO_F$ divides this number by $2^q$.
For a multiset of odd cardinality we use its mean, and in general we choose a
coordinate, noting that the centered class is common.

For $(p,q)=(2,1)$ we translate each quadratic representative to valuation at least
$-1$. Its residue at $-1$ is rational by stability and can be removed, leaving
valuation at least $-1/2$. Differences lie in
composita of degree dividing four, and their only possible negative valuations are
$-1/2$ and $-1/4$. Each level has at most two subclasses, since the ratio of two
differences of the same negative valuation has fixed nonzero residue, hence residue
one. This proves the bound four.
\end{proof}

In summing over ordinary processing trees we ignore curve and chart
restrictions. On a stable parent of depth $m$ with exact stabilizer $G_F$, a stop records one
stable child of depth $m+1$ and its positive occupation $p$, and requires, but does not
record, an invariant multiset of size $p$ there, as in Lemma~\ref{lemma:31}. A split records a stable set of at least two distinct geometric children
with equivariant subtrees. These conditions are necessary because the projected marks
of an actual divisor, with multiplicities, are invariant under the relevant
stabilizers.

A terminal orbit of size $j$ over $F$ has weight $(p+1)(2^{n(p)}z^p)^{qj}$, and weights
multiply over orbits, so passage to a child stabilizer field accounts for all
conjugates. We sum over one parent representative per translation class.
Translation by $F$ and scaling by integer powers of two preserve the count after
shifting the depth. By \eqref{eq:T1} there are countably many center
fields, with finitely many classes in each bounded region at a given depth, and
we take increasing limits of nonnegative sums. Put $w=8z$ and $z=1/A$ with
$A\ge287$. The recursion separates the two degree-one contributions, because a
centered parent over $K$ has only two centered children. The next lemma reduces the
recursion to three inequalities.
\begin{lemma}\label{lemma:35}
Let $H_1,B_1\ge0$, and for $q\ge2$ let $a_q\ge2$ and $A_q=a_qw^q$. Define
\[
U_q=\sum_{p\ge1}(p+1)C(p,q)(2^{n(p)+1}z^p)^q,\quad
 V_q=\sum_{j\ge2}\frac{N(j,q)}j M(j,q)2^{qj}A_{qj}-N(2,q)2^qw^{2q}.
\]

Write $Z_q=2^q A_q+V_q$ for $q\ge2$, $E(x)=1+x+x^2/[2(1-x/3)]$ for $0\le x<3$, and
\[
U_*=U_1-2w-12w^2,\qquad V_*=V_1-18w^2,\qquad
 V_c=\sum_{j\ge2}\frac{N(j,1)}j2^j A_j-26w^2.
\]

Suppose that all arguments of $E$ lie in $[0,3)$ and that
\begin{equation}
\begin{aligned}
 U_q+V_q+E(Z_q)-1-Z_q&\le A_q &&(q\ge2),\\
 U_*+E(2B_1+V_*)-1-2B_1&\le B_1,\\
 U_1+(1+H_1)^2 E(2B_1+V_c)-1-2(H_1+B_1)&\le H_1.
\end{aligned} \label{eq:S3}
\end{equation}
Then for every $F$ of degree $q\ge2$ the total tree weight over the parent classes is
at most $A_q$; for $F=K$ it is at most $H_1$ on the centered parent and $B_1$
summed over the noncentered parents.
\end{lemma}
\begin{proof}
We induct on the maximum number of splits along a path, starting with trees of stops
alone. The induction step treats stops, child orbits
of size $j\ge2$ and stable single children, and combines them at splits. Each stable
child class maps to a unique parent class, with $2^q$ translates above the chosen
parent, which gives the term $U_q$ at stops. For $q=1$ the occupations
$p=1,2$ force a centered parent by averaging the multiset at a loss of at most one
level, which gives $U_*$ on the other parents.

The representative of a child orbit of size $j\ge2$ has exact stabilizer $G_H$
inside $G_F$, and its subtree determines the orbit by conjugacy. Counting exact
representatives over embedded fields counts each orbit $j$ times, and we relax the
stabilizer condition only after this division. In one $H$-translation class
of children, translates with stable parent map to at most $M(j,q)$ parent classes,
since differences of translating elements lie in $H$ and are fixed modulo depth $m$ by
$G_F$. Each parent has at most $2^{qj}$ translates above it, with unchanged tree weight.

In the $H$-centered child class, at least $2^q$ of the children above the
$F$-centered parent have an $F$-center. Being $G_F$-stable, these children lie in
no orbit of size $j\ge2$ and must be excluded. Even without splits, the $H$-centered child
has subtree weight at least $2w^{qj}$ from its $2^{qj}$ centered one-mark stops, and
for $j=2$ this gives the subtraction in $V_q$. These arguments also
show that the net bounds are nonnegative.

For $q=1$, one parent is counted per child class above the centered parent. By
\eqref{eq:T1} there are seven quadratic fields, one unramified and six ramified. In
each ramified field all four integral translates modulo two of the centered child
(after scaling the parent to depth zero) are $G_K$-stable, because in the integral
basis $1,\pi$ one has $v(\pi-\sigma\pi)=v(2\pi-\Tr\pi)\ge1$ by the Eisenstein
condition. The unramified field excludes at least the two rational translates, which
gives the subtraction $(6\cdot4+2)2w^2/2$ in $V_c$.

Over noncentered parents, each quadratic field loses on its centered child
class a whole parent class of four translates from the bound $M(2,1)=2$. The unramified field loses both classes, since a stable ball centered there has a
rational center, by successively lifting the fixed residues after scaling to integral
coordinates. We therefore remove at least $(7\cdot4+4)2w^2/2=32w^2$
from the unsubtracted sum, which gives $V_*$.

Summed over parents, the stable single-child subtree weight is at most $2^q A_q$ for
$q\ge2$. For noncentered parents over $K$ it is at most $2B_1$, since a centered child
has a centered parent. The centered parent has just two centered children,
each occurring at most once, and its remaining stable child weight is at most $2B_1$.

At a split we take unordered distinct child orbits. For total weight $x$, the
selection terms of degree $l$ are bounded by $x^l/l!$ by ordering, and by positivity this
persists after summing over parents. We remove the empty selection
and the lone stable child but allow one orbit of several children. For the centered
parent the two centered children give the exact factor $(1+H_1)^2$. After the removal
these bounds are increasing in each input, since their expansions are nonnegative. Finally
$e^x\le E(x)$, by comparing successive ratios from the quadratic term on. This completes
the induction, including the initial bounds on stops, and increasing limits finish the
proof.
\end{proof}

It remains to exhibit explicit supersolutions. Put $A_1=H_1+B_1$ and
\[
R_0=\sum_{q\ge1}N(q,1)16^q A_q/q,\qquad
 R_2=\sum_{q\ge2}\frac{(16^q-8^q)A_q}{q}\sum_{e\mid q}N(q,1;e)2^{-q/e}.
\]
\begin{lemma}\label{lemma:36}
The following choices, with $a_q=2.10$ for $q\ge6$, satisfy \eqref{eq:S3}; the last
column bounds $R_2$, and $R_0<17$ at $A=287$.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}\hline
$A$ & $H_1$ & $B_1$ & $a_2$ & $a_3$ & $a_4$ & $a_5$ & $R_2$\\\hline
287 & 0.245 & 0.067 & 2.96 & 2.375 & 2.167 & 2.08 & 4.920379\\
310 & 0.140 & 0.049 & 2.80 & 2.30  & 2.123 & 2.06 & 2.586279\\
372 & 0.080 & 0.026 & 2.54 & 2.18  & 2.070 & 2.03 & 0.966645\\
730 & 0.0255 & 0.0038 & 2.135 & 2.03 & 2.010 & 2.01 & 0.108666\\
990 & 0.01766 & 0.00180 & 2.075 & 2.010 & 2.010 & 2.010 & 0.051040\\\hline
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
The series $R_0$ and $R_2$ converge since $32w\le256/287<1$. We treat $q\le9$
numerically and $q\ge10$ analytically. For each row and $1\le q\le9$ we evaluate the
left sides of \eqref{eq:S3} in rational arithmetic, summing $p,j$ through $64$ and
adding $10^{-10}w^q$ to each of $U_q,V_q,V_c$ before forming the differences. Divided
by $w^q$, where $w=8/A$, these sums are
\[
u_q=10^{-10}+\sum_{p=1}^{64}(p+1)C(p,q)\Bigl(\frac{2^{n(p)+1}}{A^pw}\Bigr)^q,
\]
\[
v_q=10^{-10}-N(2,q)(2w)^q+\sum_{j=2}^{64}\frac{N(j,q)}{j}M(j,q)2^{qj}a_{qj}w^{q(j-1)},
\]
and, for $q=1$,
\[
v_c=10^{-10}-26w+\sum_{j=2}^{64}\frac{N(j,1)}{j}2^ja_jw^{j-1}.
\]
With $x_q=(2^qa_q+v_q)w^q$, the left side of the first inequality of \eqref{eq:S3} divided by $w^q$ is
\[
u_q+v_q+\frac{E(x_q)-1-x_q}{w^q}\qquad(2\le q\le9),
\]
and the left sides of the other two are
\[
(u_1-2-12w)w+E\bigl(2B_1+(v_1-18w)w\bigr)-1-2B_1,\qquad
u_1w+(1+H_1)^2E(2B_1+v_cw)-1-2(H_1+B_1).
\]
In every row they fall short of $a_q$, $B_1$ and $H_1$ by more than
$0.0001$, $0.000005$ and $0.00001$ respectively.

Every argument of $E$ here is below $0.2$. For the truncation errors, put $b=16w\le128/287$. For $p\ge4$ we have $C(p,q)\le2p^3 2^{3pq}$, by
\eqref{eq:T1} and summing the geometric majorant, and for $j\ge3$ we have $M(j,q)\le
2^{q(2j-3)}$. Thus the normalized positive terms of the two sums are at most
\[
2(p+1)p^3\left(\frac{b^p}{8w}\right)^q,\qquad 3j^3\left(\frac{b^j}{8w}\right)^q
\]
respectively, and they increase with $w$ and decrease with $q$ in these ranges.
From index $65$ on, successive ratios are at most $(66/65)^4(128/287)<1/2$, and twice
either first term at $q=1$, $w=8/287$ is below $10^{-10}$.

For $q\ge10$ the ratios are below $1/2$ from the indices $4$ and $3$
respectively, and twice the initial bounds there at $q=10$ are below $0.000040$ and
$0.016084$. The normalized $p=1$ term is two. The terms for $p=2,3$ are at most
$12(4w)^q$ and $4(w^2)^q$ respectively (for $p=3$ note that $2^9/(A^3w)=w^2$). The
$j=2$ term, even before the subtraction, is at most $4.2(16w)^q$. Hence the
normalized sums satisfy $u<2.001$ and $v<0.019$, and $Z_q\le2.12(2w)^q$ and
$(E(Z_q)-1-Z_q)/w^q<0.001$ there. This proves \eqref{eq:S3}.

For $R_2$ we sum through $q=400$ using \eqref{eq:T1}; the omitted
tail is at most
$2.1\cdot401^2(256/287)^{401}/(1-(402/401)^2\,256/287)<10^{-12}$.
The same check gives $R_0<17$ at $A=287$.
\end{proof}

\subsection{Summation over the initial balls}\label{sec:9-initial}
We now bound the weight of a single initial orbit.
\begin{lemma}\label{lemma:S5}
For each fixed $\varepsilon>0$, the sum of the weights of single occupied initial
orbits, including all occupations and subtrees, is at most
\begin{equation}
O_\varepsilon(1)+\left(2A_1+R_2/2-26w^2+\varepsilon\right)D.              \label{eq:S5}
\end{equation}
\end{lemma}
\begin{proof}
We treat ordinary orbits by depth and degree, then branch orbits.

Representatives with exact stabilizer $G_F$ of index $q$ count each initial orbit $q$
times with equal weights, and we divide by $q$ before allowing all stable balls, retaining
a specific exclusion below. In one
translation class, if a center $x$ satisfies $v(x-\alpha)>m-4$ for a specified witness
$\alpha$, there are at most $16^q 2^{-f_F}$ translates at depth $m$, where
$f_F$ is the residue degree, by differences in $F$ of valuation $>m-4$. The same holds for witnesses in the same class modulo strict depth $m-4$.
With merely integral centers the same argument gives at most $2^{mq}$ translates, a
bound we call the \emph{integral-center count}.

By summing the ordered contacts and the
discriminant nullity estimate of Section~\ref{s:6}, $\sum\mu_\alpha\le D$ over
the finite roots and at most $2D$ roots have positive $\mu$.

Fix large integers $Q\ge2$ and then $M_0\ge8$. Depth three contributes at
most $2R_0$ across the charts. At depths $4$ through $M_0$, the orbits with $q\le Q$
contribute a constant, by the integral-center count.

For larger $q$, witnesses with $\mu=0$ occur only at depths $4,5,6$, with at most
$2^{f_F}$ per field per chart by distinct residues and stability of the ball, so they
contribute at most $6R_0$. Witnesses with positive $\mu$ give at most $6D$ pairs at those three depths
and at most $\sum\lceil\mu_\alpha\rceil\le3D$ pairs from depth seven on, so
positive-$\mu$ witnesses with $q>Q$ contribute at most $9D(R_0)_{>Q}$.

At $m>M_0$ with $q\le Q$ we group the finite roots by $v(\alpha-\beta)>m-4$. Singleton
witnesses satisfy $m-6\le\lceil\mu_\alpha\rceil$ and $\mu_\alpha\le m-4$, so they give
at most three depths per root with $\mu_\alpha>M_0-6$ and contribute at most
$3DR_0/(M_0-6)$. Over these depths there are at most $D/2$ nonsingleton classes,
since each member has $\mu_\alpha>m-4$ and can be counted at most $\mu_\alpha$ times,
with two or more members per class.

The nonsingleton classes give the main term of \eqref{eq:S5}. For a fixed root $\alpha$
in each such class, every eligible ordinary center $x$ satisfies
\[
m-4<v(x-\alpha)\le m-3,
\]
the lower bound by clustering and the upper bound by ordinariness with
respect to every root. For each of the finitely many embedded fields $F$ of degree
$\le Q$ set $s_F(\alpha)=\sup_{y\in F}v(y-\alpha)$. We discard as \emph{exceptional}
every class-depth with $m-4<s_F(\alpha)\le m-3$ for some such $F$. This happens at most once for each $F$ and $\alpha$,
and $\mu_\alpha>M_0-4$, so the exceptional
class-depths contribute at most $R_0 D\sum_{q\le Q}N(q,1)/(M_0-4)$.

If $s_F(\alpha)\le m-4$, no eligible ball
is $G_F$-stable, since Lemma~\ref{lemma:1} would approximate its center in $F$ to
depth $m-2$. Otherwise there is $y\in F$ with $v(y-\alpha)>m-3$, and we claim that
any stable class has at most
\[
(16^q-8^q)2^{-f_F}
\]
eligible translates.
Here $v(x-y)$ lies in $(m-4,m-3]$. Each translate has an
$F$-approximation to depth $m-2$ by Lemma~\ref{lemma:1}. Fixing one such approximation
and translating it with the center identifies the translates injectively modulo
$2^m\mathcal O_F$ with points of this shell, and subtracting the two strict-depth
ideal counts gives the claim. Before the following correction, each class therefore contributes at most $4A_1+R_2$.

If
$s_K(\alpha)\le m-4$, we lose $4A_1\ge52w^2$. Otherwise take the rational $y$ above.
In each quadratic field, the centered translation class in the shell includes four
rational balls of depth $m$, represented by $y+2^{m-3}u$ with $u$ odd modulo eight. In
each ramified quadratic field it includes four more $G_K$-stable balls, obtained by
adding $2^{m-1}\pi$ for a uniformizer $\pi$. These balls are distinct by valuation,
lie in the shell, and are stable by the trace calculation in the proof of
Lemma~\ref{lemma:35}. All of them are forbidden for an exact quadratic orbit, so from
the count of the centered class alone, of weight at least $2w^2$ per ball in the
abstract tree count, we subtract $(6\cdot8+4)2w^2/2=52w^2$, removing forbidden balls
from the whole shell of the upper bound. Consequently the
nonexceptional nonsingleton classes contribute at most $(4A_1+R_2-52w^2)D/2$.

Finally, a branch orbit of size $q$ has weight $w^q/(1-w^q)$, and the unique root in its
ball has the same stabilizer. Simple-residue roots of degree $q$ have distinct
residues in $\mathbf F_{2^q}$, which gives an absolutely convergent sum, and
the reciprocal zero contributes a constant. Among the at most $2D$ other roots, those
with $q>Q$ contribute at most $2Dw^{Q+1}/(1-w)$. Bounded degrees and depths contribute
a constant, by the integral-center count. Depth $>M_0$ forces $\mu_\alpha>M_0-3$,
and these orbits contribute at most $Dw/[(M_0-3)(1-w)]$. Choosing $Q$ and then $M_0$
large absorbs these errors into $\varepsilon D$ and proves
\eqref{eq:S5}.
\end{proof}

\subsection{Proof of the remaining bounds}\label{sec:9-proof}
We combine \eqref{eq:S5} with \eqref{eq:Wbound} to prove in turn the
estimates for $\mathcal P_0$, the continuous family and the bound in $\theta$.
With $\varepsilon=0.0001$, the five coefficients of $D$ in \eqref{eq:S5} are less than
$3.06409$, $1.65393$, $0.68340$, $0.10992$ and $0.06285$, respectively. As $\log
2>0.69314$, each is below $\beta\log 2$ for the corresponding pair of $\mathcal P_0$.
Each initial orbit is absent or carries one object, so multiplying one plus each
single-orbit subtotal, over finite products and with monotone limits, bounds the sum
over forests by the exponential of the sum over single orbits.
Extracting degree $d$ and undoing the weight multiplies the bound by $A^d$, and
\eqref{eq:Wbound} then gives the five estimates.

For the continuous family, at $A=372$ the single-orbit sum is at most $C+0.6834D$. Its degree-one part is at most $C+0.087D$, because an ordinary orbit of degree one is rational with just two possible stopping children,
each of weight $8/372$. Taking $A_1=16/372$ and
$R_2=0$ in the shell argument and omitting the quadratic subtraction gives the coefficient
$32/372+\varepsilon$. Branch orbits are absorbed into the error term as before. For
$B\ge372$ and $u=372/B$, the weight of degree $j$ is multiplied by $u^j$, so the
sum is at most $C+(0.087u+0.5964u^2)D$. This proves the continuous estimate.

The crude counts at $A=287$ suffice for the fully explicit bound. The two
depth-three charts contribute at most $2R_0$, simple-residue witnesses at later depths
at most $6R_0$, and the other ordinary witnesses at most $9DR_0$. By distinct simple
residues in each degree, branch orbits contribute at most
\[
w/(1-w)+\sum_{q\ge1}(2w)^q/(1-w)+2Dw/(1-w).
\]
The single-orbit sum is therefore at most $140+154D$. Replacing $z$ by
$\theta/310000$ multiplies every term of positive degree by at most
$287\theta/310000$, giving a sum below $\theta(1+D/7)$. Extracting degree $d$ as before completes the proof of
the pointwise estimates of Theorem~\ref{thm:disks}.

\subsection{Consequences for the density}\label{sec:9-density}
We record what the pointwise bounds give for $1-\delta_{g,d}$. In either family the
elementary bound $L_d(F)\le2^{2d+1}$ gives $|I|\ll V(1+\log_2 V)(8\sqrt2)^d$ on
$b\ne0$, and in odd degree one may also apply \eqref{eq:transfer} with $T\le1+|I|$.

Any pair with $|I|\ll i_\Lambda B^d2^{\beta D}$ as above gives
\[
 1-\delta_{g,d}\ll_{u,B}2^{-u(g-d\log_2 B)_+}
 \quad\text{if}\quad
 0<u<1,\quad u(\beta-443/1750)<(1-u)/2 .
\]
To prove this, note that the nontrivial range implies $4d\le g$, raise the
capped estimate to the power $u$, and apply H\"older's inequality to
$(i_\Lambda2^{sD})^u2^{u(\beta-s)D}$ with $s$ just below $443/1750$. For
$B=372,310,287$ we may take $u=0.4055$, $0.1898$, $0.1071$ respectively, and $u=1$ if
$\beta<443/1750$.
\section{Proofs of the corollaries}\label{sec:cor}

This section proves Corollaries~\ref{cor:fields}--\ref{cor:isolated}. Let $C\in\mathcal F_g$. A
point $P=(x,y)$ of $C$ not at infinity has $\Q(P)=\Q(x,y)$ and $\Q(\pi(P))=\Q(x)$, so
$[\Q(P):\Q(\pi(P))]$ is $1$ or $2$, and $P$ is expected if and only if $y\notin\Q(x)$. As
$y^2=f(x)$, this holds if and only if $f(x)\notin\Q(x)^2$.

\begin{proof}[Proof of Corollary~\ref{cor:squares}]
Suppose that $[\Q(\alpha):\Q]\le d$ and $f(\alpha)=\beta^2$ with $\beta\in\Q(\alpha)$. Then
$(\alpha,\beta)$ is a point of $C$ of degree $[\Q(\alpha):\Q]\le d$ with $\beta\in\Q(\alpha)$, so it
is unexpected and $C\notin\mathcal E_{g,d}$. Conversely, an unexpected point $P$ of degree at most
$d$ is not at infinity, and $\alpha=x(P)$ satisfies $\Q(\alpha)=\Q(P)$, so
$[\Q(\alpha):\Q]\le d$ and $f(\alpha)=y(P)^2\in\Q(\alpha)^2$. A root $\alpha$ of $f$ has
$f(\alpha)=0\in\Q(\alpha)^2$, which gives the last assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fields}]
Let $C\in\mathcal E_{g,d}$, let $L$ be a number field of degree at most $d$, and let $P\in C(L)$
be a point not at infinity. As $[\Q(P):\Q]$ divides $[L:\Q]$, the point $P$ is expected, so
$\Q(\pi(P))$ has index $2$ in $\Q(P)$ and $[\Q(P):\Q]$ is even. If $[L:\Q]$ is odd, no such $P$
exists, and applying this to $L$ and to $\Q$ proves~(a), since the points at infinity are rational.

Now let $[L:\Q]\ge2$, and let $P\in C(L)_{\mathrm{new}}$. The points at infinity are rational, so
$P=(x,y)$ is not at infinity, and $L'\coloneqq\Q(x)$ has index $2$ in $\Q(P)=L$ by the previous
paragraph. Then $y\notin L'$ and $L=L'(y)$ with $y^2=f(x)$, so $L=L'(\sqrt{f(x)})$. Conversely, given $L'$
and $x$ as in~(c), let $y\in L$ satisfy $y^2=f(x)$. As $[L:L']=2$ and $L=L'(y)$, we have
$y\notin L'$, so $P=(x,y)\in C(L)$ and $\Q(P)=L'(y)=L$. This proves~(c), and the first assertion
of~(b) follows. This converse uses no hypothesis on $C$.

For the second assertion of~(b), the Galois group of the Galois closure of $L$ acts on the
embeddings of $L$ as on the cosets of the subgroup fixing $L$. This action is primitive if and
only if that subgroup is maximal, that is, by Galois theory, if and only if $\Q$ and $L$ are the
only subfields of $L$. If $[L:\Q]\ge3$, a subfield of index
$2$ is neither $\Q$ nor $L$. The symmetric group acts doubly transitively, hence primitively.

Finally, let $C\in\mathcal F_g$ be arbitrary and let $L'$ be a number field. The elements $x\in L'$
with $\Q(x)=L'$ form the complement of the finitely many proper subfields of $L'$. This set is
nonempty because a vector space over $\Q$ is not a finite union of proper subspaces, and infinite
because with $x$ it contains $x+r$ for every $r\in\Q$. Suppose that
only finitely many quadratic extensions $L'(\sqrt{\beta_1}),\dots,L'(\sqrt{\beta_s})$ of $L'$, with
$\beta_i\in L'^\times$, arise as $L'(\sqrt{f(x)})$ for such $x$. Then each such $x$ is the
$x$-coordinate of an $L'$-point on $C$ or on one of the curves $\beta_iy^2=f(x)$. These curves
have genus $g\ge2$, so they have only finitely many $L'$-points \cite[Satz~7]{Fal}, a
contradiction. By the converse in~(c), $C$ has new points over infinitely many quadratic
extensions of $L'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
By Riemann--Roch $X_g=J$, so $X_g(\Q)=J(\Q)$, and by Lemma~\ref{lem:classes} with $d=g$ we have
$C\in\mathcal E_{g,g}$ if and only if $J(\Q)=S_g$. In odd degree $S_g=\{0\}$, and explicitly a
nonzero point of $J(\Q)=X_g(\Q)$ is the class $[Z-D_g]$ of a rational effective divisor $Z$ of
degree $g$, some closed point of which is unexpected because $[Z-D_g]\notin S_g$
(Section~\ref{sec:expected}). In even degree,
$J(\Q)=S_g$ would make $J(\Q)$ finite and $a_\infty$ a torsion point. On the generic locus of
Section~\ref{sec:equi}, which has density one, $a_\infty$ has infinite order, so
$\mathcal E_{g,g}$ has density zero. A curve has an unexpected point of degree at most $g$ if and
only if it lies outside $\mathcal E_{g,g}$, and none of degree at most $d$ if and only if it lies in
$\mathcal E_{g,d}$. In even degree the set $\mathcal E_{g,d}\smallsetminus\mathcal E_{g,g}$ therefore
has lower density $\delta_{g,d}$, which tends to $1$ by Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:isolated}]
Let $C\in\mathcal E_{g,d}$, and let $z$ be a closed point of $C$ of degree $m\le d$. Two rational
effective divisors with the same image in $\Pic^mC$ are linearly equivalent over $\overline\Q$,
and hence over $\Q$, because by Hilbert's Theorem~90 a function over $\overline\Q$ whose divisor
is rational is a constant multiple of a function over $\Q$. The condition in \cite[Definition~4.1]{BELOV} that no
other rational point of $\Sym^mC$ has the same image in $\Pic^mC$ is therefore the
$\PP^1$-isolation defined in Section~\ref{intro:cons}.

Suppose first that $z$ is not at infinity. Its points are expected, so $\pi(z)$ is a closed point
of $\mathbb A^1$ of degree $m/2$. Let $\varrho\in\Q[t]$ be its minimal polynomial, so that
$\varrho\circ\pi:C\to\PP^1$ is a morphism of degree $m$. The divisor $(\varrho\circ\pi)^*(0)$ has
degree $m$ and contains the $m$ distinct points of $z$, so it equals $z$. For $\lambda\in\Q^\times$
the divisor $(\varrho\circ\pi)^*(\lambda)$ is rational, effective, disjoint from $z$, and linearly
equivalent to $z$, as it differs from $z$ by the divisor of $(\varrho(x)-\lambda)/\varrho(x)$.
Hence $z$ is the fiber of $\varrho\circ\pi$ over $0$, and it is not $\PP^1$-isolated, so it is not isolated.

Now let $z$ be a point at infinity, so $m=1$. A point $Q\ne z$ of $C$ linearly equivalent to $z$,
even over $\overline\Q$, would give a morphism $C\to\PP^1$ of degree $1$, which is impossible as
$g\ge2$. Hence $z$ is $\PP^1$-isolated, and the map $C\to\Pic^1C$, $Q\mapsto[Q]$, is injective on
geometric points, so it is birational onto its image. An abelian subvariety $J'$ with $J'(\Q)$ of
positive rank has positive dimension, so if this image contained $[z]+J'$, it would equal $[z]+J'$,
an elliptic curve birational to $C$, which is impossible as $g\ge2$. Hence $z$ is AV-isolated, and
so isolated. As $C$ has no unexpected points of degree at most $d$, these two cases exhaust the
closed points of degree at most $d$.
\end{proof}


\begin{thebibliography}{BELOV19}
\bibitem[AC79]{AC} N. A'Campo, \emph{Tresses, monodromie et le groupe symplectique},
Comment. Math. Helv. \textbf{54} (1979), 318--327.
\bibitem[APSM17]{APS} R. Auffarth, G. P. Pirola and R. Salvati Manni,
\emph{Torsion points on theta divisors}, Proc. Amer. Math. Soc. \textbf{145} (2017), 89--99.
\bibitem[BELOV19]{BELOV} A. Bourdon, \"O. Ejder, Y. Liu, F. Odumodu and B. Viray, \emph{On the
level of modular curves that give rise to isolated $j$-invariants}, Adv. Math. \textbf{357}
(2019), 106824.
\bibitem[BG13]{BG} M. Bhargava and B. H. Gross, \emph{The average size of the 2-Selmer
group of Jacobians of hyperelliptic curves having a rational Weierstrass point},
in \emph{Automorphic Representations and $L$-Functions}, Tata Inst. Fundam. Res. Stud. Math. \textbf{22} (2013), 23--91.
\bibitem[BLR90]{BLR} S. Bosch, W. L\"{u}tkebohmert and M. Raynaud, \emph{N\'{e}ron Models}, Ergeb. Math. Grenzgeb. (3) \textbf{21}, Springer, 1990.
\bibitem[BSW26]{BSW} M. Bhargava, A. Shankar and X. Wang,
\emph{Geometry-of-numbers methods over global fields II: Coregular representations},
preprint (2026), arXiv:2604.16978.
\bibitem[Den00]{D} J. Denef, \emph{Arithmetic and geometric applications of quantifier
elimination for valued fields}, in \emph{Model Theory, Algebra, and Geometry}, Math. Sci. Res. Inst. Publ. \textbf{39}, Cambridge
Univ. Press, 2000, 173--198.
\bibitem[DvdD88]{DD} J. Denef and L. van den Dries, \emph{$p$-adic and real subanalytic sets},
Ann. of Math. (2) \textbf{128} (1988), 79--138.
\bibitem[EGA III]{EGA} A. Grothendieck and J. Dieudonn\'e,
\emph{\'El\'ements de g\'eom\'etrie alg\'ebrique III, premi\`ere partie},
Publ. Math. IH\'ES \textbf{11} (1961), 5--167.
\bibitem[Ell14]{El} J. S. Ellenberg, \emph{Superstrong approximation for monodromy groups}, in
\emph{Thin Groups and Superstrong Approximation}, Math. Sci. Res. Inst. Publ. \textbf{61}, Cambridge
Univ. Press, 2014, 51--71.
\bibitem[Fal83]{Fal} G. Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten
\"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366.
\bibitem[Har77]{Hartshorne} R. Hartshorne, \emph{Algebraic Geometry}, Grad. Texts in Math. \textbf{52},
Springer, 1977, corrected eighth printing, 1997.
\bibitem[HK04]{HK} X.-D. Hou and K. Keating, \emph{Enumeration of isomorphism classes of
extensions of $p$-adic fields}, J. Number Theory \textbf{104} (2004), 14--61.
\bibitem[KS25]{KS1} M. Khawaja and S. Siksek, \emph{New algebraic points on curves}, preprint
(2025), arXiv:2511.15635.
\bibitem[KS26]{KS2} M. Khawaja and S. Siksek, \emph{New algebraic points on curves II}, preprint
(2026), arXiv:2612.18897.
\bibitem[LR15]{LR} G. Lachaud and R. Rolland, \emph{On the number of points of algebraic
sets over finite fields}, J. Pure Appl. Algebra \textbf{219} (2015), 5117--5136.
\bibitem[LS24]{LS} J. Laga and A. A. Swaminathan, \emph{A positive proportion of monic
odd-degree hyperelliptic curves of genus $g\ge4$ have no unexpected quadratic points},
Int. Math. Res. Not. IMRN \textbf{2024} (2024), no.~19, 12857--12866.
\bibitem[LeB10]{LeB} J. Le Borgne,
\emph{Optimisation du th\'eor\`eme d'Ax--Sen--Tate et application \`a un calcul de cohomologie galoisienne $p$-adique},
Ann. Inst. Fourier \textbf{60} (2010), 1105--1123.
\bibitem[PS14]{PS} B. Poonen and M. Stoll, \emph{Most odd degree hyperelliptic curves
have only one rational point}, Ann. of Math. (2) \textbf{180} (2014), 1137--1166.
\bibitem[ST01]{ST} X. Song and T. J. Tucker, \emph{Arithmetic discriminants and
morphisms of curves}, Trans. Amer. Math. Soc. \textbf{353} (2001), 1921--1936.
\bibitem[SW18]{SW} A. Shankar and X. Wang,
\emph{Rational points on hyperelliptic curves having a marked non-Weierstrass point},
Compos. Math. \textbf{154} (2018), 188--222.
\bibitem[Stacks]{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
\url{https://stacks.math.columbia.edu/}, 2026.
\bibitem[VV26]{VV} B. Viray and I. Vogt, \emph{Isolated and parameterized points on curves},
Essent. Number Theory \textbf{5} (2026), 1--47.
\bibitem[Zar96]{Z} Yu. G. Zarhin, \emph{$p$-adic abelian integrals and commutative Lie groups},
J. Math. Sci. \textbf{81} (1996), 2744--2750.
\bibitem[Zar00]{Za} Yu. G. Zarhin, \emph{Hyperelliptic Jacobians without complex multiplication},
Math. Res. Lett. \textbf{7} (2000), 123--132.
\end{thebibliography}
\end{document}